\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{esint}
\usepackage{booktabs,tabularx,array,enumitem}
\usepackage{xcolor,needspace,caption,placeins,etoolbox}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\definecolor{linkblue}{rgb}{0.08,0.18,0.48}
\definecolor{softgray}{gray}{0.945}
\definecolor{midgray}{gray}{0.62}
\definecolor{rulegray}{gray}{0.35}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={Oscillatory Propagation and Banach Space Geometry},pdfauthor={Veli Shakhmurov and Rishad Shahmurov},pdfsubject={Schroedinger, wave and Helmholtz equations with values in Banach spaces}}
\usepackage{fancyhdr}
\renewcommand{\sectionmark}[1]{\markboth{\thesection\quad #1}{}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{examplex}[theorem]{Example}
\newenvironment{example}{\pushQED{\qed}\examplex}{\popQED\endexamplex}
\newtheorem{problem}{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist{topsep=4pt,itemsep=2pt,leftmargin=*}

\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}
\newcommand{\Sch}{\mathcal S}
\newcommand{\Sh}{\mathfrak S}
\newcommand{\Lop}{\mathcal L}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\dd}{\,d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\one}{\mathbf 1}
\newcommand{\ga}{\gamma}

\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\pstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}

\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\gN}[1]{\left[#1\right]_\gamma}

\newcommand{\keepstatement}{\needspace{4\baselineskip}\interlinepenalty=1000 }
\AtBeginEnvironment{theorem}{\keepstatement}\AtBeginEnvironment{lemma}{\keepstatement}
\AtBeginEnvironment{proposition}{\keepstatement}\AtBeginEnvironment{corollary}{\keepstatement}
\AtBeginEnvironment{maintheorem}{\keepstatement}\AtBeginEnvironment{definition}{\keepstatement}
\AtBeginEnvironment{problem}{\keepstatement}

\allowdisplaybreaks[1]
\hypersetup{bookmarksopen=true,bookmarksopenlevel=0,bookmarksdepth=2,pdfdisplaydoctitle=true}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begin{center}
  {\LARGE\bfseries\parbox{.65\linewidth}{\centering\@title}\par}
  \vspace{10pt}
  {\large\def\and{\enspace and\enspace}\@author\par}
  \vspace{4pt}
  {\small\@date\par}
  \end{center}}
\makeatother
\title{Oscillatory Propagation and Banach Space Geometry}
\author{Veli Shakhmurov \and Rishad Shahmurov}
\date{20 December 2026}
\begin{document}
\maketitle
{\let\thefootnote\relax\footnotetext{Correspondence to Rishad Shahmurov. The authors' addresses appear at the end of the paper.}}
\begin{abstract}
When do scalar estimates for the Schr\"odinger, wave and Helmholtz equations extend to Banach-valued functions? For a densely defined sectorial operator, a maximum of resolvent powers characterizes polynomial growth of the regularized Schr\"odinger and wave evolutions. When this bound holds, a sum over the same steps recovers the optimal spacetime constant.
\par At a fixed nonzero time, Fourier type governs free Schr\"odinger dispersion, the UMD property governs the half-wave on the line, and Hilbert space geometry governs wave propagation in higher dimensions. For Lebesgue and Schatten coefficients we determine sharp frequency losses and critical smoothing orders. At equal spatial exponents the wave attains the critical order. The Schr\"odinger estimate fails there precisely at distinct conjugate spatial and coefficient exponents. We determine the logarithmic correction and prove stability under smooth compactly supported metric perturbations.
\par For curved oscillatory integrals we find sharp Lebesgue coefficient ranges for Bochner and Gaussian data. At full curvature in dimensions two and three we also obtain the sharp Bochner range for Schatten classes. The classical mean-square criterion for Herglotz waves characterizes Hilbertian spaces. Its Gaussian counterpart gives a unique operator density in every Banach space and links spherical restriction to Helmholtz energy.
\end{abstract}

\medskip
\noindent{\small\textbf{Keywords.} Oscillatory integrals, Schr\"odinger and wave propagators, Fourier type, UMD, Herglotz waves, Gaussian norms, maximal regularity.\par}
\noindent{\small\textbf{2020 Mathematics Subject Classification.} Primary 42B20, 46B20. Secondary 42B15, 46E40, 47D06, 47D09, 35J05, 35Q55, 35L05.\par}

\bigskip
\phantomsection\label{opening}
\noindent{\large\bfseries One equation, four estimates\par}
\smallskip
\noindent For the free Schr\"odinger equation on $\R^2$, take $X=\ell^a$, $1\le a<\infty$, and write
\[
     Ef(t)=e^{it\Delta}f,\qquad E^*F=\int_{\R} e^{-is\Delta}F(s)\dd s.
\]
For initial data $f=(f_j)$, we can take the $\ell^a$ norm either before or after spatial integration.
\[
  \|f\|_{L_x^2(X)}=\big\|\,\|(f_j(x))_j\|_{\ell^a}\big\|_{L_x^2},
  \qquad
  \|f\|_{\Gamma_X}\asymp_a\big\|(\|f_j\|_{L_x^2})_j\big\|_{\ell^a}.
\]
Here $\Gamma_X=\gamma(L^2(\R^2),X)$ is the Gaussian data space (Lemma~\ref{lem:square}). The ranges are sharp.

\begin{center}\small
\renewcommand{\arraystretch}{1.26}
\begin{tabularx}{\linewidth}{@{}Y l l@{}}
\toprule
Bounded operator & Exact range & Proof\\
\midrule
$e^{it_0\Delta}\colon L_x^2(X)\to L_x^2(X)$, $t_0\ne0$ & $a=2$ & Theorem~\ref{thm:schr-rigidity}\\
$E\colon L_x^2(X)\to L^4_{t,x}(X)$ & $8/5\le a\le4$ & Theorem~\ref{threeest}\\
$E\colon\Gamma_X\to L^4_{t,x}(X)$ & $1\le a\le4$ & Proposition~\ref{prop:strichartz}\\
$E^*\colon L^{4/3}_{t,x}(X)\to\Gamma_X$ & $4/3\le a<\infty$ & Proposition~\ref{prop:strichartz-source}\\
\bottomrule
\end{tabularx}
\end{center}
At $a=4/3$ the last two estimates give $\|EE^*F\|_{L^4_{t,x}(X)}\lesssim\|F\|_{L^{4/3}_{t,x}(X)}$, although both estimates with $L^2_x(X)$ data fail. The same holds for rich $L^a$ spaces (Section~\ref{sec:prelim}).

\clearpage
\thispagestyle{plain}
\pdfbookmark[1]{Contents}{contents}
\begingroup\setlength{\parskip}{1pt}\renewcommand{\baselinestretch}{1.12}\selectfont
\tableofcontents
\endgroup

\medskip
\noindent{\large\bfseries Main results\par}
\smallskip
{\renewcommand{\arraystretch}{1.15}
\noindent\begin{tabularx}{\linewidth}{@{}lY r@{}}
\toprule
\hyperref[thm:A]{Theorem A} & Fixed-time propagation and dispersion & \pageref{thm:A}\\
\hyperref[thm:B]{Theorem B} & Sharp bounds on a frequency annulus & \pageref{thm:B}\\
\hyperref[thm:C]{Theorem C} & Nondegenerate phases and Fourier type & \pageref{thm:C}\\
\hyperref[thm:D]{Theorem D} & Curved phases with Bochner or Gaussian data & \pageref{thm:D}\\
\hyperref[thm:E]{Theorem E} & Two growth criteria for Helmholtz waves & \pageref{thm:E}\\
\hyperref[thm:F]{Theorem F} & Maximal regularity for groups and cosine families & \pageref{thm:F}\\
\hyperref[thm:G]{Theorem G} & Resolvent tests for state and spacetime bounds & \pageref{thm:G}\\
\bottomrule
\end{tabularx}\par}

\medskip
\begin{center}
\begin{tikzpicture}[
  sec/.style={draw=black!70,rounded corners=2pt,fill=softgray,align=center,inner sep=4pt,font=\footnotesize,text width=34mm,minimum height=10mm},
  >=Stealth]
 \node[font=\footnotesize\itshape,anchor=west] at (-1.85,2.25) {Euclidean propagators, oscillatory integrals and Helmholtz waves};
 \node[sec] (s3) at (0,1.2) {\S\ref{sec:fixedtime}\ \ Fixed time,\\ dispersion};
 \node[sec] (s4) at (4.6,1.2) {\S\ref{sec:dyadic}\ \ Annular bounds};
 \node[sec] (s5) at (4.6,-0.4) {\S\ref{sec:nondeg}\ \ Nondegenerate\\ phases};
 \node[sec] (s6) at (9.2,-0.4) {\S\ref{sec:curved}\ \ Curved phases,\\ Gaussian energy};
 \node[sec] (s7) at (0,-0.4) {\S\ref{sec:helm}\ \ Helmholtz\\ waves};
 \node[sec] (crit) at (9.2,1.2) {\S\ref{critsec}--\ref{compact}\\ Critical smoothing};
 \node[font=\footnotesize\itshape,anchor=west] at (-1.85,-1.7) {Abstract generators and applications};
 \node[sec] (s8) at (0,-2.75) {\S\ref{sec:sectorial}\ \ Generation and\\ maximal regularity};
 \node[sec] (s10) at (4.6,-2.75) {\S\ref{euler}\ \ Resolvent powers};
 \node[sec] (s9) at (9.2,-2.75) {\S\ref{sec:applications}\ \ Spacetime bounds\\ and critical systems};
 \draw[->] (s3)--(s4);
 \draw[->] (s4)--(crit);
 \draw[->] (s3)--(s7);
 \draw[->] (s3.south east)--(s5.north west);
 \draw[->] (s5)--(s6);
 \draw[->] (s6)--(s9);
 \draw[->] (s8)--(s10);
 \draw[->] (s10)--(s9);
\end{tikzpicture}
\captionsetup{hypcap=false}\captionof{figure}{Routes through the paper. The arrows indicate which arguments can be read together. Table~\ref{tab:overview} on page~\pageref{tab:overview} lists the results by subject.}\label{fig:leitfaden}
\end{center}

\clearpage
\section{Introduction}\label{sec:intro}
\subsection{Which estimates survive a change of coefficients?}
The example on page~\pageref{opening} separates two questions. Can we bound the state at a prescribed time? Can we bound the whole orbit in a spacetime norm? Even for the free equation, the second bound can hold when the first fails.

We study these questions for Schr\"odinger and wave equations of the form
\begin{align}
 iu'(t)+Au(t)&=f(u(t)),&u(0)&=\alpha,\label{eq:schr}\\
 u''(t)+Au(t)&=f(u(t)),&u(0)&=\alpha,\quad u'(0)=\beta.\label{eq:wave}
\end{align}
Here $A$ acts on a Banach space $E$. In the Euclidean examples $E=L^p(\R^d;X)$, with coefficient space $X$. We first replace $f(u)$ by a given source $F(t)$ and ask what the linear evolution controls.

\topic{General operators}
For a nonnegative self-adjoint $A$ on a Hilbert space, the spectral theorem supplies $e^{itA}$ and $\cos(t\sqrt A)$. On a Banach space even a bounded holomorphic calculus need not give an oscillatory group (Proposition~\ref{prop:jordan}). Theorem~\ref{thm:F} identifies the obstruction to maximal regularity. For sectorial $A$, Theorem~\ref{thm:G} tests growth after smoothing the data. When the growth bound holds, the same resolvent powers give the best spacetime constant.

\topic{Specific propagators}
For the free equations we can evaluate the bounds in terms of $X$. Fixed-time dispersion tests the Fourier transform, while the half-wave on the line tests the Hilbert transform. In higher dimensions wave propagation on $L^2(X)$ forces $X$ to be Hilbertian (Figure~\ref{fig:thresholds}). For Lebesgue and Schatten coefficients, Theorem~\ref{thm:B} gives the sharp loss on each frequency band. Theorems~\ref{critical} and~\ref{waveclosed} decide when these bounds sum at the critical order. For compact metric perturbations, Theorem~\ref{schr} settles the Schr\"odinger case. The corresponding wave threshold remains open (Problem~\ref{prob:A}).

\begin{figure}[!htb]\centering
\begin{tikzpicture}[
  box/.style={draw=black!70,rounded corners=3pt,fill=softgray,align=center,inner sep=5pt,text width=#1},
  box/.default=50mm,>=Stealth]
\node[box=98mm] (H) at (0,3.40) {\textbf{Hilbertian}\\[2pt]\footnotesize Fixed-time Schr\"odinger propagation on $L^2(X)$\\Wave propagation on $L^2(X)$ in $d\ge2$\\Full $L^2$ decay for nondegenerate phases\\Mean-square growth for all $L^2$ Herglotz densities};
\node[box=56mm] (U) at (-3.35,0.95) {\textbf{UMD}\\[2pt]\footnotesize Half-wave on $L^2(\R;X)$\\or unsmoothed sine on the line};
\node[box=56mm] (F) at (3.35,0.95) {\textbf{Fourier type $p$}\\[2pt]\footnotesize Schr\"odinger dispersion\\$e^{it_0\Delta}:L^p(X)\to L^{p'}(X)$};
\node[box=98mm] (B) at (0,-1.20) {\textbf{Every Banach space}\\[2pt]\footnotesize Cosine on the line, propagation on a fixed annulus\\and Gaussian representation of Helmholtz waves};
\draw[->] (H) -- (U); \draw[->] (H) -- (F);
\draw[->] (U) -- (B); \draw[->] (F) -- (B);
\end{tikzpicture}
\caption{Each test in the upper three boxes characterizes the property above it. The arrows denote implications. Here $t_0\ne0$ and $1\le p\le2$. See Theorems~\ref{thm:A}, \ref{thm:C} and~\ref{thm:E} and Lemma~\ref{lem:kernels}.}\label{fig:thresholds}
\end{figure}

\topic{Nonlinear equations}
For \eqref{eq:schr}, suppose $iA$ generates a strongly continuous group. For \eqref{eq:wave}, suppose $A=B^2$ and $iB$ generates such a group. The initial spaces are $E$ and $D(B)\times E$, respectively. In both cases locally Lipschitz $f:E\to E$ gives local mild well-posedness, and globally Lipschitz $f$ gives global solutions (Theorem~\ref{thm:mild}). Theorems~\ref{thm:decoupledS} and~\ref{thm:decoupledW} use scalar critical theory to obtain large-data scattering for the decoupled defocusing cubic Schr\"odinger and quintic wave systems.

\Needspace{13\baselineskip}
\subsection{Main results}
We first define Fourier operators on finite tensors and extend them by density for finite source exponents. The coefficient space is complex and nonzero. We write $D=-i\nabla$, $|D|=(-\Delta)^{1/2}$, and use the unitary Fourier convention of Section~\ref{sec:prelim}. A Banach space is \emph{Hilbertian} if it is isomorphic to a Hilbert space. Definition~\ref{def:fouriertype} recalls Fourier type and the UMD property.

\medskip\noindent\textbf{Propagation at a fixed time.} The first theorem classifies the free propagators at a single nonzero time, without frequency localization.

\Needspace{5\baselineskip}
\begin{maintheorem}\label{thm:A}
Let $X\ne\{0\}$ and fix $t_0\ne0$. All operators below are evaluated at $t_0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $1\le p,q\le\infty$, the Schr\"odinger estimate $e^{it_0\Delta}:L^p(X)\to L^q(X)$ on finite Schwartz tensors holds if and only if $q=p'$, $1\le p\le2$, and $X$ has Fourier type $p$. Its operator norm is $|2t_0|^{-d(1/p-1/2)}\mathcal F_{p,d}(X)$, where $\mathcal F_{p,d}(X)$ is the norm of the Fourier transform from $L^p(\R^d;X)$ to $L^{p'}(\R^d;X)$. In particular, boundedness on $L^p(X)$ forces $p=2$ and a Hilbertian $X$.
\item Let $1<p,q<\infty$. Each of the half-wave, the cosine and the unsmoothed sine maps $L^p(X)$ to $L^q(X)$ only if $p=q$. For $d\ge2$, boundedness of any one of them is equivalent to $p=q=2$ and a Hilbertian $X$.
\item Let $d=1$, $p=q$ and $1<p<\infty$. The half-wave and the unsmoothed sine are bounded exactly when $X$ is UMD. The cosine is the average of two translations, a contraction for every $X$ and every $1\le p\le\infty$.
\end{enumerate}
In all the positive cases with $p=q$ the propagators are bounded uniformly in time.
\end{maintheorem}

Completing the square reduces the Schr\"odinger propagator at a fixed time to a Fourier transform, a dilation and two phase factors of modulus one. The wave equation is linked to the same transform through a limit in the transverse variables. After modulation and translation, a narrow wave packet in dimension $d$ evolves in the limit by the Schr\"odinger group in dimension $d-1$. This explains the exceptional role of the line. Theorems~\ref{thm:schr-rigidity}, \ref{thm:wave-rigidity}, \ref{thm:one-d}, \ref{thm:fouriertype} and~\ref{thm:wave-cross} prove the assertions in Table~\ref{tab:rigidity}.

\begin{table}[!htb]\centering\small
\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\textwidth}{@{}p{.41\textwidth}Y@{}}
\toprule
Full propagator, $t_0\ne0$ & Exact condition for $L^p(X)\to L^q(X)$\\\midrule
$e^{it_0\Delta}$, $d\ge1$ & $q=p'$, $1\le p\le2$, and Fourier type $p$ of $X$.\\
Half-wave, cosine, unsmoothed sine, $d\ge2$ & $p=q=2$ and $X$ isomorphic to a Hilbert space.\\
Half-wave, unsmoothed sine, $d=1$ & $p=q$ and $X$ UMD.\\
Cosine, $d=1$ & $p=q$, arbitrary Banach space $X$.\\\bottomrule
\end{tabularx}
\caption{Propagation at a fixed time (Theorem~\ref{thm:A}). The wave rows concern $1<p,q<\infty$. The regularized sine is not included. For $L^a$ as in Theorem~\ref{thm:B} and for Schatten classes uniformly in matrix size, the Schr\"odinger row becomes $1\le p\le\min(a,a')$, $q=p'$, by Proposition~\ref{prop:fouriertype}.}\label{tab:cross-rigidity}\label{tab:rigidity}
\end{table}
\FloatBarrier

For the space $X=\ell^{4/3}$ from page~\pageref{opening}, Theorem~\ref{thm:A} gives two different conclusions at the same time $t_0$. By Proposition~\ref{prop:fouriertype}, the space has Fourier type $4/3$. Hence in two dimensions
\[
       \|e^{it_0\Delta}f\|_{L^4_x(X)}
            \lesssim |t_0|^{-1/2}\|f\|_{L^{4/3}_x(X)} .
\]
At $p=q=2$ no finite bound is possible. Thus we can have both fixed-time dispersion and a spacetime estimate with Gaussian data on a space where the state estimate fails.

\Needspace{20\baselineskip}
\medskip\noindent\textbf{Frequency localization.} On an annulus in frequency the propagators have integrable kernels, so they are bounded on every Banach space. The next theorem gives the sharp dependence on the scale and on the coefficient exponent.

\begin{maintheorem}\label{thm:B}
Let $1<p\le q<\infty$, $1<a<\infty$, and let $X=L^a(\Omega)$, where $\Omega$ contains arbitrarily many disjoint sets of positive finite measure, or $X=\Sh^a$ on an infinite-dimensional Hilbert space. Fix a nonzero smooth annular cutoff $P_R=\chi(D/R)$. Write
\[
 \delta=\frac1p-\frac1q,\qquad D_a=\left|\frac1a-\frac12\right|,\qquad
 \Lambda_k=\max\left\{ k\left(\frac1q-\frac12\right),\
 k\left(\frac12-\frac1p\right),\ kD_a-d\delta\right\}.
\]
Then, uniformly for $R>0$ and $t\in\R$,
\begin{align*}
 \norm{e^{it\Delta}P_R}_{L^p(X)\to L^q(X)}&\asymp R^{d\delta}(1+|t|R^2)^{\Lambda_d},\\
 \norm{e^{it|D|}P_R}_{L^p(X)\to L^q(X)}&\asymp R^{d\delta}(1+|t|R)^{\Lambda_{d-1}}.
\end{align*}
For finite matrices the upper estimates are uniform in the size and the lower estimates refer to the supremum over sizes. At a fixed nonzero time the sharp dyadic derivative orders are
\begin{align*}
 s_{\rm S}&=d\max\left\{\left|\frac1p+\frac1q-1\right|,\ 2\left|\frac1a-\frac12\right|-\delta\right\},\\
 s_{\rm W}&=\max\left\{\frac{d+1}{2}\delta+\frac{d-1}{2}\left|\frac1p+\frac1q-1\right|,\ (d-1)\left|\frac1a-\frac12\right|\right\}.
\end{align*}
At a fixed nonzero time, $\sin(t|D|)/|D|$ has sharp high-frequency order $s_{\rm W}-1$.
\end{maintheorem}

The first two terms in $\Lambda_k$ come from the scalar estimates. The third records the effect of the coefficient exponent $a$ after the gain $d\delta$ in spatial integrability. The largest of the three determines the bound. In particular, for $p=q$,
\[
   \Lambda_k=k\max\{|1/p-1/2|,|1/a-1/2|\}.
\]
For the wave, the parameter $k=d-1$ counts the curved directions. The spatial dilation still takes place in dimension $d$.

The proof of Theorem~\ref{thm:dyadic} interpolates along rays from the Hilbert point in the three reciprocal exponents. Spherical averaging gives the additional wave estimate. Fixed packets, their adjoints and translated coefficient packets prove sharpness. Corollaries~\ref{cor:diagonal-law} and~\ref{cor:domains} explain which conclusions survive summation or a limit as $t$ tends to zero.

\Needspace{15\baselineskip}
\medskip\noindent\textbf{Summing the annuli.}
For $X$ as in Theorem~\ref{thm:B} and $1<p=q<\infty$ put $A=-\Delta$ and $D_*=\max\{|1/p-1/2|,|1/a-1/2|\}$. For $s,\nu\ge0$, the exact conditions for
\[
      \|(I+A)^{-s}V(t)\|_{\Lop(L^p(X))}\lesssim (1+|t|)^\nu
\]
are $s\ge s_*$ and $\nu\ge\nu_*$, with the single exception indicated below.

\begin{center}
\small
\renewcommand{\arraystretch}{1.35}
\begin{tabularx}{\linewidth}{@{}lccY@{}}
\toprule
$V(t)$ & $s_*$ & $\nu_*$ & Attainment of $s_*$\\
\midrule
$e^{itA}$ & $dD_*$ & $dD_*$ & Except when $a=p'\ne2$\\
$e^{it\sqrt A}$ & $(d-1)D_*/2$ & $(d-1)D_*$ & Always\\
$\cos(t\sqrt A)$ & $(d-1)D_*/2$ & $(d-1)D_*$ & Always\\
\bottomrule
\end{tabularx}
\end{center}

For the wave, summing the annuli costs no additional derivatives. The same holds for the Schr\"odinger group except when $a=p'\ne2$ (Theorems~\ref{critical} and~\ref{waveclosed}). On that line the logarithmic weight $(\log(2+A))^{-\beta}$ restores the endpoint precisely for $\beta>|1-2/p|$ (Corollary~\ref{logeq}). The spatial derivative order is $2s$.

For instance, let $d=3$, $p=4$ and $a=4/3$. The wave estimate holds at half a derivative. The Schr\"odinger estimate holds above $3/2$ derivatives and, with the logarithmic weight, at $3/2$ derivatives exactly when $\beta>1/2$.

The Schr\"odinger row and its logarithmic correction persist for smooth real symmetric uniformly elliptic $A=-\operatorname{div}(g\nabla)$ on $\R^d$, $d\ge2$, with $g=I$ outside a compact set. Theorem~\ref{schr} and Corollary~\ref{compactlog} require no nontrapping hypothesis. For the perturbed cosine we give bounds in Section~\ref{wavebounds}.

\Needspace{14\baselineskip}
\medskip\noindent\textbf{Oscillatory integral operators.} The third theorem concerns operators
\[
 T_\lambda f(x)=\int e^{i\lambda\varphi(x,y)}a(x,y)f(y)\dd y,\qquad\lambda\ge1,
\]
with a smooth real phase and a smooth compactly supported amplitude. For square phases, $x,y\in\R^d$, it gives the exact rate of decay.

\begin{maintheorem}\label{thm:C}
Suppose $x,y\in\R^d$ and the phase has a nondegenerate mixed Hessian on the support of the amplitude. For Lebesgue coefficients $L^b$ as in Theorem~\ref{thm:B} and Schatten coefficients $\Sh^b$, $1<b<\infty$, every such operator with a smooth operator-valued amplitude satisfies, for $1<p,q<\infty$,
\[
 \norm{T_\lambda}_{L^p(X)\to L^q(X)}\lesssim \lambda^{-d\min\{1/p',1/q,1/b,1/b'\}}.
\]
This exponent is optimal over the class of phases and amplitudes, uniformly in the coefficient dimension. On the conjugate line $q=p'$, $1\le p\le2$, the scalar rate $\lambda^{-d/p'}$ holds for all such operators exactly when $p\le\min(b,b')$. For an arbitrary Banach space $X$ this scalar rate requires Fourier type $p$, and at $p=2$ it holds for all such operators exactly when $X$ is Hilbertian.
\end{maintheorem}

At $p=q=2$ the decay exponent is $d\min(1/b,1/b')$. Taking $b=4$ halves the scalar exponent $d/2$. The Fourier phase $x\cdot y$ already detects this loss.

Theorem~\ref{thm:nondeg-cross} interpolates the scalar nondegenerate estimate on compact supports. Disjoint coefficients give the lower bounds. Theorem~\ref{thm:nondeg} proves the Fourier type obstruction, and Lemma~\ref{lem:amplitude} treats operator-valued amplitudes.

\medskip\noindent\textbf{Curved phases.} For rectangular phases, $x\in\R^d$ and $y\in\R^{d-1}$, the decay depends on curvature, and the coefficient geometry interacts with the Gaussian energy. The next theorem gives the exact range for each data norm.

\begin{maintheorem}\label{thm:D}
Let $d\ge2$ and $1\le\kappa\le d-1$. Consider the phases of Section~\ref{sec:curved} with at least $\kappa$ nonzero principal curvatures. Put
\[
 q_\kappa=2+4/\kappa,\qquad b_\kappa=2(\kappa+2)/(\kappa+3).
\]
For $X=L^a(\Omega)$ with the disjoint-set assumption of Theorem~\ref{thm:B}, $1\le a<\infty$, the estimate
\[
  \|T_\lambda f\|_{L^{q_\kappa}(X)}\lesssim
            \lambda^{-d/q_\kappa}\|f\|_{\mathcal D}
\]
holds for every such phase and smooth compactly supported operator-valued amplitude exactly in the following ranges.
\[
 \begin{array}{rcl}
 \mathcal D=L^2(\R^{d-1};X) &\quad& b_\kappa\le a\le q_\kappa,\\
 \mathcal D=\ga(L^2(\R^{d-1}),X) && 1\le a\le q_\kappa .
 \end{array}
\]
For $d=2,3$ and $\kappa=d-1$, the Bochner equivalence also holds for $X=\Sh^a$, $1<a<\infty$.
\end{maintheorem}

For Lebesgue coefficients the Gaussian norm removes the lower restriction on $a$ and preserves the upper endpoint. At full curvature the Bochner intervals are $[3/2,6]$ in dimension two and $[8/5,4]$ in dimension three. The latter governs the spacetime estimate on page~\pageref{opening} and sharp spectral projections on $\mathbb S^3$ for both coefficient scales.

For Gaussian data we use Bak and Seeger's scalar endpoint \cite{BakSeeger}. For Bochner data we use Frank and Sabin's weighted Schatten estimates \cite{FSosc} and an energy and decay argument (Corollary~\ref{cor:curved-gamma-iff}, Theorem~\ref{threeest} and Corollary~\ref{rankcf}). Splitting an alternating trace into consecutive products gives the upper Schatten endpoint in Theorem~\ref{mat}. Corollary~\ref{sphere} applies it to the sphere.

\Needspace{18\baselineskip}
\medskip\noindent\textbf{Helmholtz waves.} Let $\sigma$ denote surface measure on $\mathbb S^{d-1}$. For $g\in L^2(\sigma;X)$ the Herglotz wave
\[
 \mathcal Eg(x)=\int_{\mathbb S^{d-1}}e^{ix\cdot\omega}g(\omega)\dd\sigma(\omega)
\]
solves $\Delta u+u=0$. The Agmon--H\"ormander functional
\[
 A(u)=\sup_{R\ge1}\left(\frac1R\int_{B_R}\norm{u(x)}^2\dd x\right)^{1/2}
\]
measures its mean square on balls. For scalar solutions, $A(u)<\infty$ holds exactly for Herglotz waves of square-integrable densities \cite{HW,AH}. Write $\mathcal G_{B_R}(u)$ for the Gaussian norm of $u$ on the ball $B_R$, $\mathcal G_\sigma(g)$ for the Gaussian norm of a density, and $\ga_\infty$ for the $\gamma$-summing operators (Section~\ref{sec:helm}). For an operator density $T$ we use $\mathcal ET(x)=T(\omega\mapsto e^{ix\cdot\omega})$.

\begin{maintheorem}\label{thm:helm}\label{thm:E}
Let $d\ge2$. A solution is a smooth $u:\R^d\to X$ with $\Delta u+u=0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A(\mathcal Eg)<\infty$ for every $g\in L^2(\sigma;X)$ if and only if $X$ is Hilbertian. In that case the solutions with $A(u)<\infty$ are exactly the Herglotz waves of densities in $L^2(\sigma;X)$.
\item The identity
\[
 \lim_{R\to\infty}\frac1R\int_{B_R}\norm{\mathcal Eg(x)}^2\dd x=c_d\norm g_{L^2(\sigma;X)}^2,\qquad c_d=2(2\pi)^{d-1},
\]
holds for every smooth finite tensor $g$ if and only if the norm of $X$ is given by an inner product.
\item For every $X$, a solution satisfies $\sup_{R\ge1}R^{-1/2}\mathcal G_{B_R}(u)<\infty$ if and only if $u=\mathcal ET$ for an operator $T\in\ga_\infty(L^2(\sigma),X)$. The operator $T$ is unique, and $R^{-1}\mathcal G_{B_R}(u)^2\to c_d\norm T_{\ga_\infty}^2$. One may replace $\ga_\infty$ by $\ga$ for all such solutions if and only if $X$ contains no isomorphic copy of $c_0$.
\item For smooth finite tensors $g$, the bound $A(\mathcal Eg)\lesssim\mathcal G_\sigma(g)$ holds if and only if $X$ has cotype $2$, and the bound $\mathcal G_\sigma(g)\lesssim A(\mathcal Eg)$ holds if and only if $X$ has type $2$.
\end{enumerate}
\end{maintheorem}

An equivalent Hilbert norm suffices in (i), while (ii) determines the given norm. In (iii) all the densities are radonifying precisely when $X$ contains no isomorphic copy of $c_0$. For the proofs see Theorems~\ref{thm:boch} and~\ref{thm:herg} and Proposition~\ref{prop:typecotype}.

\topic{From Hermite coefficients to Helmholtz waves}
Let $1<p\le 2(d+1)/(d+3)$ and set $u_f=\mathcal E(\widehat f|_{\mathbb S^{d-1}})$. For smooth compactly supported finite tensors $f$, part (iii) and the intrinsic restriction theorem \cite[Theorem~1.1]{I} give
\[
 X\text{ satisfies }(\mathrm H_{d,p})
 \quad\Longleftrightarrow\quad
 \lim_{R\to\infty}R^{-1/2}\mathcal G_{B_R}(u_f)
       \lesssim\|f\|_{L^p(\R^d;X)}\quad\text{for all }f .
\]
Remark~\ref{rem:restriction-link} defines $(\mathrm H_{d,p})$ and shows that the limit equals $\sqrt{c_d}\,\mathcal G_\sigma(\widehat f|_{\mathbb S^{d-1}})$.

\Needspace{14\baselineskip}
\medskip\noindent\textbf{Abstract evolution.}
Return to \eqref{eq:schr} and \eqref{eq:wave} with prescribed source $F$ and zero initial data. In Theorem~\ref{thm:F} all norms are in $L^q(0,T;E)$ for fixed $T>0$ and $1\le q\le\infty$.

\begin{maintheorem}\label{thm:F}
If $iA$ generates a strongly continuous group, then
\[
              \|u'\|_q+\|Au\|_q\lesssim\|F\|_q,\qquad iu'+Au=F,
\]
holds for every $F$ if and only if $A$ is bounded. If $-A$ generates a strongly continuous cosine family, the same equivalence holds for
\[
              \|u''\|_q+\|Au\|_q\lesssim\|F\|_q,\qquad u''+Au=F .
\]
\end{maintheorem}

The obstruction is resonance. For $x\in D(A)$, forcing the Schr\"odinger equation along the orbit $F(t)=e^{itA}x$ gives $u(t)=-it e^{itA}x$. For the wave, forcing along the cosine orbit $F(t)=C(t)x$ gives $u(t)=\tfrac t2\int_0^t C(r)x\dd r$. Theorems~\ref{thm:maxregS} and~\ref{thm:maxregW} show how these two tests force $A$ to be bounded.

\topic{Resolvent tests for the two equations}
How much smoothing of the data suffices to control the solution? Let $A$ be densely defined and sectorial of angle $<\pi$ on a complex Banach space $E$. Fix $s,\nu\ge0$ and write $C_s=(I+A)^{-s}$. For $t\ge0$ let $U(t)x$ denote the homogeneous solution with initial value $C_s x$ and, for the wave, zero initial velocity. The choice $s=0$ leaves the data unchanged.

For $N=2^j$ and $0\le k\le N^2$ set
\[
 V_{N,k}=
 \begin{cases}
 (I-iA/N)^{-k}C_s &\text{for \eqref{eq:schr}},\\[3pt]
 \tfrac12\big[(I-i\sqrt A/N)^{-k}+(I+i\sqrt A/N)^{-k}\big]C_s
       &\text{for \eqref{eq:wave}} .
 \end{cases}
\]
Write $M_{s,\nu}$ for the least $M$ such that a strongly continuous regularized solution family in the sense of Section~\ref{sec:steps} satisfies $\|U(t)\|\le M(1+t)^\nu$. Set $M_{s,\nu}=\infty$ if no such family exists with a finite bound. A missing resolvent gives an infinite test value at that scale.

\begin{maintheorem}\label{thm:G}
For either equation,
\[
  M_{s,\nu}=\lim_{j\to\infty}\max_{0\le k\le N^2}
                    \frac{\|V_{N,k}\|}{(1+k/N)^\nu}.
\]
If $M_{s,\nu}<\infty$, then for every lower semicontinuous extended seminorm $\Phi$ on $E$ and every $1\le Q<\infty$,
\[
 \sup_{\|x\|_E\le1}\left(\int_0^\infty\Phi(U(t)x)^Q\dd t\right)^{1/Q}
   =\lim_{j\to\infty}\sup_{\|x\|_E\le1}
       \left(\frac1N\sum_{k=1}^{N^2}\Phi(V_{N,k}x)^Q\right)^{1/Q}.
\]
Both identities allow the value infinity.
\end{maintheorem}

The maximum tests the growth of the state. Once that bound holds, the sum measures a single orbit, with the same initial vector $x$ at every step. For example, $\Phi(v)=\|v\|_{L^R_x(X)}$ gives the optimal $L^Q_tL^R_x(X)$ constant. For the wave we average the two signs before applying the norm or the seminorm. Theorems~\ref{EulerT} and~\ref{observe} also cover the individual half-waves and the opposite Schr\"odinger sign.

The free Schr\"odinger equation illustrates why the hypothesis $M_{s,\nu}<\infty$ matters. On $L^2(\R^2;\ell^{8/5})$ the $L^4_{t,x}$ estimate holds even though the unsmoothed state bound fails at every nonzero time. In this case \eqref{resST} tests both time directions directly on finite tensors. Theorem~\ref{thm:G} tests a given operator on its state space. A classification by separate conditions on $A$ and $X$ remains open.

\subsection{Related work}
\topic{Fixed times and smoothing}
Theorem~\ref{thm:A} draws on H\"ormander \cite{Hormander}, Kwapie\'n \cite{Kwapien}, Burkholder and Bourgain \cite{Burkholder,Bourgain} and the theory of vector-valued Fourier multipliers \cite{GC1998,DominguezVeraar,HNVW,RozendaalVeraar}. Peral and Miyachi \cite{Peral,Miyachi} established the classical scalar losses. D'Abbicco and Ebert \cite[Theorems~1--3]{DAbbiccoEbert} give sharp scalar bounds between different exponents, including interior Sobolev endpoints. For the wave we also use spherical averaging \cite{Littman,StrichartzSphere}. Our question is how the input, output and coefficient exponents jointly determine the loss, uniformly in the matrix size. For related mixed-norm and vector-valued estimates see \cite{HerzRiviere,GaschMaligranda,Park,Mattsson,GirardiWeis}.

\topic{Curvature and Helmholtz waves}
We use the scalar endpoint of Bak and Seeger \cite{BakSeeger} and the weighted estimates of Frank and Sabin \cite{FSosc}. Related vector-valued results appear in M\"uller \cite{MuellerICM} and Mattsson \cite{Mattsson}. Hartman and Wilcox \cite{HW} and Agmon and H\"ormander \cite{AH} established the classical theory of Herglotz waves. For its Gaussian counterpart we use the theory of radonifying operators \cite{vN,HNVW2}.

\topic{Evolution and applications}
For the relation between functional calculus, cosine families and groups see \cite{ArendtLaplace,CioranescuKeyantuo,HaaseCos,RozendaalGroup}. Earlier obstructions to maximal regularity appear in \cite{ChyanShawPiskarev,JSW}. The scalar-contraction comparison of \cite{SobComp} supplies the model in Proposition~\ref{modelerror}. We include the upper bound needed for Proposition~\ref{waveedge} in its proof. Section~\ref{sec:applications} uses classical Strichartz estimates and scalar critical scattering \cite{KeelTao,Dodson,BahouriGerard}. Remark~\ref{rem:shakhmurov} discusses the Hilbert norm in an earlier estimate of the first author \cite{Shakhmurov}.

\section{Preliminaries}\label{sec:prelim}
We generally use $p,q$ for spatial exponents in propagation estimates and $a$ for the coefficient exponent. In a spacetime norm $L_t^Q L_x^R(X)$, $Q$ always refers to time. Table~\ref{tab:dictionary} separates the assumptions on $X$ from those on the generator.

\begin{table}[!htb]\centering\small
\caption{Tests on the coefficient space and on the generator.}\label{tab:dictionary}
\begin{tabularx}{\linewidth}{@{}P{.33\linewidth}Y@{}}
\toprule
Test & Geometric or operator condition\\\midrule
Fourier transform $L^p\to L^{p'}$ & Fourier type $p$. At $p=2$ this is equivalent to $X$ being Hilbertian.\\[3pt]
Hilbert transform on $L^p(X)$ & UMD for one, equivalently every, $1<p<\infty$.\\[3pt]
Unitary action on $\ga(L^2,X)$ & Every scalar unitary acts isometrically for every $X$ by \eqref{eq:ideal}.\\[3pt]
Equivalent quadratic energy & $X$ is Hilbertian (Proposition~\ref{prop:energy}).\\[3pt]
Herglotz representation & The classical criterion requires a Hilbertian space. Gaussian energy gives an operator density for every $X$ (Theorem~\ref{thm:E}).\\[3pt]
Generation of $e^{itA}$ & A bounded $H^\infty$ calculus alone does not suffice, even on Hilbert space (Proposition~\ref{prop:jordan}).\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Conventions}
All Banach spaces used for Fourier multipliers are complex and nonzero. We first work with finite sums of scalar Schwartz functions times vectors of $X$, denoted by $\Sch(\R^d)\otimes X$. This class is dense in the Bochner spaces with finite exponent. We use the unitary Fourier convention
\[
 \widehat f(\xi)=(2\pi)^{-d/2}\int_{\R^d}e^{-ix\cdot\xi}f(x)\dd x.
\]
Thus $D=-i\nabla$, $|D|=(-\Delta)^{1/2}$, and $e^{it\Delta}$ has symbol $e^{-it|\xi|^2}$. If $A=-\Delta$, equation \eqref{eq:schr} as written has group $e^{itA}=e^{-it\Delta}$. The usual convention $iu_t+\Delta u=F$ has group $e^{it\Delta}$. Changing the sign of time does not affect the linear bounds. We keep the sign appropriate to each displayed evolution.

For $1\le p\le\infty$, $p'$ is the conjugate exponent, with the usual endpoint conventions. The notation $\Sh^a$ (also written $S^a$) denotes the Schatten class on a separable Hilbert space. For $a=\infty$ in interpolation arguments we use finite matrices with the operator norm. Constants in Schatten estimates are uniform in matrix size. We call $L^a(\Omega)$ \emph{rich} if $\Omega$ contains arbitrarily many disjoint measurable sets of positive finite measure. Their normalized indicators span isometric copies of $\ell_n^a$ for all $n$. We use this assumption only for sharpness.

A Banach space $X$ is \emph{Hilbertian}, written $X\simeq H$, if it is isomorphic to a Hilbert space $H$.

Table~\ref{tab:notation} lists recurring symbols. In Section~\ref{transfer}, $q$ denotes the full-curvature exponent. The letter $J$ denotes different operators in Sections~\ref{modelsteps} and~\ref{newwave}.

\begin{table}[!htb]\centering\small
\caption{Notation used in several sections.}\label{tab:notation}
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}P{.27\linewidth}YP{.2\linewidth}@{}}
\toprule
Symbol & Meaning & See\\\midrule
$p,q$ & spatial input and output exponents & Theorem~\ref{thm:A}\\
$a,\ X_a$ & coefficient exponent and corresponding $L^a$ or $\Sh^a$ space & Sections~\ref{sec:prelim}, \ref{critsec}\\
$Q,R$ & time and space exponents in $L^Q_tL^R_x(X)$ & Section~\ref{sec:prelim}\\
$D_p,\ D_a,\ D_*$ & $|1/p-1/2|$, $|1/a-1/2|$ and their maximum & Section~\ref{critsec}\\
$\delta,\ \Lambda_k$ & integrability gain $1/p-1/q$ and growth exponent on an annulus & Theorem~\ref{thm:B}\\
$s_*,\ \nu_*$ & critical smoothing order and time exponent & Section~\ref{sec:intro}\\
$\kappa,\ q_\kappa,\ b_\kappa$ & number of curved directions and the two Bochner endpoints & Theorem~\ref{thm:D}\\
$h,\ q,\ b,\ \alpha$ & full-curvature values $d-1$, $q_{d-1}$, $b_{d-1}$, $(d-1)/(2(d+1))$ & Section~\ref{transfer}\\
$K_r(X)$ & Schatten amplification constant & \eqref{ampl}\\
$\Gamma_X=\ga(L^2,X)$ & Gaussian data space & Definition~\ref{def:gamma}\\
$A(u),\ \mathcal G_{B_R},\ \mathcal G_\sigma,\ c_d$ & mean-square bound, Gaussian norms and energy constant & Theorem~\ref{thm:E}\\
$M_{s,\nu},\ V_{N,k}$ & optimal growth constant and implicit Euler approximants & Theorem~\ref{thm:G}\\
$J$ & $(I+A)^{-d\delta/2}$ and $(I-\Delta)^{1/2}$, respectively & Sections~\ref{modelsteps}, \ref{newwave}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Fourier type and UMD}
Two classical properties measure how far the vector-valued Fourier transform and Hilbert transform behave as in the scalar case.

\begin{definition}\label{def:fouriertype}
A Banach space $X$ has Fourier type $p$, $1\le p\le2$, if the Fourier transform extends boundedly from $L^p(\R;X)$ to $L^{p'}(\R;X)$. The same exponent is obtained in any fixed finite dimension. The space $X$ is UMD if for one (equivalently every) $1<q<\infty$ the martingale difference transforms by deterministic signs are uniformly bounded on $L^q$ of $X$-valued martingales.
\end{definition}
These definitions and their geometric characterizations are classical \cite{GC1998,HNVW,RozendaalVeraar}. The equivalence of Fourier type in different dimensions follows by applying the one-dimensional Fourier transform successively and using Minkowski's inequality to exchange an inner $L^{p'}$ and an outer $L^p$, since $p\le p'$. The converse follows by testing on a product with fixed nonzero scalar factors. We use the following two classical facts.
\begin{enumerate}[label=(\roman*)]
\item Boundedness of $\F$ on $L^2(\R;X)$ is equivalent to $X$ being isomorphic to a Hilbert space \cite{Kwapien}. This is a geometric characterization, not a claim that the given norm is itself a Hilbert norm.
\item Boundedness of the Hilbert transform on $L^p(\R;X)$ for one $1<p<\infty$ is equivalent to UMD \cite{HNVW}. Its symbol is $-i\operatorname{sgn}\xi$ in the stated Fourier convention.
\end{enumerate}

\subsection{Gaussian energy}
Gaussian norms replace the square integrals of the Hilbert case. They are defined as follows.

\begin{definition}\label{def:gamma}
If $H$ is Hilbert, the Gaussian radonifying norm of a finite-rank operator $T:H\to X$ is
\[
 \norm{T}_{\ga(H,X)}=\left(\E\norm{\sum_j g_jTh_j}_X^2\right)^{1/2},
\]
where $(h_j)$ is an orthonormal basis of the orthogonal complement of $\ker T$, and the $g_j$ are independent standard circular complex Gaussians. Completion gives $\ga(H,X)$. Its ideal property is
\begin{equation}\label{eq:ideal}
 \norm{ATB}_{\ga(K,Y)}\le\norm{A}_{\Lop(X,Y)}\norm{T}_{\ga(H,X)}\norm{B}_{\Lop(K,H)}.
\end{equation}
\end{definition}
The Gaussian ideal property and Gaussian moment equivalence are standard \cite{HNVW2}. For completeness, the right-composition estimate in \eqref{eq:ideal} follows for finite-dimensional initial spaces by normalizing $\norm B\le1$. If $g$ is a standard Gaussian in $K$, then $Bg$ has covariance $BB^*\le I$ in $H$. Adding an independent Gaussian of covariance $I-BB^*$ gives a standard Gaussian in $H$. Conditional Jensen for the convex function $x\mapsto\norm{Tx}_X^2$ yields $\E\norm{TBg}^2\le\E\norm{Tg_H}^2$. Restriction to the relevant finite-dimensional ranges and approximation give the general assertion for finite-rank $T$, then completion gives it on $\ga(H,X)$. The left-composition estimate is immediate from the operator norm.

In identifying a function $f$ with its integral operator we use the conjugate Hilbert-space convention if necessary, so that the operator is linear in the Hilbert argument. Scalar unitary actions on the physical variable are then represented by precomposition with a unitary (or its transpose under this convention). Formula \eqref{eq:ideal}, applied in both directions, shows that such actions are isometric on Gaussian energy. Strong continuity follows on finite tensors and then by approximation. This differs fundamentally from the action on $L^2(\R^d;X)$.

The following identification is the Lebesgue-lattice case of the Gaussian Fubini and square-function theorem \cite{HNVW2}. We include the short finite-tensor proof for the reader.

\begin{lemma}\label{lem:square}
For $1\le a<\infty$, finite tensors $f$ with coefficients in $L^a(\Omega)$ satisfy
\[
 \norm{f}_{\ga(L^2(\R^m),L^a(\Omega))}
 \asymp_a \norm{\left(\int_{\R^m}|f(y,\cdot)|^2\dd y\right)^{1/2}}_{L^a(\Omega)}.
\]
\end{lemma}
\begin{proof}
Write $f=\sum_jh_jx_j$ with orthonormal $h_j$ in the physical $L^2$. For each coefficient point $\omega$, the scalar Gaussian sum $\sum_jg_jx_j(\omega)$ has variance $\sum_j|x_j(\omega)|^2$. By Tonelli,
\[
 \E\norm{\sum_jg_jx_j}_{L^a}^a
 =c_a\int_\Omega\left(\sum_j|x_j(\omega)|^2\right)^{a/2}\dd\omega.
\]
Gaussian moment equivalence compares the $a$-th moment with the second moment of the Banach norm, with constants depending only on $a$. Orthonormality gives the claimed physical square function. The completion yields the corresponding identification of the spaces.
\end{proof}

The Strichartz criterion of Section~\ref{sec:applications} uses a Gaussian form of cotype, which we now define.

\begin{definition}\label{def:gausscotype}
Let $2\le q<\infty$. A Banach space $X$ has \emph{Gaussian cotype $q$} if there is a constant $C$ such that
\[
 \Bigl(\sum_{j=1}^N\norm{x_j}^q\Bigr)^{1/q}\le C\Bigl(\E\norm{\sum_{j=1}^Ng_jx_j}^2\Bigr)^{1/2}
\]
for all finite families $x_1,\dots,x_N\in X$, with $g_j$ as in Definition~\ref{def:gamma}. In Proposition~\ref{prop:strichartz} the word \emph{attained} stresses that the inequality holds at the exponent $q$ itself.
\end{definition}

\section{Propagation at a fixed time}\label{sec:fixedtime}
Two reductions prove Theorem~\ref{thm:A}. Completing the square identifies Schr\"odinger dispersion with a Fourier inequality. Modulating a packet in one direction and following its centre then reduces the higher-dimensional wave to the Schr\"odinger equation in the transverse variables. We treat the one-dimensional wave separately.

\subsection{The Schr\"odinger group}

The following factorization of the free Schr\"odinger group into a chirp, a Fourier transform and a dilation is standard \cite{TaoNDE}. We fix its normalization for the necessity arguments below.

\begin{lemma}\label{lem:fresnel}
For $t\ne0$, on Schwartz finite tensors,
\begin{equation}\label{eq:fresnel}
 (e^{it\Delta}f)(x)=c_d(t)|2t|^{-d/2}e^{i|x|^2/(4t)}
 \widehat{e^{i|\cdot|^2/(4t)}f}\left(\frac{x}{2t}\right),
\end{equation}
where $|c_d(t)|=1$.
\end{lemma}
\begin{proof}
For scalar Schwartz functions the inverse Fourier transform of $e^{-it|\xi|^2}$ is the Fresnel kernel $(4\pi it)^{-d/2}e^{i|x|^2/(4t)}$ in the convolution formula. One can obtain it by first inserting $e^{-\epsilon|\xi|^2}$, evaluating the convergent Gaussian integral, and letting $\epsilon\downarrow0$ in tempered distributions. Expand $|x-y|^2=|x|^2+|y|^2-2x\cdot y$ in the convolution. The resulting integral is the Fourier transform in \eqref{eq:fresnel}, including the indicated modulus of the constant. Apply the scalar formula to each vector coefficient of a finite tensor. The integral after the chirp multiplication is absolutely convergent on that class.
\end{proof}

The factorization shows that a single Schr\"odinger operator is, up to isometries, a Fourier transform. On one exponent this forces Hilbertian geometry, as the next theorem shows.

\begin{theorem}\label{thm:schr-rigidity}
Let $1<p<\infty$, $d\ge1$, and $t_0\ne0$. Then
\[
 e^{it_0\Delta}\in\Lop(L^p(\R^d;X))
 \quad\Longleftrightarrow\quad p=2\ \text{and }X\simeq H\text{ for a Hilbert space }H.
\]
In the positive case the full group is uniformly bounded.
\end{theorem}
\begin{proof}
\pstep{Step 1. Reduction to the Fourier transform} Multiplication by either of the scalar phases in \eqref{eq:fresnel} is an invertible isometry on $L^p(X)$. The dilation is an invertible bounded map with a known scalar norm factor. Hence the fixed-time bound is equivalent to boundedness of $\F:L^p(X)\to L^p(X)$. Test on $f=h x_0$, where $x_0\in X$ has norm one. This implies the scalar inequality $\norm{\widehat h}_p\le C\norm h_p$ for every scalar Schwartz $h$.

\pstep{Step 2. Scaling forces $p=2$} For $h_R(x)=h(Rx)$, $R>0$, one has
\[
 \norm{h_R}_p=R^{-d/p}\norm h_p,\qquad
 \norm{\widehat h_R}_p=R^{-d+d/p}\norm{\widehat h}_p.
\]
The bound implies $R^{d(2/p-1)}\norm{\widehat h}_p\le C\norm h_p$ for every $R>0$. Taking both $R\to0$ and $R\to\infty$ forces $2/p-1=0$.

\pstep{Step 3. Hilbertian coefficients} Now $p=2$. Tensoring a one-dimensional test with fixed scalar normalized $L^2$ functions in the remaining variables reduces Fourier boundedness to dimension one. Kwapie\'n's theorem then yields $X\simeq H$. Conversely, if $J:X\to H$ is an isomorphism, Hilbert-valued Plancherel gives
\[
 \norm{e^{it\Delta}f}_{L^2(X)}
 \le\norm{J^{-1}}\norm{e^{it\Delta}Jf}_{L^2(H)}
 \le\norm{J^{-1}}\norm J\norm f_{L^2(X)}
\]
for every $t$. Density gives the result.
\end{proof}
Theorem~\ref{thm:schr-rigidity} is a direct consequence of classical results. The scalar obstruction belongs to the theory of oscillatory multipliers \cite{Hormander}, and the vector-valued converse is Kwapie\'n's Fourier--Plancherel characterization of Hilbert spaces \cite{Kwapien,GC1998}. The Fresnel formula identifies the two boundedness questions at a single nonzero time.

\subsection{A paraxial limit for the wave equation}

We use the following standard limiting argument for multipliers. Compare \cite[Section~4, especially Lemma~4.1]{HaaseCos}. It requires no geometry of the coefficient space.

\begin{lemma}\label{lem:limits}
Suppose bounded continuous multipliers $m_j$ have uniformly bounded $L^p(\R^d;X)$ multiplier norms, $1\le p<\infty$, and converge pointwise to $m$ away from a null set. Suppose also $\sup_j\norm{m_j}_\infty<\infty$. Then $m$ has multiplier norm at most the common bound. In particular, affine changes of frequency $m(\xi)\mapsto m(b+L\xi)$, $L$ invertible, preserve the multiplier norm.
\end{lemma}
\begin{proof}
For a finite tensor with compact smooth Fourier support, dominated convergence in the inverse Fourier integral gives pointwise convergence in $X$ of the outputs. Fatou gives the estimate for the limit. Such functions form a dense class in $L^p(X)$ for finite $p$ (cut off Schwartz Fourier transforms, then use finite tensors). For the invariance assertion, modulation by $b$ and the normalized linear change of variables $f(x)\mapsto |\det L|^{1/p}f(Lx)$ are invertible isometries. Conjugation by them produces the stated frequency change, with $L$ or its transpose chosen according to the Fourier change-of-variables formula. Applying the inverse conjugation gives equality of the norms.
\end{proof}

The next theorem gives the same conclusion for each wave operator separately in dimension two and higher. A transverse quadratic limit reduces the wave in dimension $d$ to the Schr\"odinger flow in dimension $d-1$.

\begin{theorem}\label{thm:wave-rigidity}
Let $d\ge2$, $1<p<\infty$, and $t_0\ne0$. Each of the following three conditions, separately, is equivalent to $p=2$ and $X$ isomorphic to a Hilbert space.
\[
 e^{it_0|D|}\in\Lop(L^p(X)),\qquad
 \cos(t_0|D|)\in\Lop(L^p(X)),\qquad
 \sin(t_0|D|)\in\Lop(L^p(X)).
\]
Here the sine has no $|D|^{-1}$ factor.
\end{theorem}
\begin{proof}
\pstep{Step 1. The paraxial limit of the half-wave} Write a frequency in the form $(R+\zeta,\sqrt R\,\eta)$, with $\eta\in\R^{d-1}$. For each fixed compact set of $(\zeta,\eta)$, the Taylor expansion of the square root gives
\begin{align*}
 |(R+\zeta,\sqrt R\,\eta)|
 &=R\sqrt{1+\frac{2\zeta+|\eta|^2}{R}+\frac{\zeta^2}{R^2}}\\
 &=R+\zeta+\tfrac12|\eta|^2+O(R^{-1}).
\end{align*}
The error is uniform on that compact set. If the half-wave multiplier is bounded, affine conjugation and multiplication by the unimodular constant $e^{-it_0R}$ show that the multipliers
\[
 e^{it_0(|(R+\zeta,\sqrt R\,\eta)|-R)}
\]
have uniformly bounded norms. Lemma \ref{lem:limits} shows that their limit
\[
 e^{it_0\zeta}e^{it_0|\eta|^2/2}
\]
is bounded. The first factor represents translation in the first physical variable. On a product $h(x_1)g(x')$, its effect does not change the norm of the scalar $h$. Cancelling $\norm h_p>0$ proves boundedness of the transverse Schr\"odinger multiplier $e^{it_0|\eta|^2/2}$ on $L^p(\R^{d-1};X)$. Theorem \ref{thm:schr-rigidity} applies since $d-1\ge1$.

\pstep{Step 2. The cosine alone, and the sine alone} If only the cosine is assumed bounded, choose $R_j\to\infty$ so that $t_0R_j\in2\pi\mathbb Z$. The limit of its affinely rescaled symbols is $\cos\Theta$, where $\Theta=t_0(\zeta+|\eta|^2/2)$. Choose instead $t_0R'_j\in\pi/2+2\pi\mathbb Z$ with $R'_j\to\infty$. This produces $-\sin\Theta$. Both sequences can be chosen positive also when $t_0<0$, by choosing the integers of the appropriate sign. Thus $e^{i\Theta}=\cos\Theta+i\sin\Theta$ is a bounded multiplier and the same argument applies. If only the sine is assumed bounded, the two sequences yield $\sin\Theta$ and $\cos\Theta$. This again gives the half-wave limit.

\pstep{Step 3. The converse} Conjugate to a Hilbert space and use Plancherel and the scalar boundedness of the three symbols. All three families are uniformly bounded in time in that case.
\end{proof}
The scalar obstruction and the sharp regularized wave estimates are classical \cite{Peral,Miyachi}. The point of Theorem~\ref{thm:wave-rigidity} is the converse at a single time for each of the three operators separately, obtained from a transverse quadratic limit, without assuming UMD or boundedness at all times.

The sine in Theorem~\ref{thm:wave-rigidity} carries no smoothing factor, and this is essential.

\begin{remark}\label{rem:sine}
The distinction between the unsmoothed sine and $\sin(t|D|)/|D|$ is essential. The latter is the wave velocity-data propagator, with a derivative of smoothing at high frequency, and is not covered by the necessity statement of Theorem \ref{thm:wave-rigidity}.
\end{remark}

\subsection{The exceptional one-dimensional wave}
On the line the wave operators are translations and Hilbert transforms, so they need less geometry. The next theorem makes this precise.

\begin{theorem}\label{thm:one-d}
Let $t_0\ne0$. For every Banach space $X$ and $1\le p\le\infty$,
\[
 \cos(t_0|D|)f(x)=\tfrac12\big(f(x+t_0)+f(x-t_0)\big)
\]
defines a contraction on $L^p(\R;X)$. If $1<p<\infty$, then
\[
 e^{it_0|D|}\in\Lop(L^p(\R;X))\quad\Longleftrightarrow\quad X\text{ is UMD}.
\]
The unsmoothed sine satisfies the same UMD characterization.
\end{theorem}
\begin{proof}
\pstep{Step 1. The cosine} Since $\cos(t|\xi|)=\cos(t\xi)$, the Fourier translation formula proves the first assertion. The triangle inequality proves contractivity. The $p=\infty$ formula is interpreted directly on equivalence classes of essentially bounded functions, without invoking density or strong continuity.

\pstep{Step 2. UMD implies boundedness of the half-wave} Put $\tau_t f(x)=f(x+t)$. On finite Schwartz tensors let $P_\pm$ be the multipliers with symbols $\one_{\{\pm\xi>0\}}$. The identity
\begin{equation}\label{eq:half1}
 e^{it|D|}=\tau_tP_++\tau_{-t}P_-
\end{equation}
follows by splitting the real frequency axis at zero. If $X$ is UMD, the Hilbert transform is bounded on $L^p(X)$, so $P_\pm=(I\pm i\mathcal H)/2$ are bounded. Translations are isometries and \eqref{eq:half1} gives a uniform bound for all $t$.

\pstep{Step 3. Boundedness at one time implies UMD} Suppose the half-wave at $t_0$ is bounded. Conjugating by positive dilations gives a bound at every time of the same sign. Conjugating is not needed to get the opposite sign because $e^{-it|D|}=2\cos(t|D|)-e^{it|D|}$. Thus the bound is uniform in $t$. For a finite Schwartz tensor,
\[
 \tau_{-t}e^{it|D|}f=P_+f+\tau_{-2t}P_-f.
\]
Each scalar component of $P_-f$ tends to zero at spatial infinity by the Riemann--Lebesgue lemma, since its Fourier transform is integrable. It also belongs to scalar $L^p$ for $1<p<\infty$. Letting $t\to+\infty$ gives pointwise convergence to $P_+f$. Fatou's lemma yields
\[
 \norm{P_+f}_{L^p(X)}\le C\norm f_{L^p(X)}.
\]
By density $P_+$ is bounded, and hence so is $\mathcal H=-i(2P_+-I)$. The classical Hilbert transform characterization gives UMD. Since $e^{it|D|}=\cos(t|D|)+i\sin(t|D|)$ and the cosine is always bounded in one dimension, boundedness of the sine is equivalent to boundedness of the half-wave.
\end{proof}
The cosine formula is d'Alembert's. The characterization of UMD by the Hilbert transform is due to Burkholder and Bourgain \cite{Burkholder,Bourgain,HNVW}. The reduction of bounded cosine functions on UMD spaces to groups, due to Cioranescu and Keyantuo and to Haase \cite{CioranescuKeyantuo,HaaseCos} (see \cite[Sections~4--5]{HaaseCos}), already supplies the sufficiency in this model. The converse at a single time, including the unsmoothed sine, is a short consequence of isolating translations.

\subsection{Cross-space dispersion and Fourier type}\label{sec:fouriertype}
Boundedness of the group is an estimate on one space. Dispersion is an estimate between two spaces, and it has its own exact condition.

\begin{theorem}\label{thm:fouriertype}
Let $1\le p,q\le\infty$, $d\ge1$, and $X\ne\{0\}$. A finite bound for $e^{it_0\Delta}:L^p(\R^d;X)\to L^q(\R^d;X)$ on Schwartz finite tensors at one $t_0\ne0$ exists if and only if
\[
 1\le p\le2,\qquad q=p',\qquad X\text{ has Fourier type }p.
\]
In this case, if $\mathcal F_{p,d}(X)$ denotes the norm of the unitary-normalized Fourier transform from $L^p(\R^d;X)$ to $L^{p'}(\R^d;X)$, then for all $t\ne0$,
\begin{equation}\label{eq:dispersion}
 \norm{e^{it\Delta}}_{L^p(X)\to L^{p'}(X)}
 =|2t|^{-d(1/p-1/2)}\mathcal F_{p,d}(X).
\end{equation}
The endpoint $p=1$, $q=\infty$ is interpreted as a bounded map into the Bochner $L^\infty$ space. There is no assertion of density of Schwartz functions in $L^\infty$.
\end{theorem}
\begin{proof}
\pstep{Step 1. The Fresnel identity and scaling} Taking the $L^q$ norm in \eqref{eq:fresnel} gives, for every finite tensor,
\[
 \norm{e^{it\Delta}f}_{q}=|2t|^{-d/2+d/q}\norm{\widehat{e^{i|\cdot|^2/(4t)}f}}_{q}.
\]
The chirp maps Schwartz finite tensors onto themselves isometrically in the source norm. Thus the propagator bound at one time is equivalent to the Fourier transform bound from $L^p(X)$ to $L^q(X)$ on that class. For a nonzero scalar Schwartz function $h$, apply this inequality to $h(R\cdot)x_0$ with $\norm{x_0}=1$. The input norm is $R^{-d/p}\norm h_p$, while its Fourier transform has norm $R^{-d+d/q}\norm{\widehat h}_q$, also with the usual infinity conventions. Taking $R\to0$ and $R\to\infty$ forces $1/p+1/q=1$.

\pstep{Step 2. The scalar obstruction} We include a direct proof that $p>2$ is impossible. Choose a fixed nonzero $h\in C_c^\infty(\R^d)$ and disjoint spatial translates $h(\cdot-x_j)$, $1\le j\le N$. For every choice of independent signs $\varepsilon_j\in\{-1,1\}$ the $L^p$ norm of their signed sum is $N^{1/p}\norm h_p$. Its Fourier transform is $\widehat h(\xi)\sum_j\varepsilon_j e^{-ix_j\cdot\xi}$. The scalar Khintchine inequality, integrated in $\xi$, gives
\[
 \mathbb E_\varepsilon\norm{\widehat h\sum_j\varepsilon_j e^{-ix_j\cdot\xi}}_{p'}^{p'}
 \gtrsim_{p'} N^{p'/2}\norm{\widehat h}_{p'}^{p'}.
\]
Here $1\le p'<2$, so the assumed bound would imply $N^{1/2}\lesssim N^{1/p}$ for all $N$, a contradiction. This also treats $p=\infty$.

\pstep{Step 3. Fourier type and the norm identity} In the remaining range $1\le p\le2$ the Fourier bound is exactly Fourier type $p$, with the dimension equivalence discussed in Section~2. Conversely, that Fourier bound and the Fresnel identity give the propagator estimate. Since the chirp is an invertible isometry of the source and the dilation has the exact norm factor displayed above, the operator norms agree as in \eqref{eq:dispersion}. Density in the finite source exponent completes the proof.
\end{proof}
The characterization is a direct reformulation of the unweighted Hausdorff--Young theory \cite{GC1998,DominguezVeraar,RozendaalVeraar}. The necessity of conjugate exponents is the usual scaling argument. At $p=2$ it recovers Theorem \ref{thm:schr-rigidity}.

For Lebesgue and Schatten coefficients the sharp Euclidean range is recalled in the next proposition. For a distinct compact Lie-group formulation of Fourier type and cotype see \cite{GCMP}.

\begin{proposition}\label{prop:fouriertype}
For $1<a<\infty$, the sharp Fourier-type range of $L^a(\Omega)$ with the richness assumption above, and of the Schatten class $\Sh^a$ uniformly over matrix sizes, is
\[
 1\le p\le\min(a,a').
\]
\end{proposition}
\begin{proof}
\pstep{Sufficiency for Lebesgue coefficients} Assume $p\le a\le p'$. Minkowski, scalar Hausdorff--Young, and Minkowski once more give
\begin{align*}
 \norm{\widehat f}_{L^{p'}_\xi(L^a_\omega)}
 &\le \norm{\widehat f}_{L^a_\omega(L^{p'}_\xi)}\\
 &\le C_p\norm{f}_{L^a_\omega(L^p_x)}
 \le C_p\norm{f}_{L^p_x(L^a_\omega)}.
\end{align*}
\pstep{Sufficiency for Schatten coefficients} Use interpolation. The triangle inequality in the Bochner integral gives $\F:L^1(\Sh^{a_0})\to L^\infty(\Sh^{a_0})$ for every $1\le a_0\le\infty$ (finite matrices at the operator-norm endpoint). Hilbert-valued Plancherel gives $\F:L^2(\Sh^2)\to L^2(\Sh^2)$. With $\theta=2/p'$ the complex interpolation identities for Bochner $L^p$ and Schatten spaces give the desired estimate whenever
\[
 \frac1a=\frac{1-\theta}{a_0}+\frac{\theta}{2},\qquad 0\le\frac1{a_0}\le1.
\]
This condition is equivalent to $1/p'\le1/a\le1/p$, or $p\le a\le p'$. At $p=2$ it simply gives $a=2$. The interpolation constants are independent of the matrix dimension. Finite-rank approximation gives the infinite Schatten result.

\pstep{Necessity} Both classes contain arbitrarily large isometric $\ell_N^a$ subspaces (disjoint normalized functions or diagonal matrix units). Choose a nonzero $h\in C_c^\infty(\R)$ and pairwise disjoint translates $h(\cdot-x_j)$. The input $f=\sum_{j=1}^Nh(\cdot-x_j)e_j$ has norm $N^{1/p}\norm h_p$, whereas its Fourier transform has pointwise $\ell^a$ norm $N^{1/a}|\widehat h|$. Uniform boundedness implies $a\ge p$.

Next choose a Schwartz $h$ with nonzero compactly supported Fourier transform, and use widely separated modulations $e^{i\xi_jx}h(x)e_j$. The input has norm $N^{1/a}\norm h_p$, while the output has pairwise disjoint frequency supports and norm $N^{1/p'}\norm{\widehat h}_{p'}$. Thus $a\le p'$. For $p=1$ the bounds on $a$ are automatic. This proves necessity and includes the attained boundary exponents.
\end{proof}

\subsection{Full wave propagation between different exponents}
Unlike the Schr\"odinger flow, the full wave operators cannot improve integrability, whatever the coefficient space. This is the content of the next theorem.

\begin{theorem}\label{thm:wave-cross}
Let $1<p,q<\infty$, $t_0\ne0$, and $X\ne\{0\}$. If any of
\[
 e^{it_0|D|},\qquad \cos(t_0|D|),\qquad \sin(t_0|D|)
\]
is bounded from $L^p(\R^d;X)$ to $L^q(\R^d;X)$ on finite tensors, then $p=q$. The complete classification is consequently given by Theorems \ref{thm:wave-rigidity} and \ref{thm:one-d}. The sine in this statement is unsmoothed.
\end{theorem}
\begin{proof}
\pstep{Step 1. Separated translates} It suffices for the cross-exponent necessity to use a fixed nonzero scalar coefficient. First suppose $q<p$. Let $T$ denote any one of the three scalar multipliers. Take a scalar $h$ of compact smooth Fourier support in a patch away from the origin on which the symbol is nonzero, so that $Th$ is nonzero and Schwartz. For a fixed integer $N$, form $f_L=\sum_{j=1}^N h(\cdot-jLe_1)$. Translation invariance gives the analogous sum of translates of $Th$ as output. As $L\to\infty$, disjointness of the translates of compactly supported approximations and the triangle inequality for their errors show that
\[
 \norm{f_L}_p\longrightarrow N^{1/p}\norm h_p,
 \qquad \norm{Tf_L}_q\longrightarrow N^{1/q}\norm{Th}_q.
\]
The alleged bound therefore fails as $N\to\infty$ if $q<p$.

\pstep{Step 2. High-carrier packets} Now suppose $p<q$. Fix nonzero $h$ with $\widehat h\in C_c^\infty(\R^d)$, and define
\[
 f_R(x)=e^{iRx_1}h(\sqrt R\,x),\qquad R\to\infty.
\]
The input norm is $R^{-d/(2p)}\norm h_p$. On the support of $\widehat h$, the Taylor expansion
\[
 |Re_1+\sqrt R\,\eta|=R+\sqrt R\,\eta_1+\tfrac12|\eta_\perp|^2+O(R^{-1/2})
\]
holds with convergence of the error to zero in every fixed derivative order. For the half-wave of sign $\pm$, let
\[
 H_R^\pm=\F^{-1}\!\left[e^{\pm it_0(|Re_1+\sqrt R\,\eta|-R-\sqrt R\,\eta_1)}\widehat h(\eta)\right].
\]
Compact support and convergence of symbol derivatives imply convergence in the Schwartz topology to the nonzero function with Fourier transform $e^{\pm it_0|\eta_\perp|^2/2}\widehat h(\eta)$. A change of variables in the Fourier inversion formula gives
\[
 e^{\pm it_0|D|}f_R(x)=e^{iRx_1\pm it_0R}
 H_R^\pm(\sqrt R(x\pm t_0e_1)).
\]
Hence the output-to-input ratio for either half-wave is at least $cR^{d(1/p-1/q)/2}$. For the cosine and sine, take the sum or difference of these two expressions with the appropriate constant factors. On a set $x=-t_0e_1+R^{-1/2}z$, with $z$ in a fixed bounded region where the limit of $H_R^+$ has positive $L^q$ norm, the other envelope is evaluated at $z-2t_0\sqrt R\,e_1$. Uniform Schwartz decay makes it tend to zero there. The same lower bound thus holds for both cosine and sine. The exponent is positive for $p<q$, giving the contradiction. The proof includes $d=1$, with no transverse variables. The sufficiency statements on the diagonal $p=q$ are exactly the earlier theorems.
\end{proof}
The nonexistence of nonzero translation-invariant $L^p\to L^q$ multipliers when $q<p$ is classical \cite[Section~3]{DAbbiccoEbert}. The high-carrier packet proof gives the unsmoothed wave obstruction without a coefficient-space hypothesis. The scalar fixed-time derivative thresholds themselves are known \cite{Peral,Miyachi,DAbbiccoEbert}.

\section{Sharp frequency-localized derivative loss}\label{sec:dyadic}
After localizing the frequency to $|\xi|\asymp R$, every propagator in Theorem~\ref{thm:A} has an integrable kernel. The question becomes quantitative. How much does the norm grow with $R$? The proof separates the scalar kernel estimates from the interpolation and packet tests that introduce the coefficient exponent.

Fix a nonzero $\chi\in C_c^\infty(\{\xi:1/2<|\xi|<2\})$. Write $P_R=\chi(D/R)$, $R>0$. No radiality of $\chi$ is assumed. For a scalar symbol $e^{it\Phi(\xi)}\chi(\xi)$, let $K_t$ denote its convolution kernel, with harmless Fourier normalization factors included.

By the standard scalar stationary phase expansion in $k$ variables, a smooth compact amplitude near a unique nondegenerate critical point has leading term $(2\pi/t)^{k/2}$ times its value at the critical point, divided by the square root of the absolute Hessian determinant and multiplied by a phase of modulus one. The expansion, including derivatives in compact auxiliary parameters, has arbitrarily high remainder order. This classical input can be found in \cite{Stein}. We spell out its use and the regions where the oscillatory estimates are required.

The scalar estimates of the next lemma are classical \cite{Hormander,Peral,Miyachi,Stein}. The scalar Sobolev wave theorem of Peral and Miyachi is stronger than an annular bound. We record the precise powers, with matching lower bounds for every nonzero smooth annular cutoff, because the proof of Theorem~\ref{thm:dyadic} uses both.

\begin{lemma}\label{lem:kernels}
For $t\in\R$,
\begin{align}
 \norm{K_t^{\rm S}}_1&\lesssim (1+|t|)^{d/2},& K_t^{\rm S}&=\text{kernel of }e^{it\Delta}P_1,\label{eq:kS}\\
 \norm{K_t^{\rm W}}_1&\lesssim (1+|t|)^{(d-1)/2},& K_t^{\rm W}&=\text{kernel of }e^{it|D|}P_1.\label{eq:kW}
\end{align}
Writing $\tau=1+|t|$ and $k=d$ for Schr\"odinger or $k=d-1$ for wave, the same kernels obey, for $1\le b\le\infty$,
\begin{equation}\label{eq:kernel-b}
 \norm{K_t}_{L^b}\lesssim_b \tau^{k(1/b-1/2)}.
\end{equation}
For $|t|\ge1$ there is also a fixed Schwartz test $h$ (chosen separately for each sign of time), and measurable regions $E_t\subset B(0,C\tau)$ of measure comparable to $\tau^k$, on which
\begin{equation}\label{eq:packet-region}
 |T_t h(x)|\gtrsim \tau^{-k/2},\qquad x\in E_t,
\end{equation}
for sufficiently large $|t|$, where $T_t$ denotes the corresponding localized propagator. For every $1<q<\infty$ the matching scalar multiplier norms satisfy
\begin{align}
 \norm{e^{it\Delta}P_1}_{L^q\to L^q}&\asymp (1+|t|)^{d|1/q-1/2|},\label{eq:scalarS}\\
 \norm{e^{it|D|}P_1}_{L^q\to L^q}&\asymp (1+|t|)^{(d-1)|1/q-1/2|}.\label{eq:scalarW}
\end{align}
\end{lemma}
\begin{proof}
\pstep{Schr\"odinger kernel} It suffices to consider $t\ge1$, since negative time is handled by conjugation and $|t|\le1$ gives uniformly bounded compactly supported symbol derivatives. Up to normalization,
\[
 K_t^{\rm S}(x)=\int e^{i(x\cdot\xi-t|\xi|^2)}\chi(\xi)\dd\xi.
\]
On $|x|\le Ct$, write the phase as $t((x/t)\cdot\xi-|\xi|^2)$. The Hessian is $-2I$ and stationary phase gives a uniform bound $C_\chi t^{-d/2}$, including when the critical point lies outside the support (where nonstationary phase applies). The volume of this region is $O(t^d)$. For $|x|>Ct$, with $C$ sufficiently large relative to the fixed support, $|\nabla_\xi(x\cdot\xi-t|\xi|^2)|\gtrsim |x|$. Repeated integration by parts gives $|K_t^{\rm S}(x)|\le C_M|x|^{-M}$, uniformly, since the higher phase derivatives are $O(t)\lesssim |x|$. Taking $M$ sufficiently large proves \eqref{eq:kS} and \eqref{eq:kernel-b} for the Schr\"odinger kernel since the inner-region $L^b$ norm is $O(t^{d/b-d/2})$, and the outer tail is smaller, including $b=\infty$.

\pstep{Wave kernel} For $d=1$ the symbol is smooth away from the origin, and splitting $\chi$ into its positive and negative frequency parts makes the half-wave a sum of two translates of fixed integrable kernels. This proves \eqref{eq:kW} and \eqref{eq:kernel-b} with exponent zero. Let $d\ge2$ and $t\ge1$. In polar coordinates,
\[
 K_t^{\rm W}(x)=\int_{1/2}^2\int_{\mathbb S^{d-1}}
 e^{ir(t+x\cdot\omega)}\chi(r\omega)r^{d-1}\dd\omega\dd r.
\]
If $|x|\le t/2$ or $|x|\ge2t$, the full frequency gradient has magnitude at least $c(t+|x|)$. Integration by parts gives $O_M((t+|x|)^{-M})$. On $t/2\le |x|\le2t$, put $\nu=x/|x|$. Angular stationary phase has the two nondegenerate critical points $\pm\nu$. Applying a partition of unity on the sphere, its expansion to any fixed order $L$ is a sum of terms
\[
 |x|^{-(d-1)/2-j}e^{\pm ir|x|}b_{\pm,j}(r,\nu),\quad 0\le j<L,
\]
with smooth compact radial amplitudes whose derivatives are uniformly bounded, plus a remainder $O_L(|x|^{-(d-1)/2-L})$. Factors of $r$ are harmless on the annulus. Integrating the leading terms repeatedly by parts in $r$ yields, for every $M$,
\[
 |K_t^{\rm W}(x)|\lesssim_M
 t^{-(d-1)/2}(1+||x|-t|)^{-M}+O_L(t^{-(d-1)/2-L}).
\]
The term with phase $r(t+|x|)$ is dominated by the same bound. Integration of the first term in polar $x$ coordinates costs $O(t^{d-1})$ times a bounded radial integral when $M>1$. The second term costs $O(t^d)$ and can be made negligible by increasing $L$. For $1\le b<\infty$ the same integral applied to the $b$-th power of the shell majorant yields $O(t^{(d-1)/b-(d-1)/2})$ for its $L^b$ norm. The case $b=\infty$ is immediate. Choose $L,M$ large enough to absorb the remainder and the off-shell tails for all these exponents. This proves \eqref{eq:kW} and \eqref{eq:kernel-b}. The argument is uniform in the direction $\nu$ by a finite cover and rotation of coordinate charts.

\pstep{Scalar upper bounds} Young's inequality gives the endpoint bounds at $q=1,\infty$, and scalar Plancherel gives the $q=2$ bound $\norm\chi_\infty$. Interpolating gives the upper estimates in \eqref{eq:scalarS}--\eqref{eq:scalarW}.

\pstep{Stationary-phase packet lower bounds} Choose a nonzero smooth bump $b$ supported in an open patch on which $\chi$ never vanishes. Take a fixed Schwartz $h$ with $\widehat h=b/\chi$ there and zero outside the patch. For the Schr\"odinger multiplier, choose $b$ nonnegative and bounded below on a smaller patch. At $x=2t\xi_0$ with $\xi_0$ in that smaller patch, stationary phase at $\xi_0$ yields a leading term of modulus at least $ct^{-d/2}$ and error $O(t^{-d/2-1})$ uniformly on a compact subpatch. The region of such $x$ has volume comparable to $t^d$. Thus the output $L^q$ norm is bounded below by $ct^{d(1/q-1/2)}$, while the input norm is fixed.

For the wave choose $b(r\omega)=b_0(r)b_1(\omega)$ nonnegative on a smaller product patch of the annulus, with $b_1$ positive on an angular subpatch and supported away from its antipode. Evaluate at $x=-(t+s)\nu$, where $|s|\le s_0$ and $\nu$ lies in the angular subpatch. The only angular critical point within the amplitude support is $\omega=\nu$. Its leading term is a nonzero constant times
\[
 (t+s)^{-(d-1)/2}b_1(\nu)\int e^{-irs}b_0(r)r^{(d-1)/2}\dd r.
\]
The integral is positive at $s=0$ and bounded away from zero for a fixed sufficiently small $s_0$. The stationary phase remainder is smaller by a factor $O(t^{-1})$. The resulting shell patch has volume comparable to $t^{d-1}$. Together with the Schr\"odinger subpatch argument this proves \eqref{eq:packet-region} and the lower $L^q$ bound for a fixed input at every finite $q$. In dimension one the same bound (exponent zero) follows by testing in one of the two half-lines, where the propagator is a translation of a fixed cutoff output that is bounded below on some interval.

For $q>2$, use scalar adjoint duality at $q'<2$. The adjoint replaces the symbol by its conjugate, which is a cutoff of the same type with reversed time. Finally, on any compact time interval a fixed test $h$ with $\chi\widehat h\ne0$ has a nonzero output continuously depending on $t$ in Schwartz topology, so the lower bound is uniform there. This completes all claims.
\end{proof}
These annular stationary-phase bounds underlie the classical oscillatory multiplier estimates \cite{Hormander,Peral,Miyachi,Stein}. The scalar full Sobolev wave theorem is stronger than an annular bound. The proof isolates the precise powers and lower bounds for nonzero smooth annular cutoffs.

Translation averaging gives the reverse mixed-norm estimate used below.

\begin{lemma}\label{lem:averaging}
Let $T$ be a scalar translation-invariant operator with Schwartz convolution kernel on $\R^d$. For $1<p,a<\infty$,
\[
 \sup_N\norm{T\otimes I_{\ell_N^a}}_{L^p(\ell_N^a)\to L^p(\ell_N^a)}
 \ge\norm{T}_{L^a\to L^a}.
\]
\end{lemma}
\begin{proof}
\pstep{Step 1. A continuous coefficient variable} We use the continuous coefficient variable on $Q_L=[-L,L]^d$. For a scalar Schwartz $h$, let $f_L(x,y)=h(x-y)$, $y\in Q_L$. Then $T_x f_L=(Th)(x-y)$. Set $g=|h|^a$. We claim
\begin{equation}\label{eq:avglimit}
 |Q_L|^{-1/p}\norm{f_L}_{L_x^p(L_y^a(Q_L))}\longrightarrow\norm h_a.
\end{equation}
Indeed, the $p$-th power on the left is
\[
 \frac1{|Q_L|}\int_{\R^d}(g*\one_{Q_L}(x))^{p/a}\dd x.
\]
If $g$ is supported in $[-R,R]^d$, the convolution equals $\norm g_1$ on $Q_{L-R}$, is at most $\norm g_1$ everywhere, and vanishes outside $Q_{L+R}$. Squeezing proves the limit for compactly supported $h$. For general Schwartz $h$, the lower bound follows by truncation. For the upper bound, fix $0<\eta<1$. On $Q_{(1+\eta)L}$ use the bound $\norm g_1$. Outside this cube, $|x-y|_\infty\ge c_\eta(|x|_\infty+L)$ for all $y\in Q_L$. Rapid decay gives
\[
 (g*\one_{Q_L})(x)\le C_{M,\eta}L^d(1+|x|_\infty+L)^{-M}.
\]
After raising to $p/a$, integrating and dividing by $|Q_L|$, the exterior contribution tends to zero by choosing $M$ sufficiently large. The upper limit is at most $(1+\eta)^d\norm h_a^p$. Let $\eta\downarrow0$. This proves \eqref{eq:avglimit}. The same holds for $Th$, which is Schwartz.

\pstep{Step 2. Discretization} For fixed $L$ approximate $y$ integration by Riemann sums on a fine equal-volume partition of $Q_L$, using the functions $|C_j|^{1/a}h(x-y_j)$ as the coordinates in $\ell_N^a$. Their norms converge to the continuous mixed norm since pointwise convergence follows from continuity in $y$, and dominated convergence in $x$ follows from rapid decay uniformly for $y\in Q_L$. The same assertion holds for $Th$. Therefore the supremum of finite-coordinate operator norms bounds the ratio of the two continuous mixed norms. Pass to the limit $L\to\infty$ using \eqref{eq:avglimit}, then take the supremum over nonzero Schwartz $h$. Density in scalar $L^a$ proves the lemma.
\end{proof}

\subsection{The positive kernel bound and the sharp three-exponent law}

For the wave, a shell of radius $\tau$ and bounded thickness is an average of spheres, and convolution with a spherical measure has a better $L^p$-improving estimate than Young's inequality alone provides. This supplies the endpoint necessary to interpolate in the coefficient exponent.

\begin{lemma}\label{lem:positive-kernel}
Let $T_t$ be either annular propagator at $R=1$, and use $k=d$ for Schr\"odinger, $k=d-1$ for wave. For every Banach coefficient space $Y$, $1\le p\le q\le\infty$, and $\tau=1+|t|$,
\begin{equation}\label{eq:absolute-bound}
 \norm{T_t}_{L^p(Y)\to L^q(Y)}\lesssim \tau^{\max\{k(1/q-1/2),\ k(1/2-1/p),\ k/2-d(1/p-1/q)\}}.
\end{equation}
\end{lemma}
\begin{proof}
Since $\norm{T_t f(x)}_Y\le (|K_t|*\norm{f}_Y)(x)$, it suffices to prove this for the positive scalar kernel. Write $x_0=1/p$, $y_0=1/q$ in this proof. For Schr\"odinger, the third term dominates the first two throughout $0\le y_0\le x_0\le1$. By \eqref{eq:kernel-b} and Young's inequality with $1/b=1+y_0-x_0$, the bound is $\tau^{d(1/2-x_0+y_0)}$, as claimed. For the one-dimensional half-wave, $k=0$ and the assertion follows from Young's inequality and the uniform bounds for the translated kernels.

Consider the wave in dimension $d\ge2$, with $k=d-1$ and $|t|\ge2$. The classical spherical averaging theorem of Littman and Strichartz \cite{Littman,StrichartzSphere} asserts, for normalized surface measure $\sigma_r$ on the sphere of radius $r$, that
\begin{equation}\label{eq:sphere-improving}
 \norm{\sigma_r*g}_{d+1}\lesssim r^{-d(d-1)/(d+1)}\norm g_{(d+1)/d}.
\end{equation}
The power follows from the radius-one theorem by dilation. By the wave stationary phase expansion in Lemma \ref{lem:kernels}, the kernel on $|t|/2\le |x|\le2|t|$ is dominated by
\[
 C_N|t|^{-k/2}(1+||x|-|t||)^{-N}
\]
plus a remainder that is $O_L(|t|^{-L})$ for arbitrary $L$ after increasing the order of expansion. Off this radial region it has arbitrarily rapid decay in $|t|+|x|$. The latter two contributions have negligible convolution norms by Young's inequality. In polar coordinates the positive main majorant is a superposition of $\sigma_r$ with scalar weight bounded by $C|t|^{k/2}(1+|r-|t||)^{-N}\dd r$. Since $r\asymp |t|$ on this region, Minkowski and \eqref{eq:sphere-improving} prove the operator bound at the point $(x_0,y_0)=(d/(d+1),1/(d+1))$ with exponent $k/2-dk/(d+1)$.

At the three other points $(0,0),(1,1),(1,0)$, Young gives the respective powers $k/2,k/2,-k/2$, by \eqref{eq:kernel-b}. The triangle $0\le y_0\le x_0\le1$ is the union of the three triangles formed by its edges and the spherical improving point. On each such triangle the maximum in \eqref{eq:absolute-bound} is affine.

On the triangle with edge $(0,0),(1,1)$ it equals $k/2-d(x_0-y_0)$. On the one with edge $(1,1),(1,0)$ it equals $k(y_0-1/2)$. On the one with edge $(0,0),(1,0)$ it equals $k(1/2-x_0)$. This follows by subtracting the three affine expressions at the vertices. They agree on their shared boundaries.

Interpolation of the corresponding three vertex estimates therefore gives exactly the required bound on each triangle. The argument is scalar and positive, so it applies to the majorant of any Banach-valued convolution. Bounded time parameters are handled directly by the compact annular symbol derivative bounds.
\end{proof}
The nontrivial wave vertex is the classical spherical averaging estimate \cite{Littman,StrichartzSphere}. The annular reduction and affine interpolation are included to isolate exactly how it enters the coefficient-dependent result.

\begin{theorem}\label{thm:dyadic}
Let $1<p\le q<\infty$, $1<a<\infty$. Let $X=L^a(\Omega)$ with the disjointness assumption of Section~\ref{sec:prelim}, or $X=\Sh^a$ with uniform-in-size norms. Put
\begin{align*}
 \delta&=\frac1p-\frac1q,\qquad
 \Lambda_k(p,q,a)=\max\left\{k\left(\frac1q-\frac12\right),\ k\left(\frac12-\frac1p\right),\ k\left|\frac1a-\frac12\right|-d\delta\right\}.
\end{align*}
Then for every $R>0$ and $t\in\R$,
\begin{align}
 \norm{e^{it\Delta}P_R}_{L^p(X)\to L^q(X)}
 &\asymp R^{d\delta}(1+|t|R^2)^{\Lambda_d(p,q,a)},\label{eq:dyadicS}\\
 \norm{e^{it|D|}P_R}_{L^p(X)\to L^q(X)}
 &\asymp R^{d\delta}(1+|t|R)^{\Lambda_{d-1}(p,q,a)}.\label{eq:dyadicW}
\end{align}
The constants depend on the fixed nonzero smooth annular cutoff and the exponents, but not on $R,t$. The upper bounds hold in every finite matrix size with a uniform constant. The lower bounds hold for the supremum over matrix sizes, or on the infinite Schatten class. If $q<p$, neither localized nonzero propagator is bounded from $L^p(X)$ to $L^q(X)$.
\end{theorem}
\begin{proof}
\pstep{Scaling} For $f(x)=g(Rx)$, the input norm is $R^{-d/p}\norm g_p$, and after the change of frequencies $\xi=R\eta$, the output equals the corresponding unit-frequency propagator at time $tR^2$ (Schr\"odinger) or $tR$ (wave), evaluated at $Rx$. Its $L^q$ norm has factor $R^{-d/q}$. It is therefore enough to prove the unit-frequency laws, with $\tau=1+|t|$ and with $k=d$ or $k=d-1$. The $q<p$ exclusion follows from the separated translates used in Theorem \ref{thm:wave-cross}, applied to a nonzero Schwartz output of the localized multiplier.

\pstep{Upper bound} Set $x=1/p$, $y=1/q$, $z=1/a$. The admissible reciprocal-exponent prism is $0\le y\le x\le1$, $0\le z\le1$. Its Hilbert point is $c=(1/2,1/2,1/2)$. Define
\[
 \ell(x,y,z)=\max\{k(y-1/2),\ k(1/2-x),\ k|z-1/2|-d(x-y)\}.
\]
At $c$, Plancherel gives a bound independent of time. At a boundary point with $x=1$, the first term is largest since its difference from the third is at least $(d-k)(1-y)\ge0$, and it is at least the second. Young's inequality with the $L^q$ kernel bound \eqref{eq:kernel-b} gives $\tau^{k(y-1/2)}$ for every coefficient exponent. Similarly, on $y=0$ the second term is largest and the $L^{p'}$ kernel bound gives $\tau^{k(1/2-x)}$. On either coefficient face $z=0$ or $z=1$, Lemma \ref{lem:positive-kernel} gives precisely $\tau^{\ell(x,y,z)}$.

For any point distinct from $c$, put
\[
 \theta=\max\{2x-1,\ 1-2y,\ 2|z-1/2|\}>0,
 \qquad b=c+\frac{(x,y,z)-c}{\theta}.
\]
The inequality $y\le x$ guarantees that each coordinate of $b$ lies in $[0,1]$ and its first coordinate is at least its second. At least one of $x_b=1$, $y_b=0$, $z_b=0$, $z_b=1$ holds, since one of the terms defining $\theta$ is maximal. In particular, this construction does not require a case distinction near the diagonal $x=y$.

Now $(x,y,z)=(1-\theta)c+\theta b$. Complex interpolation of Bochner Lebesgue spaces and of the Schatten scale gives the operator bound $C\tau^{\theta\ell(b)}$. These interpolation identities may be used first for finite coefficient sequences (weighted simple functions in the Lebesgue case) and finite matrices, where all endpoint coefficient norms are compatible. The constants are independent of dimension.

The identities extend by density at the finite exponents in the theorem. Because each of the affine expressions defining $\ell$ vanishes at $c$ (and the absolute value is positively homogeneous about $z=1/2$), we have $\theta\ell(b)=\ell(x,y,z)$. This proves the upper bound including all interfaces of the three expressions.

\pstep{First scalar lower bound} With a fixed unit coefficient vector and the test $h$ in \eqref{eq:packet-region}, the input $L^p(X)$ norm is fixed. The output norm is at least $c\tau^{k(1/q-1/2)}$ on the observation region $E_t$. This works whether the exponent is positive, zero or negative.

\pstep{Second scalar lower bound} Apply the first bound to the scalar adjoint multiplier, whose cutoff is conjugated and time sign reversed, at source exponent $q'$ and target exponent $p'$. Scalar duality and rank-one coefficient data give the necessary power $\tau^{k(1/2-1/p)}$.

\pstep{Coefficient lower bound} First let $1<a\le2$. Choose the fixed $h$ and regions $E_t$ in \eqref{eq:packet-region}. Let $C_\tau=[-L\tau,L\tau]^d$ for a sufficiently large fixed $L$. On the product of the physical space with this auxiliary coefficient cube, use the test
\[
 f_\tau(x,v)=h(x-v),\qquad v\in C_\tau.
\]
The input satisfies $\norm{f_\tau}_{L_x^p(L_v^a)}\lesssim \tau^{d/p}$. Indeed, for $|x|_\infty\le2L\tau$ its inner norm is at most $\norm h_a$. Outside this region, rapid decay of $h$ gives an arbitrarily high power of $(1+|x|_\infty)^{-1}$ times $|C_\tau|^{1/a}$, which is integrable with the required bound. By translation invariance, $T_tf_\tau(x,v)=(T_t h)(x-v)$. Choose $L$ large enough that for $x\in[-L\tau/2,L\tau/2]^d$, the set $x-C_\tau$ contains the whole region $E_t\subset B(0,C\tau)$. Thus on this central cube the coefficient norm is at least $c\tau^{k/a-k/2}$ by integrating over $E_t$. Taking the $L_x^q$ norm and dividing by the input norm proves
\[
 \frac{\norm{T_t f_\tau}_{L^q(L^a)}}{\norm{f_\tau}_{L^p(L^a)}}
 \gtrsim \tau^{k(1/a-1/2)-d\delta}.
\]
For fixed $t$, the cube is finite and both $h$ and $T_t h$ are Schwartz. The Riemann-sum approximation in the proof of Lemma \ref{lem:averaging}, now with the two exponents $p,q$, realizes this ratio as a limit of finite $\ell_N^a$ coefficient tests. These embed isometrically by disjoint normalized vectors in $L^a(\Omega)$ and as diagonal matrices in $\Sh^a$. The number of coordinates is allowed to depend on $t$. If $a>2$, apply the preceding construction to the adjoint on $\ell_N^{a'}$, with input $q'$ and output $p'$. Finite-dimensional mixed-norm duality gives the necessary power $\tau^{k(1/2-1/a)-d\delta}$, since $1/q'-1/p'=\delta$. Together these establish the third lower term.

All three tests therefore give the maximum, for large $|t|$. On a bounded time interval a fixed nonzero scalar test has nonzero output continuous in Schwartz topology, as in Lemma \ref{lem:kernels}, and hence a uniform positive norm ratio. Restoring the spatial scaling completes both estimates.
\end{proof}
The scalar cross-exponent part, including the sharp scalar derivative powers, agrees with \cite[Theorems~1--2 and equation~(7)]{DAbbiccoEbert}. The positive improving endpoint is classical \cite{Littman,StrichartzSphere}. The mixed-norm literature \cite{HerzRiviere,GaschMaligranda}, vector-valued multiplier work \cite{Park,Mattsson}, and scalar oscillatory multipliers \cite{Hormander,Peral,Miyachi} are essential precedents. The distinctive content of the estimate is the simultaneous sharp three-exponent law, including the coefficient term, its uniform Schatten version, and both signs of the time exponent.
On the diagonal $p=q$ the law takes a particularly simple form.

\begin{corollary}\label{cor:diagonal-law}
For $p=q$, put $\mu(p,a)=\max\{|1/p-1/2|,|1/a-1/2|\}$. Theorem \ref{thm:dyadic} reduces to
\begin{align*}
 \norm{e^{it\Delta}P_R}_{L^p(X)\to L^p(X)}&\asymp(1+|t|R^2)^{d\mu(p,a)},\\
 \norm{e^{it|D|}P_R}_{L^p(X)\to L^p(X)}&\asymp(1+|t|R)^{(d-1)\mu(p,a)}.
\end{align*}
\end{corollary}
\begin{proof}
Set $\delta=0$ in the maximum. The maximum of the first two terms is $k|1/p-1/2|$. This gives the assertion, including $d=1$ where $k=0$ for the wave.
\end{proof}

\begin{figure}[!htb]\centering
\begin{tikzpicture}[x=58mm,y=58mm,>=Stealth,font=\footnotesize]
 \fill[softgray] (0,0) rectangle (1,1);
 \foreach \m in {0.125,0.25,0.375}{
   \draw[midgray,dashed] (0.5-\m,0.5-\m) rectangle (0.5+\m,0.5+\m);}
 \draw[thick] (0,0) rectangle (1,1);
 \draw[->] (0,0) -- (1.1,0) node[right] {$1/p$};
 \draw[->] (0,0) -- (0,1.1) node[above] {$1/a$};
 \node[below] at (0.5,0) {$\tfrac12$}; \node[below] at (1,0) {$1$};
 \node[left] at (0,0.5) {$\tfrac12$}; \node[left] at (0,1) {$1$};
 \node[below left] at (0,0) {$0$};
 \foreach \m/\l in {0.125/{\tfrac18},0.25/{\tfrac14},0.375/{\tfrac38}}{
   \node[black!55,font=\scriptsize,anchor=south west,inner sep=1pt] at (0.5+\m,0.5+\m) {$\mu=\l$};}
 \node[black!55,font=\scriptsize,anchor=south west,inner sep=1pt] at (1,1) {$\mu=\tfrac12$};
 \draw[thick] (0.5,0.5) -- (1,0.25);
 \fill (0.5,0.5) circle (1.6pt);
 \fill (0.7,0.4) circle (1.6pt);
 \fill (1,0.25) circle (1.6pt);
 \node[above left,inner sep=2pt] at (0.5,0.5) {$H$};
 \node[below left,inner sep=2pt] at (0.7,0.4) {$P$};
 \node[above right,inner sep=2pt] at (1,0.25) {$P_0$};
 \node[right,align=left] at (1.12,0.56) {$H=(\tfrac12,\tfrac12)$: Plancherel,\\ no loss};
 \node[right,align=left] at (1.12,0.38) {$P=(1/p,1/a)$};
 \node[right,align=left] at (1.12,0.18) {$P_0=(1/p_0,1/a_0)$, $\mu=\tfrac12$:\\ Young's inequality, loss\\ $\norm{K_t}_{L^1}\lesssim(1+|t|)^{d/2}$};
\end{tikzpicture}
\caption{The exponent in Corollary~\ref{cor:diagonal-law}, the diagonal $p=q$ of Theorem~\ref{thm:B}. The level sets of $\mu(p,a)=\max\{|1/p-1/2|,|1/a-1/2|\}$ are squares centred at the Hilbert point. The point $P=(1/p,1/a)$ lies on the segment from the centre $H$ to the boundary point $P_0$, at the fraction $\theta=2\mu$ of its length. Interpolating between the bounds at $H$ and $P_0$ gives the loss $(1+|t|)^{d\mu}$ for $e^{it\Delta}P_1$. The lower bound comes from the two coordinate directions separately.}\label{fig:mu}
\end{figure}

The infinite dimension of the coefficient spaces in Theorem~\ref{thm:dyadic} is essential for the lower bounds.

\begin{remark}\label{rem:fixeddim}
A fixed finite-dimensional coefficient space cannot force an additional asymptotic exponent for all time parameters because equivalence of norms makes it comparable to a finite Hilbert-valued system, with dimension-dependent constants. The lower bounds in Theorem \ref{thm:dyadic} refer to the specified infinite coefficient spaces or uniform families of finite matrix spaces. This qualification is particularly important in the coefficient packet test.
\end{remark}

\subsection{Sharp derivative powers, time-zero bounds, and sine families}

At a fixed nonzero time and for $R\ge1$, the high-frequency power in \eqref{eq:dyadicS} is $s_{\rm S}=d\delta+2\Lambda_d$, and that in \eqref{eq:dyadicW} is $s_{\rm W}=d\delta+\Lambda_{d-1}$. The identity $\max(y-1/2,1/2-x)=(|x+y-1|-(x-y))/2$ yields the following useful simplified forms.
\begin{align}
 s_{\rm S}(p,q,a)&=d\max\left\{\left|\frac1p+\frac1q-1\right|,\ 2\left|\frac1a-\frac12\right|-\delta\right\},\label{eq:loss-S}\\
 s_{\rm W}(p,q,a)&=\max\left\{\frac{d+1}{2}\delta+\frac{d-1}{2}\left|\frac1p+\frac1q-1\right|,\ (d-1)\left|\frac1a-\frac12\right|\right\}.\label{eq:loss-W}
\end{align}
In particular, at $p=q$ these are $2d\mu$ and $(d-1)\mu$. On the conjugate line $q=p'$, $s_{\rm S}=0$ holds precisely for $p\le\min(a,a')$, in agreement with the full Schr\"odinger theorem. For the wave, $s_{\rm W}=0$ forces $p=q$. If $d\ge2$ it further forces $p=a=2$. In dimension one it instead holds for all these coefficient exponents when $p=q$.

Define the inhomogeneous Bessel-potential space $H^{s,p}(X)$ using the norm $\norm{(I-\Delta)^{s/2}f}_{L^p(X)}$ on finite Schwartz tensors and completion, and $B^s_{p,1}(X)$ by the norm $\norm{P_{\le1}f}_p+\sum_{j\ge1}2^{js}\norm{P_jf}_p$, for a smooth dyadic partition of unity. Write $V(t)=\sin(t|D|)/|D|$, with its continuous value $t$ at zero frequency. The next corollary turns the annular law into estimates at a fixed time from Besov spaces into Lebesgue spaces.

\begin{corollary}\label{cor:domains}
For the exponents and coefficient spaces of Theorem \ref{thm:dyadic}, let $s_{\rm S},s_{\rm W}$ be given by \eqref{eq:loss-S}--\eqref{eq:loss-W}. At each fixed $t_0\ne0$,
\begin{align*}
 \norm{e^{it_0\Delta}f}_{L^q(X)}&\lesssim_{t_0}\norm f_{B^{s_{\rm S}}_{p,1}(X)},\\
 \norm{e^{it_0|D|}f}_{L^q(X)}+\norm{\cos(t_0|D|)f}_{L^q(X)}
 +\norm{\sin(t_0|D|)f}_{L^q(X)}&\lesssim_{t_0}\norm f_{B^{s_{\rm W}}_{p,1}(X)},\\
 \norm{V(t_0)f}_{L^q(X)}&\lesssim_{t_0}\norm f_{B^{s_{\rm W}-1}_{p,1}(X)}.
\end{align*}
The same estimates hold with any strictly larger Bessel-potential regularity. For each individual propagator the displayed derivative order is necessary for a uniform-in-coefficient-dimension Bessel-potential estimate at a nonzero time. In the first two lines the constants can be made uniform for $|t|\le T$ by replacing $s_{\rm S},s_{\rm W}$ by $\max(s_{\rm S},d\delta)$ and $\max(s_{\rm W},d\delta)$ respectively. For $V(t)$ the corresponding uniform sufficient order is $\max(s_{\rm W}-1,d\delta-1)$. In particular the earlier uniform-on-compact-time same-exponent estimates are recovered when $p=q$.
\end{corollary}
\begin{proof}
For $j\ge1$ apply Theorem \ref{thm:dyadic} with a cutoff equal to one on the frequency support of $P_j$. At $t_0\ne0$, the factors in \eqref{eq:dyadicS}--\eqref{eq:dyadicW} are bounded by constants times $2^{js_{\rm S}}$ and $2^{js_{\rm W}}$. The two traveling wave signs have the same upper bound, so the sine and cosine do as well. The multiplier $|D|^{-1}$ on each annulus has $L^1$ kernel norm $O(2^{-j})$ after inserting a slightly wider cutoff, giving the velocity bound.

The low-frequency Schr\"odinger, cosine, and regularized sine symbols after cutoff are smooth with uniformly bounded derivatives on compact time intervals, so their kernels have uniformly bounded $L^b$ norms, $1\le b\le\infty$. For the half-wave and unsmoothed sine, the only issue is the cusp at $\xi=0$. Separate the constant term of the symbol and split the remaining part into annuli $2^j$, $j\le0$. The rescaled annular difference $e^{it2^j|\xi|}-1$ and the sine symbol have every fixed derivative bounded by $C_T2^j$ on their annular supports. Their kernels therefore have $L^b$ norm at most $C_T2^j2^{jd(1-1/b)}$. Young's inequality with $1-1/b=\delta$ gives a summable low-frequency series. This proves the Besov estimates by summing all bands.

For arbitrary $|t|\le T$, on high frequencies use $(1+|t|R^m)^\Lambda\lesssim_T R^{m\max(0,\Lambda)}$ with $m=2$ or $1$. The resulting order is $\max(d\delta,s)$. For the velocity operator one subtracts one derivative. One must not replace this by $s$ alone when $s<d\delta$. At $t=0$ the unregularized group and cosine are the identity, which already requires the $d\delta$ scale. The velocity bound just stated is sufficient and does not assert sharpness uniformly down to time zero.

To pass from Bessel potential regularity $s+\varepsilon$ to Besov $s$ use the uniform $L^1$ kernel bound for $2^{j(s+\varepsilon)}P_j(I-\Delta)^{-(s+\varepsilon)/2}$ and sum the factors $2^{-j\varepsilon}$. Conversely, any fixed-time bound from $H^{s',p}$ implies a localized bound of order $R^{s'}$, because $(I-\Delta)^{s'/2}P_R$ has $L^1$ kernel norm $O(R^{s'})$ for $R\ge1$. For the half-wave and Schr\"odinger, the lower bounds already proved imply $s'\ge s_{\rm W},s_{\rm S}$ respectively.

For the sine and cosine the same high-time annular lower tests apply with one angular patch in place of the general cutoff. In Lemma \ref{lem:kernels}, choose the test whose Fourier support lies in a patch disjoint from its antipode. Near the stationary-phase shell patch of one traveling sign, the other sign has no stationary point on that support. Repeated integration by parts makes its contribution negligible. In dimension one use a patch of one frequency sign, so the two translations separate.

Thus the fixed-input lower bound \eqref{eq:packet-region} is retained, up to the constant factor in the sine or cosine formula. The adjoint and translated-coefficient tests from Theorem \ref{thm:dyadic} require only this lower bound and translation invariance. They give all three powers for either sine or cosine whenever $|t|R$ is sufficiently large.

For $V(t_0)P_R$, the rescaled annular amplitude is additionally multiplied by the nonvanishing smooth factor $|\xi|^{-1}$ on the unit annulus and by $R^{-1}$. The same packet proof therefore gives exactly $s_{\rm W}-1$ as the necessary high-frequency order. This is valid also when that order is negative.
\end{proof}
Annular sharpness and the Besov summation endpoint follow as above. The scalar fixed-time $H^{s,p}\to L^q$ endpoints in the interior exponent range are known from the classical wave theory and D'Abbicco--Ebert \cite[Theorem~1]{DAbbiccoEbert}. The corresponding Hilbert-coefficient endpoints follow by the Marcinkiewicz--Zygmund lifting of scalar bounded operators. Apply scalar boundedness to randomized finite sums and use Khintchine and Gaussian/Rademacher moment equivalence to pass between the $p$- and $q$-moments of their norms. For general coefficients the annular bounds alone do not settle the Bessel-potential endpoint. We treat $p=q$ in Sections~\ref{critsec} and~\ref{newwave}.

In dimensions one and three the velocity operator can be written down explicitly, and the next example uses this.

\begin{example}\label{ex:sine-endpoints}
The velocity operator behaves differently from the unsmoothed sine, even without any coefficient geometry. In $d=1$, d'Alembert's formula gives for $t>0$
\[
 V(t)f(x)=\tfrac12\int_{x-t}^{x+t} f(y)\dd y.
\]
Young's inequality gives the bound $\norm{V(t)}_{L^p(X)\to L^q(X)}\lesssim t^{1-\delta}$ for $1\le p\le q\le\infty$, with a matching lower power by dilation of any nonzero scalar compactly supported test. In $d=3$, Kirchhoff's formula gives $V(t)=t\,\sigma_t*$ for $t>0$. Equation \eqref{eq:sphere-improving} at $p=4/3,q=4$ therefore implies
\[
 \norm{V(t)f}_{L^4(X)}\lesssim t^{-1/2}\norm f_{L^{4/3}(X)}
\]
for every Banach coefficient space $X$, by taking the pointwise norm inside the positive spherical average. These are full propagator estimates, not merely annular bounds. Oddness gives the negative-time versions. The classical formulas and spherical improving theorem are the only inputs.
\end{example}

For the heat realization $A=-\Delta$, the Bessel-potential scale is the fractional-domain scale of $I+A$ (with spatial order $s$ corresponding to power $s/2$). For the same-exponent case this recovers the sufficient domain orders $d\mu+\varepsilon$ for Schr\"odinger and $(d-1)\mu/2+\varepsilon$ for the wave. For cross exponents the observation space is $L^q(X)$ rather than the state space $L^p(X)$. The sharp fixed-time dyadic powers above give the appropriate Euclidean benchmark for a regularized abstract calculus. For negative spatial order the Bessel-potential space is an extrapolation space, not a positive-power domain.

\section{Nondegenerate vector-valued oscillatory integrals}\label{sec:nondeg}
The phase $x\cdot y$ gives the Fourier transform and fixes the best possible decay over the class considered here. We allow the phase to vary while keeping the number of input and output variables equal. Consider
\begin{equation}\label{eq:squareop}
 T_\lambda f(x)=\int_{\R^d}e^{i\lambda\varphi(x,y)}a(x,y)f(y)\dd y,
 \qquad \lambda\ge1,
\end{equation}
where $\varphi$ is a smooth real phase, $a$ is smooth with compact support, and the mixed Hessian $\varphi_{xy}''$ is invertible on the support. In Section~\ref{sec:curved} we consider the rectangular phase $x\in\R^d$, $y\in\R^{d-1}$ with curvature. There the number of nonzero curvatures becomes a separate parameter.

The following nonstationary-phase lemma is standard. For operator-valued amplitudes the same integration by parts appears in \cite[Proposition~4.1]{Shakhmurov}.

\begin{lemma}\label{lem:nonstat}
Let $Z$ be a Banach space. Suppose $b\in C_c^\infty(\R^d;Z)$, and $\phi$ is smooth and real with $|\nabla\phi|\ge c>0$ on a neighborhood of the support of $b$. Then for every integer $N\ge0$,
\[
 \norm{\int e^{i\lambda\phi(y)}b(y)\dd y}_Z\le C_N\lambda^{-N},\qquad\lambda\ge1,
\]
where $C_N$ is controlled by the support, the lower bound, finitely many derivatives of $\phi$ and $Z$-norms of finitely many derivatives of $b$.
\end{lemma}
\begin{proof}
The differential operator
\[
 L=\frac{\nabla\phi\cdot\nabla}{i\lambda|\nabla\phi|^2}
\]
satisfies $L(e^{i\lambda\phi})=e^{i\lambda\phi}$. Integrate by parts $N$ times, with the transpose differential operator acting on $b$. The derivatives are taken in $Z$-norm and the scalar coefficients are smooth and bounded on the support. Every application produces one factor $\lambda^{-1}$. The norm of the remaining integrand is bounded by $C_N\lambda^{-N}$ on a fixed compact set. The result follows from the triangle inequality for the Bochner integral. In particular the proof works when $Z=\Lop(X)$ with operator-norm smoothness.
\end{proof}

We recall the classical scalar estimate \cite{Stein}. Only the scalar case is used, as input for the coefficient-space arguments.

\begin{lemma}\label{lem:scalarosc}
For scalar $a$ and a nondegenerate phase as in \eqref{eq:squareop},
\[
 \norm{T_\lambda}_{L^p\to L^{p'}}\lesssim\lambda^{-d/p'},
 \qquad 1\le p\le2.
\]
\end{lemma}
\begin{proof}
\pstep{Step 1. The endpoints, and a localization} The $L^1\to L^\infty$ bound is immediate from the bounded amplitude, without any decay. For the $L^2$ bound, localize $a$ to finitely many small product boxes. On a box, uniform closeness of the mixed Hessian to a fixed invertible matrix implies
\[
 |\nabla_x\varphi(x,y)-\nabla_x\varphi(x,z)|\ge c|y-z|
\]
for $y,z$ in its convex input box. Indeed, integrate the mixed Hessian on the line segment from $z$ to $y$ and compare with the fixed invertible matrix. Higher derivatives in $x$ of the phase difference are $O(|y-z|)$ by the same mean value argument.

\pstep{Step 2. The $T^*T$ argument} The scalar Hilbert-space operator $T_\lambda^*T_\lambda$ has kernel
\[
 K_\lambda(y,z)=\int e^{i\lambda(\varphi(x,z)-\varphi(x,y))}
 \overline{a(x,y)}a(x,z)\dd x.
\]
For $\lambda|y-z|\le1$ use the size bound. Otherwise apply Lemma \ref{lem:nonstat} to the normalized phase difference divided by $|y-z|$. The derivative and gradient bounds are uniform, so
\[
 |K_\lambda(y,z)|\le C_N(1+\lambda|y-z|)^{-N}.
\]
For $N>d$ both Schur integrals in $y$ and $z$ are $O(\lambda^{-d})$ by change of variables. The scalar Hilbert identity therefore gives $\norm{T_\lambda}_{2\to2}^2=\norm{T_\lambda^*T_\lambda}_{2\to2}\lesssim\lambda^{-d}$. Sum the finitely many localized $T_\lambda$ bounds. Interpolate the two endpoints with parameter $2/p'$ to obtain the stated rate. Notice that the Hilbert identity was used only in the scalar setting.
\end{proof}

Smooth operator-valued amplitudes reduce to scalar ones by an absolutely convergent Fourier expansion. This elementary separation argument, which we also use with the Gaussian ideal property, does not replace the symbol conditions of the operator-valued multiplier theory \cite{GirardiWeis}, and it says nothing about rough amplitudes.

\begin{lemma}\label{lem:amplitude}
Suppose a scalar-phase estimate from one of the source norms $L^p(X)$ or $\ga(L^2,X)$ to $L^q(X)$ is known for every smooth compactly supported scalar amplitude, uniformly in a parameter $\lambda$ with rate $D(\lambda)$. Suppose the source norm is invariant under scalar modulations in the input variable. Then the same rate holds for amplitudes $a\in C_c^\infty(\Lop(X))$ (with constants depending on finitely many operator-norm seminorms and the support), provided the scalar estimate applies to sufficiently localized product cutoffs.
\end{lemma}
\begin{proof}
Localize to finitely many product boxes in the region where the phase conditions hold. Choose a product of scalar cutoffs $\eta_1(x)\eta_2(y)$ supported in a slightly larger such box and equal to one on the support of the localized $a$. Periodize $a$ on a still larger rectangular torus after extending it by zero near the boundary. Its operator-valued Fourier coefficients $A_{k,\ell}$ satisfy, by integration by parts,
\[
 \norm{A_{k,\ell}}_{\Lop(X)}\le C_N(1+|k|+|\ell|)^{-N}
\]
for every $N$. For $N$ greater than the total dimension of the box, the Fourier series is absolutely convergent in operator norm, and equals $a$ (scalar continuous linear functionals separate points of $\Lop(X)$, and the scalar Fourier series agree). On the box we can thus write
\[
 a(x,y)=\eta_1(x)\eta_2(y)\sum_{k,\ell}e^{ik\cdot x/L_1}e^{i\ell\cdot y/L_2}A_{k,\ell},
\]
with harmless periods $L_1,L_2$. For each term, apply the scalar-amplitude estimate to the modulated input, multiply the output by a unimodular scalar, and apply the constant operator $A_{k,\ell}$ to the coefficient. These operations cost at most $\norm{A_{k,\ell}}$. For Gaussian input, scalar modulation is a physical $L^2$ unitary and hence isometric by \eqref{eq:ideal}. Summing the absolutely convergent series gives the estimate for the localized amplitude and then for $a$ itself. The proof uses one fixed scalar product cutoff per localization. Its estimates are independent of the modulation parameters.
\end{proof}

We can now prove the decay law of Theorem~\ref{thm:C} for Lebesgue and Schatten coefficients.

\begin{theorem}\label{thm:nondeg-cross}
Let $1<p,q<\infty$, $1<b<\infty$, and let $X=L^b(\Omega)$ or $X=\Sh^b$, with the richness and uniformity conventions of Section~\ref{sec:prelim}. For every phase and smooth compactly supported operator-valued amplitude in \eqref{eq:squareop},
\begin{equation}\label{eq:nondeg-cross}
 \norm{T_\lambda}_{L^p(X)\to L^q(X)}\lesssim\lambda^{-d\eta(p,q,b)},
 \qquad \eta(p,q,b)=\min\left\{\frac1{p'},\frac1q,\frac1b,\frac1{b'}\right\}.
\end{equation}
The exponent is optimal over the stated class. The single phase $x\cdot y$ with fixed product cutoffs has the matching lower bound (in the uniform-in-dimension sense for finite Schatten matrices). The estimate applies also when $q<p$, because both input and output are restricted to fixed compact sets.
\end{theorem}
\begin{proof}
\pstep{Step 1. Interpolation on the reciprocal-exponent cube} First suppose $p\le2$ and $q\ge2$. Set $x=1/p$, $y=1/q$, $z=1/b$ and $c=(1/2,1/2,1/2)$. The scalar $L^2\to L^2$ estimate of Lemma~\ref{lem:scalarosc} extends to Hilbert coefficients with norm $O(\lambda^{-d/2})$ by orthogonality. At any triple of exponents in $[0,1]^3$, compact support and boundedness of a scalar amplitude give the uniform estimate $L^p(X)\to L^q(X)$ without decay because the pointwise bound follows by integrating the input over the fixed input support, and the output is supported in a fixed set. This works for every Banach space, including the endpoint coefficient spaces. Set $\theta=2\eta$, which is positive and at most one. If $\theta=1$, the triple is $c$. Otherwise set
\[
 b_0=\frac{(x,y,z)-\theta c}{1-\theta}.
\]
Each coordinate of $b_0$ belongs to $[0,1]$ because $\theta/2\le \min(x,1-x,y,1-y,z,1-z)$. Here $x\ge1/2\ge y$. Complex interpolation of the mixed Lebesgue or Schatten norms between $b_0$ and $c$ gives $\lambda^{-d\theta/2}$. The interpolation may be performed on finite coefficient sequences and finite matrices. Its constants do not depend on their sizes. For arbitrary $p,q$, replace them in this upper-bound argument by $p_0=\min(p,2)$ and $q_0=\max(q,2)$. The exponent $\eta$ is unchanged, since the coefficient terms are at most $1/2$. H\"older's inequality on the two fixed compact supports transfers the estimate back to $p,q$. Lemma~\ref{lem:amplitude} extends the scalar-amplitude result to all the smooth operator-valued amplitudes in the statement.

\pstep{Step 2. The two scalar tests} Fix nonnegative scalar product cutoffs equal to one on small cubes about zero and take $\varphi(x,y)=x\cdot y$. A nonnegative smooth input supported in a cube of side $c/\lambda$ and of amplitude one has $L^p$ norm comparable to $\lambda^{-d/p}$. On a fixed small output cube its integral has modulus bounded below by $c_1\lambda^{-d}$, since the phase variation is small. This proves a lower bound of order $\lambda^{-d/p'}$. Applying the same argument to the scalar adjoint with exponents $q',p'$ gives the lower bound $\lambda^{-d/q}$. Rank-one coefficients give both tests in the vector-valued norm.

\pstep{Step 3. The coefficient tests} Pack $N\asymp\lambda^d$ disjoint cubes of side $c/\lambda$ inside the input cube on which its cutoff is one. On each cube put a nonnegative rescaled fixed bump $g_j$ of amplitude one, and attach the distinct coefficient vector $e_j$ in $\ell^b_N$. The input $f=\sum_jg_je_j$ has $L^p(\ell^b_N)$ norm comparable to one, because the supports are disjoint and their total volume is comparable to one.

On a fixed sufficiently small output cube, factor the constant phase at the centre of each input cube. The residual phase is uniformly small. Each output coefficient then has modulus at least $c_2\lambda^{-d}$. Consequently its $L^q(\ell^b_N)$ norm is at least $c_3 N^{1/b}\lambda^{-d}\asymp\lambda^{-d/b'}$.

Repeat on the adjoint with coefficient exponent $b'$ and spatial exponents $q',p'$. Finite-dimensional duality gives the other lower bound $\lambda^{-d/b}$. The disjoint-function and diagonal embeddings realize the finite-dimensional tests in the stated coefficient classes. Taking the largest of the four lower bounds proves optimality. For $1\le\lambda$ in a bounded interval a single scalar test and continuity give a positive uniform lower bound.
\end{proof}

The nondegenerate $L^2$ input is classical \cite{Stein}. The extra decay terms here are determined by the compact-support interpolation and the disjoint coefficient tests. On the conjugate line $q=p'$, the formula becomes $\eta=\min(1/p',1/b,1/b')$, giving precisely the classical scalar decay when $p\le b\le p'$. The following formulation also records the Fourier-type obstruction for arbitrary Banach coefficients.

\begin{theorem}\label{thm:nondeg}
For $X=L^b(\Omega)$ under the richness assumption, or $X=\Sh^b$ uniformly in matrix dimension, $1<b<\infty$, the estimate
\begin{equation}\label{eq:nondeg}
 \norm{T_\lambda f}_{L^{p'}(X)}\le C_{a,\varphi,p,b}\lambda^{-d/p'}\norm f_{L^p(X)}
\end{equation}
for every smooth compactly supported operator-valued amplitude and every smooth real nondegenerate mixed-Hessian phase holds if and only if
\[
 1\le p\le\min(b,b').
\]
Here $1\le p\le2$ is understood. For an arbitrary Banach space $X$, the universal estimate \eqref{eq:nondeg} at $p=2$ holds if and only if $X$ is isomorphic to Hilbert space. More generally, for arbitrary $X$, universal \eqref{eq:nondeg} at exponent $p$ necessarily implies Fourier type $p$.
\end{theorem}
\begin{proof}
\pstep{Sufficiency} For the stated coefficient classes and $1<p\le2$, Theorem~\ref{thm:nondeg-cross} with $q=p'$ proves the desired estimate exactly when $p\le b\le p'$. At $p=1$ the Bochner integral triangle inequality gives the estimate for every Banach space and smooth bounded amplitude. For an arbitrary Hilbertian $X$ at $p=2$, conjugate by the isomorphism to a Hilbert space and apply Hilbert tensorization of Lemma~\ref{lem:scalarosc}, followed by Lemma~\ref{lem:amplitude}.

\pstep{Necessity} Use the single phase $\varphi(x,y)=x\cdot y$, and amplitude $\eta(x)\psi(y)I_X$ with scalar compactly supported cutoffs equal to one on fixed neighborhoods of zero. If $f$ is a smooth finite tensor supported in the neighborhood where $\psi=1$, then
\[
 T_\lambda f(x)=(2\pi)^{d/2}\eta(x)\widehat f(-\lambda x).
\]
The asserted bound and the change of variables $\xi=-\lambda x$ give
\[
 \norm{\eta(-\xi/\lambda)\widehat f(\xi)}_{L^{p'}_\xi(X)}\lesssim\norm f_{L^p(X)}.
\]
As $\lambda\to\infty$, the cutoff tends pointwise to one. Fatou gives the Hausdorff--Young bound for these compactly supported inputs (for $p'=\infty$ the conclusion follows from pointwise convergence and the uniform essential supremum, or simply the triangle inequality). Dilation and translation place any smooth compactly supported input in the permitted neighborhood. The Hausdorff--Young scaling is exact since the norm ratio is unchanged since $1/p+1/p'=1$. Approximation gives Fourier type $p$. Proposition \ref{prop:fouriertype} yields the necessity for Lebesgue and Schatten coefficients. At $p=2$, Kwapie\'n's theorem gives Hilbertian geometry for arbitrary $X$.
\end{proof}
The scalar phase theorem and the Fourier-type and interpolation mechanisms are classical \cite{Stein,GC1998,GirardiWeis}. The universal necessity test is the cut-off Fourier phase, and the sufficient range includes smooth operator-valued amplitudes.

We stress the scope of Theorem~\ref{thm:nondeg}.

\begin{remark}\label{rem:nondegscope}
This last theorem does not say that Fourier type $p<2$ alone suffices for arbitrary Banach spaces and all nondegenerate phases. It proves necessity in general, and exact sufficiency for the stated coefficient classes. The $p=2$ characterization is unconditional.
\end{remark}

The next remark explains the role of the coefficient norm in an earlier argument of the first author.

\begin{remark}\label{rem:shakhmurov}
Section~4 of \cite{Shakhmurov} studies oscillatory integrals for an elliptic unique continuation problem. The nonstationary estimate uses integration by parts in norm, as in Lemma~\ref{lem:nonstat}. A quadratic expansion of the squared $L^2(X)$ norm, however, requires an inner product or a separate Hilbert space factorization. Theorem~\ref{thm:nondeg} makes the obstruction precise. Even with scalar amplitudes the universal $\lambda^{-d/2}$ estimate on $L^2(X)$ forces $X$ to be Hilbertian. This observation concerns only the oscillatory estimate.
\end{remark}

\section{Curved Carleson--Sj\"olin estimates and Gaussian energy}\label{sec:curved}
\sectionmark{Curved Carleson--Sj\"olin estimates}
Theorem~\ref{thm:D} involves two data norms. The Gaussian estimate follows by applying the scalar estimate before taking the coefficient norm. For Bochner data the lower endpoint requires a separate argument. Section~\ref{transfer} treats full curvature, and Section~\ref{tracecurves} explains how the even exponents $4$ and $6$ enter the matrix argument.

We consider the operator
\begin{equation}\label{eq:curvedop}
 T_\lambda f(x)=\int_{\R^{d-1}}e^{i\lambda\varphi(x,y)}a(x,y)f(y)\dd y,
 \qquad x\in\R^d,\quad d\ge2.
\end{equation}
The real smooth phase and smooth compact amplitude satisfy the mixed-rank condition $\rank\varphi_{xy}''=d-1$ on a neighborhood of the support. For each fixed $x$, the image $y\mapsto\varphi_x(x,y)$ is a local immersed hypersurface. Assume at least $\kappa$ principal curvatures do not vanish, $1\le\kappa\le d-1$. Equivalently, if a unit vector $\nu$ satisfies $\nu^t\varphi_{xy}''=0$, then the matrix $\partial_y^2(\nu^t\varphi_x)$ has rank at least $\kappa$. On compact patches the required nonvanishing bounds are uniform.

We use the precise scalar endpoint of Bak and Seeger \cite[Theorem 1.2]{BakSeeger}.
\begin{equation}\label{eq:BS}
 \norm{T_\lambda}_{L^2(\R^{d-1})\to L^{q_\kappa,2}(\R^d)}\lesssim\lambda^{-d/q_\kappa},
 \qquad q_\kappa=2+\frac4\kappa.
\end{equation}
Here $L^{q,2}$ is the Lorentz space defined by decreasing rearrangement. It embeds in $L^q$ for $q>2$. We use this consequence first to prove the Gaussian estimate and the upper part of the Bochner range.

\begin{theorem}\label{thm:curved}
Let $q=q_\kappa$ and $X=L^a(\Omega)$, $1\le a<\infty$. For smooth operator-valued amplitudes in \eqref{eq:curvedop} the following estimates hold.
\begin{align}
 \norm{T_\lambda f}_{L^q(\R^d;X)}&\lesssim\lambda^{-d/q}\norm f_{L^2(\R^{d-1};X)},
 &&2\le a\le q;\label{eq:curvedBochner}\\
 \norm{T_\lambda f}_{L^q(\R^d;X)}&\lesssim\lambda^{-d/q}\norm f_{\ga(L^2(\R^{d-1}),X)},
 &&1\le a\le q.\label{eq:curvedGamma}
\end{align}
The constants depend on the phase, amplitude and exponents, not on the coefficient dimension or a particular finite tensor.
\end{theorem}
\begin{proof}
For a scalar amplitude, apply \eqref{eq:BS} and its Lebesgue consequence to each coefficient point $\omega$. Since $a\le q$, Minkowski gives
\begin{align*}
 \norm{T_\lambda f}_{L^q_x(L^a_\omega)}
 &\le\norm{T_\lambda f}_{L^a_\omega(L^q_x)}\\
 &\lesssim\lambda^{-d/q}\norm f_{L^a_\omega(L^2_y)}.
\end{align*}
If $a\ge2$, Minkowski also gives $\norm f_{L^a_\omega(L^2_y)}\le\norm f_{L^2_y(L^a_\omega)}$, which proves \eqref{eq:curvedBochner}. For the Gaussian estimate instead apply Lemma \ref{lem:square}, valid throughout the stated range including $a=1$. This proves \eqref{eq:curvedGamma}. Both input norms are invariant under scalar input modulation. Lemma \ref{lem:amplitude} applies on small product patches preserving the rank and curvature conditions, so both estimates persist for smooth operator-valued amplitudes. The output extends by continuity from finite tensors to the respective completed input space.
\end{proof}
Theorem~\ref{thm:curved} is a direct consequence of the Bak--Seeger endpoint \cite[Theorem~1.2]{BakSeeger}, Minkowski's inequality and the Gaussian square function. Vector-valued Carleson--Sj\"olin inequalities were already discussed by M\"uller \cite[p.~688]{MuellerICM}, for a different arrangement of oscillatory families and sequence norms, and Mattsson \cite[Section~3.3]{Mattsson} obtains vector-valued estimates by sparse domination. The question here is the exact Bochner and Gaussian coefficient geometry.

For Bochner input the next theorem gives necessary conditions. It concentrates the input on a small cap and separates the coefficients by translation.

\begin{theorem}\label{thm:cap-obstruction}
For full curvature $\kappa=d-1$, put $q_{d-1}=2(d+1)/(d-1)$. Suppose a dimension-uniform bound
\begin{equation}\label{eq:capclaim}
 \norm{T_\lambda f}_{L^{q_{d-1}}(\R^d;\ell_N^a)}\le C\lambda^{-d/q_{d-1}}\norm f_{L^2(\R^{d-1};\ell_N^a)}
\end{equation}
holds for all $N$, $\lambda\ge1$, and full-curvature phases as above, already for scalar amplitudes. Then
\begin{equation}\label{eq:caprange}
 \frac{2(d+1)}{d+2}\le a\le q_{d-1}.
\end{equation}
The same necessary conditions apply to rich $L^a$ coefficients and to uniform Schatten $\Sh^a$ estimates, by their diagonal $\ell_N^a$ subspaces.
\end{theorem}
\begin{proof}
\pstep{Step 1. Reduction to an extension operator} It suffices to test the fixed paraboloid phase
\[
 \varphi(x,y)=x'\cdot y+x_d|y|^2,
 \qquad x=(x',x_d)\in\R^{d-1}\times\R,
\]
with fixed smooth product cutoffs equal to one near the origin and on a compact input patch $U$. On that patch define the extension operator
\[
 Eg(z)=\int_Ue^{i(z'\cdot y+z_d|y|^2)}g(y)\dd y.
\]
For data supported in $U$, \eqref{eq:capclaim} and the substitution $z=\lambda x$ give $\norm{\eta(z/\lambda)Ef(z)}_{q_{d-1}}\lesssim\norm f_{L^2(\ell_N^a)}$ with a scalar cutoff $\eta$ equal to one near zero. Let $\lambda\to\infty$ and apply Fatou. Thus the asserted universal estimate implies the global dimension-uniform extension estimate for this patch.

\pstep{Step 2. The lower coefficient exponent} Pack $N\asymp\delta^{-(d-1)}$ disjoint cubes of side comparable to $\delta$ in a fixed smaller patch, with centers $y_j$. Choose a fixed nonnegative smooth bump supported in the unit cube and normalize the translated and dilated functions $g_j$ in $L^2$. Thus $\norm{g_j}_2=1$ and $\int g_j\asymp\delta^{(d-1)/2}$. Set $f(y)=\sum_{j=1}^Ng_j(y)e_j$, where $e_j$ is the $j$-th coefficient unit vector. Since the input supports are disjoint, $\norm f_{L^2(\ell_N^a)}=\sqrt N$ for every $a$.

On the physical ball $|z|\le c\delta^{-1}$ the oscillatory phase difference between $y$ and $y_j$ is bounded in absolute value by $C c$, uniformly over each cube by the mean value theorem and boundedness of $y$ on $U$. Choose $c$ sufficiently small. Removing the constant phase at $y_j$, the real part of the integrand is then at least half of $g_j$. Consequently
\[
 |Eg_j(z)|\gtrsim\delta^{(d-1)/2}
 \quad (|z|\le c\delta^{-1})
\]
for every $j$. The $\ell_N^a$ output norm is at least $cN^{1/a}\delta^{(d-1)/2}$ on that ball, whose volume is comparable to $\delta^{-d}$. Dividing its $L^{q_{d-1}}$ lower bound by $\sqrt N$, we get
\begin{align*}
 \frac{\norm{Ef}_{L^{q_{d-1}}(\ell^a)}}{\norm f_{L^2(\ell^a)}}
 &\gtrsim N^{1/a-1/2}\delta^{(d-1)/2-d/q_{d-1}}\\
 &\asymp \delta^{(d-1)(1-1/a)-d/q_{d-1}}.
\end{align*}
Uniform boundedness as $\delta\downarrow0$ forces the exponent to be nonnegative. Substitution of $q_{d-1}$ and division by $d-1>0$ gives $1/a\le (d+2)/(2(d+1))$, the lower endpoint in \eqref{eq:caprange}.

\pstep{Step 3. The upper coefficient exponent} Choose a nonzero smooth scalar $g$ supported in $U$. Its extension $w=Eg$ is nonzero (for example choose $g\ge0$), and continuous. There is a small physical ball $B$ on which $|w|\ge c>0$. Choose vectors $z_j\in\R^d$ so that the balls $B+z_j$ are disjoint. Put
\[
 f_j(y)=e^{-i(z'_j\cdot y+z_{j,d}|y|^2)}g(y),\qquad f=\sum_jf_je_j.
\]
The input norm is $N^{1/a}\norm g_2$, since every component has the same pointwise modulus. But $Ef_j(z)=w(z-z_j)$, hence the output norm is at least $c|B|^{1/q_{d-1}}N^{1/q_{d-1}}$ on the union of the disjoint translated balls in the $L^{q_{d-1}}$ norm. This forces $1/q_{d-1}\le1/a$, or $a\le q_{d-1}$. These two necessary conditions prove the theorem.
\end{proof}
The disjoint-input and translated-output tests give the two bounds in \eqref{eq:caprange}. We prove below that both are sharp for rich Lebesgue coefficients.

For Gaussian input the range of Theorem~\ref{thm:curved} is exact.

\begin{corollary}\label{cor:curved-gamma-iff}
Fix $1\le\kappa\le d-1$, $q=q_\kappa$. On rich Lebesgue coefficient spaces $X=L^a(\Omega)$, $1\le a<\infty$, the universal estimate \eqref{eq:curvedGamma} for the phases with at least $\kappa$ nonvanishing curvatures and smooth operator-valued amplitudes holds if and only if $a\le q$. Equivalently, for the family $\ell_N^a$ the estimate is uniform in $N$ exactly in this range.
\end{corollary}
\begin{proof}
The sufficiency is Theorem~\ref{thm:curved}. For necessity it is enough to use the fixed full-curvature paraboloid phase (which belongs to the class for every $\kappa\le d-1$) and scalar compact product cutoffs. As in Step~1 of the proof of Theorem~\ref{thm:cap-obstruction}, dilation and Fatou give the extension estimate $E:\ga(L^2(U),\ell_N^a)\to L^q(\R^d;\ell_N^a)$, with a uniform bound. Choose $g\in C_c^\infty(U)$ with nonzero extension $w=Eg$ and a ball $B$ where $|w|\ge c>0$. Choose $z_j$ such that $B+z_j$ are pairwise disjoint and put
\[
 f_j(y)=e^{-i(z'_j\cdot y+z_{j,d}|y|^2)}g(y),\qquad f=\sum_{j=1}^N f_j e_j.
\]
By the Gaussian square-function identity, $\norm{f}_{\ga(L^2,\ell_N^a)}\asymp_a N^{1/a}\norm g_2$, with no requirement that the scalar functions $f_j$ be orthogonal. But $Ef_j=w(\cdot-z_j)$, so the output norm is bounded below by $c|B|^{1/q}N^{1/q}$. Letting $N\to\infty$ forces $a\le q$. Isometric disjoint-function embeddings give the same test in the rich Lebesgue spaces. This proves the equivalence.
\end{proof}

Figure~\ref{fig:curved} compares the two ranges for full curvature.

\begin{remark}\label{rem:gap}
In dimension three at full curvature, $q_{d-1}=4$. For Gaussian data the exact range is $1\le a\le4$. For Bochner data it is $8/5\le a\le4$ by Theorem~\ref{threeest}. The estimate below $a=2$ uses an additional scalar trace ideal bound.
\end{remark}

\begin{figure}[!htb]\centering
\begin{tikzpicture}[x=22mm,y=10mm,font=\footnotesize]
 \def\as{2.0} \def\tw{2.85} \def\qd{4.7} \def\en{5.7}
 % Gaussian row
 \node[anchor=east] at (0.9,1.6) {Gaussian data};
 \fill[midgray] (1,1.35) rectangle (\qd,1.85);
 \draw (1,1.35) rectangle (\qd,1.85);
 \draw (\qd,1.35) rectangle (\en,1.85);
 \node at ({(\qd+\en)/2},1.6) {fails};
 % Bochner row
 \node[anchor=east] at (0.9,0.4) {Bochner data};
 \draw (1,0.15) rectangle (\as,0.65);
 \fill[midgray] (\as,0.15) rectangle (\qd,0.65);
 \draw (\as,0.15) rectangle (\qd,0.65);
 \draw (\qd,0.15) rectangle (\en,0.65);
 \node at ({(1+\as)/2},0.4) {fails};
 \node at ({(\qd+\en)/2},0.4) {fails};
 % axis
 \draw[->] (1,-0.25) -- (\en+0.2,-0.25) node[right] {$a$};
 \foreach \x/\l in {1/{1},\as/{a_*},\tw/{2},\qd/{q_{d-1}}}{
   \draw (\x,-0.33) -- (\x,-0.17); \node[below] at (\x,-0.33) {$\l$};}
\end{tikzpicture}
\caption{Full curvature in Theorem~\ref{thm:D}. Shading includes both endpoints. The left Bochner endpoint is $a_*=2(d+1)/(d+2)$ and both upper endpoints equal $q_{d-1}=2(d+1)/(d-1)$.}\label{fig:curved}
\end{figure}

\subsection{Abstract lifting and spectral applications}

The proof of \eqref{eq:curvedGamma} did not use the oscillatory formula after the scalar estimate was available. We record the general consequence, which makes the connection with dispersive estimates explicit.

\begin{corollary}\label{cor:Hilbertlift}
Let $T:L^2(Y)\to L^q(Z)$ be any bounded scalar operator on measure spaces, $2\le q<\infty$. For $X=L^a(\Omega)$ with $1\le a\le q$,
\[
 \norm{T\otimes I_X}_{\ga(L^2(Y),X)\to L^q(Z;X)}\lesssim_a\norm T_{2\to q}.
\]
For $2\le a\le q$, the Gaussian input norm may be replaced by $L^2(Y;X)$. If the scalar operator is a spectral projector, oscillatory integral or homogeneous propagation operator, the same parameter-dependent rate is retained.
\end{corollary}
\begin{proof}
Apply scalar $T$ to each coefficient component of a finite tensor, then Minkowski to move $L^a_\omega$ outside $L^q_Z$. The scalar bound gives $C\norm f_{L^a_\omega(L^2_Y)}$. Lemma \ref{lem:square} proves the first assertion and Minkowski gives the second. Completion proves the result. The operator need not be a convolution. No translation invariance was used.
\end{proof}
This is the standard lifting by Minkowski's inequality and the Gaussian square function \cite{HNVW2}. In the spectral-cluster application below, the scalar estimate with its Lorentz improvement is due to Bak and Seeger \cite[Corollary~1.3]{BakSeeger}. The question is which coefficient geometries preserve it.

For example, the scalar Bak--Seeger spectral-cluster corollary \cite[Corollary 1.3]{BakSeeger} for a smooth compact boundaryless $d$-dimensional Riemannian manifold, with $P_\lambda=\one_{[\lambda,\lambda+1]}(\sqrt{-\Delta_M})$, is
\[
 \norm{P_\lambda}_{L^2(M)\to L^{q_{d-1},2}(M)}\lesssim_M \lambda^{1/q_{d-1}},\qquad \lambda\ge1.
\]
The same spectral power therefore holds with Gaussian data and $1\le a\le q_{d-1}$. To reach the lower Bochner endpoint we use a scalar trace ideal estimate before passing to vector values.

\subsection{One coefficient range for three estimates}\label{transfer}
For full curvature the Schatten estimates of Frank and Sabin \cite{FSosc} allow us to reach the lower endpoint from Theorem~\ref{thm:cap-obstruction}. For $d\ge2$ write
\[
 h=d-1,\qquad q=\frac{2(d+1)}{d-1},\qquad
 b=\frac{2(d+1)}{d+2},\qquad \alpha=\frac{d-1}{2(d+1)} .
\]
The dimension $d$ counts the output variables of an oscillatory integral, the spacetime variables of a Schr\"odinger solution or the spatial variables of a spectral cluster. The next theorem shows that one coefficient interval governs all three estimates.

\begin{theorem}\label{threeest}
Let $X=L^a(\Omega)$ have arbitrarily many disjoint sets of positive finite measure. Each of the following three estimates holds precisely for
\[
                         \boxed{\, b\le a\le q\,} .
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every full-curvature phase and scalar amplitude as in Section~\ref{sec:curved},
$\|T_\lambda f\|_{L^q_x(X)}\lesssim\lambda^{-d/q}\|f\|_{L^2_y(X)}$.
\item For the free group in $h$ spatial dimensions,
$\|e^{it\Delta}f\|_{L^q(\R^{1+h};X)}\lesssim \|f\|_{L^2(\R^h;X)}$.
\item On every smooth compact boundaryless Riemannian $d$-manifold $M$, for unit spectral intervals of $\sqrt{-\Delta_M}$,
\[
 \|P_\lambda f\|_{L^q(M;X)}\lesssim_M
           \lambda^\alpha\|f\|_{L^2(M;X)},\qquad
 P_\lambda=\one_{[\lambda,\lambda+1)}(\sqrt{-\Delta_M}),\quad\lambda\ge1 .
\]
\end{enumerate}
In \textup{(iii)} the round sphere alone forces both endpoints. In all three statements necessity can be tested on finite coordinate spaces with constants independent of their size.
\end{theorem}
\noindent In particular the interval in dimension three is $[8/5,4]$ in all three cases. The initial data in \textup{(ii)} are in physical space. Replacing that norm by the Fourier-side Bochner norm would require a separate argument.

\pstep{A finite matrix estimate}
For $r\ge2$ define $K_r(X)$ as the least constant such that for every finite scalar matrix $A=(a_{ij})$ and list $(x_j)$,
\begin{equation}\label{ampl}
 \left(\sum_i\Big\|\sum_j a_{ij}x_j\Big\|^2\right)^{1/2}
         \le K_r(X)\,\|A\|_{S^r}\left(\sum_j\|x_j\|^2\right)^{1/2}.
\end{equation}
Here $S^r=\Sh^r$ denotes the Schatten norm. The condition is sufficient and can be stronger than the required estimate. For example, $L^q$ satisfies the three estimates even though $K_{2(d+1)}(L^q)=\infty$ on a rich measure space.

The next lemma turns a weighted Schatten bound for a scalar operator into a Bochner bound.

\begin{lemma}\label{weighted}
Suppose $T:L^2(Y)\to L^q(Z)$, $q>2$, is scalar and
\[
 \|M_w T\|_{S^r}\le B\|w\|_{2q/(q-2)}
\]
for simple weights of finite support measure. Then the Bochner bound for $T$ holds with constant $B K_r(X)$. Moreover $K_2(X)\le1$ for every $X$ and $K_r([Y_0,H]_{1-2/r})\le1$ for complex interpolation with a Hilbert space $H$. For $L^a$ as in Theorem~\ref{threeest} and infinite Schatten $S^a$,
\[
 K_r(X)<\infty\quad\Longleftrightarrow\quad
                    |1/a-1/2|\le 1/r .
\]
\end{lemma}

\begin{proof}
For a scalar operator $A$ in $S^r$ compress its input and output to spans of disjoint normalized indicators. Both compressions are contractions and the matrix Schatten norm cannot increase. Apply \eqref{ampl}. Simple tensors, followed by approximation of the finitely many output coordinates in $L^2$, give
$\|A\otimes I_X\|_{L^2(X)\to L^2(X)}\le K_r(X)\|A\|_{S^r}$. Now use $A=M_w T$ and take the supremum over the unit ball of weights. The resulting left side is exactly $\|Tf\|_{L^q(X)}$ by duality applied to $\|Tf\|^2$.

For $S^2$ use the matrix of absolute values and its Hilbert--Schmidt norm. At $S^\infty$ use Hilbert space amplification. Interpolating the bilinear map $(A,x)\mapsto Ax$ on the finite arrays gives the assertion by the usual complex interpolation identities \cite{BL,Simon}. This proves sufficiency on the indicated scales, first for finite matrices and simple functions and then by approximation. For necessity take a normalized Fourier matrix of size $N$ and the $N$ coordinate vectors in $\ell_N^a$. The norm ratio on $\ell_N^2(\ell_N^a)$ is $N^{1/a-1/2}$. Applying its inverse to the output gives the reciprocal ratio. Its Schatten norm is $N^{1/r}$. Disjoint functions and diagonal matrices give both tests.
\end{proof}

\begin{proof}[Proof of the upper estimates in Theorem~\ref{threeest}]
Here $2q/(q-2)=d+1$ and $r=2(d+1)$. The scalar inequalities in \cite[Theorem~1 and the remarks following it]{FSosc} are
\[
 \|M_wT_\lambda\|_{S^r}\lesssim\lambda^{-d/q}\|w\|_{d+1},
 \qquad
 \|M_w P_\lambda\|_{S^r}\lesssim_M\lambda^\alpha\|w\|_{d+1}.
\]
In the spectral case use the equality of the squared nonzero singular values of $M_wP_\lambda$ with the eigenvalues of $M_wP_\lambda M_{\bar w}$. Half-open intervals may be obtained by restricting a closed cluster. The lemma proves (i) and (iii) when $b\le a\le b'$.

For (ii) the weighted bound follows directly from the energy and decay argument below, with $\kappa=h$, by Plancherel and the free kernel of modulus $(4\pi|t-s|)^{-h/2}$. That proof uses only Lemma~\ref{weighted} for the upper estimate. In particular, it acts directly on physical data. No vector-valued Plancherel assertion enters.

For each of the three scalar maps, Minkowski gives the rest of the range $2\le a\le q$ by moving the coefficient norm outside the output norm, applying the scalar estimate and then moving it inside the input norm. This completes sufficiency. Lemma~\ref{weighted} proves all three bounds for every $X$ with $K_{2(d+1)}(X)<\infty$, in particular for Schatten coefficients $b\le a\le b'$. This particular argument gives only a sufficient interval for Schatten coefficients. Section~\ref{tracecurves} reaches the upper endpoint in two dimensions and three dimensions for \textup{(i)}, \textup{(ii)} and the round sphere in \textup{(iii)}.
\end{proof}

\begin{proof}[Proof of necessity in Theorem~\ref{threeest}]
Theorem~\ref{thm:cap-obstruction} supplies both tests for (i). For (ii), modulate a fixed nonzero Schwartz function into $N$ distinct components. The common input modulus gives $N^{1/a}$, while by the Galilean identity the outputs have disjoint translated observation boxes on a time interval away from zero if the velocities are sufficiently separated. This gives $a\le q$.

For the opposite inequality place $N\asymp L^h$ disjoint translates of one compact smooth bump $g$ in separate coordinates in a ball of radius $cL$. Choose $\int g\ne0$. For $L\le t\le2L$ and $|x|\le cL$, each output has modulus at least $c_1 L^{-h/2}$ by the Fresnel formula, since after removal of the central phase the frequency argument is uniformly small for small $c$. Hence
\[
        L^{d/q} N^{1/a} L^{-h/2}\lesssim \sqrt N .
\]
This is $a\ge b$.

\pstep{Spectral clusters on the sphere}
Write $P_n$ here for the degree-$n$ harmonic projection on $\mathbb S^d$. Its frequency $\sqrt{n(n+d-1)}$ is separated from the next by more than one, so it is a unit cluster. Work with probability area. Constants may depend on $d$.

To see that $a\le q$ is necessary, fix a pole $v$ and use the bounded polynomial $f_v(x)=\cos(n\arccos(x\cdot v))$. With $\mu=(d-1)/2$ its projection is
\[
 P_n f_v(x)=\frac{n!}{2(\mu)_n}\,C_n^\mu(x\cdot v),\qquad
 P_n f_v(v)=\frac{(2\mu)_n}{2(\mu)_n}\asymp n^{(d-1)/2}.
\]
Here $(u)_n$ is the rising factorial. Compare the leading Chebyshev and Gegenbauer coefficients, using $(1-2xt+t^2)^{-\mu}=\sum C_j^\mu(x)t^j$ and the spherical addition formula \cite{Dai}. The maximum modulus occurs at the pole by Cauchy--Schwarz for the reproducing kernel. Markov's polynomial inequality keeps at least half this size at distance $c/n$ from the pole. Use $N\to\infty$ disjoint such caps with distinct poles. The input costs at most $N^{1/a}$, the output at least $c N^{1/q}n^{(d-1)/2-d/q}=cN^{1/q}n^\alpha$.

\pstep{The lower coefficient bound on the sphere}
Fix a pole $e_0$. Choose $N\asymp n^{(d-1)/2}$ unit vectors $v_j\perp e_0$ separated by $n^{-1/2}$ on the equatorial sphere. In the plane spanned by $e_0,v_j$ write $x\cdot e_0+i x\cdot v_j=r_j e^{i\theta_j}$. The function
$u_j=r_j^n e^{in\theta_j}$ is a degree-$n$ harmonic. Put $f_j=\chi(\theta_j)u_j$, with $\chi$ a smooth periodic bump supported in $(\pi/3,2\pi/3)$ and of nonzero mean $c_0$. Values at $r_j=0$ are immaterial.

On this support, for $x'=x-(x\cdot e_0)e_0$ and $w=x'/|x'|$,
$1-r_j^2=|x'|^2(1-(w\cdot v_j)^2)$, where $|x'|$ is bounded below and $w\cdot v_j>0$. Thus
$|f_j(x)|\le C e^{-c n|w-v_j|^2}$. Packing on the equator gives $\| (f_j)\|_{L^2(\ell^a)}\lesssim1$ for all $a\ge1$.

We claim uniformly in $j$ that
\begin{equation}\label{beam}
       \|P_n f_j-c_0 u_j\|_2\lesssim n^{-1} n^{-(d-1)/4}.
\end{equation}
Expand $\chi$ in Fourier modes. Positive modes are killed since angular frequency then exceeds $n$. For mode $-k$, $1\le k\le n/2$, subtract $r_j^{n-k}e^{i(n-k)\theta_j}$, a harmonic of lower degree. The difference has modulus at most $k(1-r_j)r_j^{n-k}$. The variable $r_j^2$ has beta density $\mu(1-s)^{\mu-1}\dd s$ on $(0,1)$, so integrating its square gives an $L^2$ norm at most $C k n^{-1-\mu/2}$. The remaining Fourier tail costs $O(n^{-L})\|u_j\|_2$ for every $L$, and $\|u_j\|_2\asymp n^{-\mu/2}$. This proves \eqref{beam}.

On the cap of radius $c n^{-1/2}$ around $e_0$ all $|u_j|$ are bounded below. By \eqref{beam} the relative measure of the bad set for each coordinate is $O(n^{-3/2})$, since the cap has measure comparable to $n^{-d/2}$. Averaging in $j$ shows that on at least half this cap at least half the coordinates have projected modulus bounded below. It follows that
\[
               N^{1/a} n^{-d/(2q)}\lesssim n^\alpha .
\]
Substitution yields $1/a\le (d+2)/(2(d+1))$. This proves necessity.
\end{proof}

\subsection{Energy and decay}
The following theorem connects the argument to abstract wave and Schr\"odinger equations. The energy and decay hypotheses follow Keel and Tao \cite{KeelTao}. The intervening scalar Schatten estimate belongs to the theory of orthonormal Strichartz estimates \cite{FSosc,BLN}. We include its short diagonal proof to make the exact constants in the powers of energy and decay transparent.

\begin{theorem}\label{KTsharp}
Let $\kappa\ge1$ be an integer and put
\[
 \sigma=\kappa/2,\qquad Q=2+4/\kappa,\qquad
 B=\frac{2(\kappa+2)}{\kappa+3},\qquad r=2(\kappa+2).
\]
Suppose $U(t):L^2(Y)\to L^2(Z)$ is a strongly measurable scalar family on standard $\sigma$-finite measure spaces, and
\[
 \|U(t)\|_{2\to2}\le M,\qquad
 \|U(t)U(s)^*\|_{1\to\infty}\le D |t-s|^{-\sigma}\quad(t\ne s).
\]
Then
\begin{equation}\label{ktb}
 \|U(\cdot)f\|_{L^Q(\R\times Z;X)}
 \lesssim_\kappa M^{\sigma/(1+\sigma)}D^{1/(2+2\sigma)}
                   \|f\|_{L^2(Y;X)}
\end{equation}
holds universally for $X=L^a$ exactly when $B\le a\le Q$, with the same disjoint-set hypothesis as in Theorem~\ref{threeest}. It also holds for every $X$ with $K_r(X)<\infty$, with that extra factor.
\end{theorem}

\begin{proof}
Write $Tf(t)=U(t)f$. Start with finite time intervals and a nonnegative simple spacetime weight $w$ of finite support measure. On the strip $-1\le\Re z\le\sigma$ use the analytic family with time kernel
\[
 (1+z)|t-s|^z M_{w(t)^{1+z}} U(t)U(s)^* M_{w(s)^{1+z}}.
\]
Powers are zero off the support. At $\Re z=-1$ its $L^2$ norm is bounded by $C_z M^2$. Indeed the unweighted family factors through convolution in time on $L^2(\R;L^2(Y))$ between the pointwise adjoint and forward maps. The Fourier multiplier of $(1+z)|t|^z$ for $-1<\Re z<0$ is
$2\Gamma(2+z)\cos(\pi(1+z)/2)|\tau|^{-1-z}$, by inserting exponential damping and taking a limit. This gives the bounded boundary value, including $z=-1$. In pairings of compact time support the Hilbert-valued Fourier transforms are bounded near zero and square integrable at infinity. Dominated convergence therefore gives continuity up to this edge.

At $\Re z=\sigma$ the Hilbert--Schmidt norm is bounded by
$|1+z|D\|w\|_{2+2\sigma}^{2+2\sigma}$ by the pointwise kernel estimate. Equivalently compress to normalized indicators of disjoint spacetime sets, integrate the absolute bilinear bound and sum their squares by Cauchy--Schwarz. Interpolate at zero with fraction $1/(1+\sigma)$, in finite compressions first. The boundary constants grow at most exponentially and can be absorbed by a Gaussian factor in the strip. This gives
\[
 \|M_wTT^*M_w\|_{S^{2(1+\sigma)}}\lesssim_\sigma
             M^{2\sigma/(1+\sigma)}D^{1/(1+\sigma)}\|w\|_{2+2\sigma}^2 .
\]
Taking square roots gives the hypothesis of Lemma~\ref{weighted}, since $2Q/(Q-2)=2+2\sigma$. Exhaust time and use that lemma for $B\le a\le2$ and Minkowski for $2\le a\le Q$. The weighted bound already implies the scalar estimate by duality. The free Schr\"odinger group in $\kappa$ spatial dimensions satisfies the hypotheses by Plancherel and its explicit kernel. The two tests for Theorem~\ref{threeest}(ii) prove necessity for the universal assertion.
\end{proof}

\subsection{Every curvature rank}
Consider the phases of Section~\ref{sec:curved}, with at least $\kappa$ nonzero principal curvatures. Assume that $L^a$ is rich and retain $Q,B,r$ from Theorem~\ref{KTsharp}. The energy and decay argument gives the exact Bochner range for every curvature rank.
\begin{corollary}\label{rankcf}
The estimate
\[
       \|T_\lambda f\|_{L^Q_x(L^a)}\lesssim\lambda^{-d/Q}
                               \|f\|_{L^2_y(L^a)}
\]
holds for every such phase exactly for $B\le a\le Q$. The corresponding upper bound holds for any $X$ with $K_r(X)<\infty$. Smooth operator-valued amplitudes in operator norm are allowed.
\end{corollary}
\begin{proof}
First localize to a small product patch and use scalar amplitude. Put $x=(x',t)$ and take $U(t)f=T_\lambda f(\cdot,t)$. Normalize the mixed block at the centre to $\binom{I_{d-1}}0$ and choose a nonsingular $\kappa$-block of $\varphi_{tyy}$. Lemma~\ref{lem:scalarosc} in dimension $d-1$ gives $M\lesssim\lambda^{-(d-1)/2}$ uniformly.

For the kernel of $U(t)U(s)^*$ the phase is $\varphi(x',t,y)-\varphi(z',s,y)$. When $|x'-z'|\ge c|t-s|$ its $y$-gradient has size at least $|x'-z'|/2$ on a sufficiently small patch, for fixed small $c>0$. Repeated integration by parts gives the required bound. Otherwise divide by $t-s$. The same Hessian block remains nonsingular by taking $c$ and the patch small. Stationary phase in these $\kappa$ variables, integrating the remaining variables absolutely, gives the bound $C(1+\lambda|t-s|)^{-\kappa/2}$. All normalized phase derivatives used here are bounded by the mean value formula. Thus $D\lesssim\lambda^{-\sigma}$, and \eqref{ktb} gives exactly $\lambda^{-d/Q}$.

For an operator-valued amplitude expand it in an absolutely summable Fourier series on a larger product box with scalar cutoffs. Each coefficient acts once on the output, while the scalar modulations are isometries. Summing proves the assertion.

For necessity take $y=(v,w)$ with $\dim v=\kappa$ and the model $x'\cdot y+t|v|^2$. A fixed scalar input in $w$ of nonzero integral produces a factor bounded below for $|x'_w|\le c/\lambda$. Cancelling $\lambda^{-\dim(w)/Q}$ leaves the full-curvature estimate in $\kappa+1$ output variables. Apply Theorem~\ref{threeest}(i).
\end{proof}

\pstep{A wave estimate}
For a smooth annular cutoff $\psi$ and $n\ge2$, apply Theorem~\ref{KTsharp} to $e^{it|D|}\psi(D)$ on $\R^n$. The Fourier integral for the product kernel has decay $O((1+|t-s|)^{-(n-1)/2})$ by angular stationary phase when $|x|\asymp |t-s|$ and integration by parts off this region. Here $x$ denotes spatial separation. With $Q=2(n+1)/(n-1)$, dilation yields
\[
 \|e^{it|D|}\psi(D/R)f\|_{L^Q_{t,x}(L^a)}
       \lesssim R^{1/2}\|f\|_{L^2_x(L^a)},\qquad
                    \frac{2(n+1)}{n+2}\le a\le Q.
\]
This is a sufficient interval for this particular physical-data operator. The sharpness just proved concerns the universal families.

\pstep{Necessary geometry}
Write $\mathcal R(x)=(\E\|\sum_{j=1}^N\eps_j x_j\|^2)^{1/2}$ for independent signs. A necessary condition for the ordinary universal curved estimate is
\[
 \left(\sum_j\|x_j\|^Q\right)^{1/Q}\lesssim\mathcal R(x)
       \lesssim N^{1/B-1/2}\left(\sum_j\|x_j\|^2\right)^{1/2}.
\]
Indeed reduce to the full paraboloid in $\kappa+1$ variables as above. Randomize the translated-output test of Theorem~\ref{thm:cap-obstruction} with coefficients $x_j$. By the contraction principle the input second moment is bounded by $C\mathcal R(x)^2$. On each output ball conditioning on its own sign gives a lower bound by the corresponding vector norm. For $Q\ge2$, $\|h\|_{L^Q_x(L^2_\eps)}\le\|h\|_{L^2_\eps(L^Q_x)}$ gives the needed comparison.

In the disjoint-input test choose $\delta\asymp N^{-1/\kappa}$. On the common ball each multiplier has modulus at least $c\delta^{\kappa/2}$. Reverse contraction and the same moment comparison give $\delta^{\kappa/2-(\kappa+1)/Q}\mathcal R(x)\lesssim(\sum\|x_j\|^2)^{1/2}$ as claimed. The left inequality is cotype $Q$. The right is an equal-norm type bound and gives no automatic assertion of attained type $B$.

\subsection{The full Schatten range in dimensions two and three}\label{tracecurves}
For $d=2,3$ the full-curvature exponent $q$ is an even integer. The cyclic order inside a matrix trace allows us to reach the upper endpoint. In this subsection $h,q,b,\alpha$ have the values in Section~\ref{transfer}.

\begin{theorem}\label{mat}
Let $d=2$ or $3$ and $1<a<\infty$. Each of \textup{(i)} and \textup{(ii)} of Theorem~\ref{threeest} holds with $X=\Sh^a$ if and only if
\[
                     b\le a\le q .
\]
The constants are uniform in the matrix size. In \textup{(i)} smooth operator-valued amplitudes are allowed.
\end{theorem}
\begin{proof}
The diagonal matrices give necessity by Theorem~\ref{threeest}. Lemma~\ref{weighted} gives $a=b$ in both estimates. It suffices to prove $a=q$ and interpolate. We first take a scalar amplitude in \eqref{eq:curvedop}, writing the phase as $\phi$.
Write $q=2k$. The two cases $(h,k)=(1,3),(2,2)$ share the identity
\[
                   h(k-1)=2,\qquad hk=d+1.
\]
We use a small product patch throughout, with constants uniform in $\lambda$ and matrix size. Sum finitely many patches by the triangle inequality. For a cube $I$ in the $y$ variables write $T_I f=T_\lambda(\one_I f)$ and $m_I=\int_I\|f(y)\|_{S^{2k}}^2\dd y$.

\pstep{Products of consecutive factors}
Let $I_1,\ldots,I_k$ have side $\rho$ and centers in a ball of radius $C_0\rho$. Suppose two centers are at distance $\delta\ge C_1\rho$, with $C_1$ sufficiently large and fixed. Each $B_j$ can be $T_{I_j}f$ or its pointwise adjoint. We claim
\begin{equation}\label{block}
 \|B_1\cdots B_k\|_{L^2_x(S^2)}
          \lesssim\lambda^{-d/2}\prod_{j=1}^k m_{I_j}^{1/2}.
\end{equation}
Choose $C_1$ using only the phase bounds, then $C_0$ sufficiently large for the partition below. We track the dependence on the separation $\delta$.

Call the two separated variables $y,z$ with centers $y_0,z_0$, set $e=(z_0-y_0)/\delta$. Choose a unit vector $v$ with $|\mathrm{II}(e,v)|\ge c>0$ for the bilinear second fundamental form at the patch center. This is uniform by invertibility, even for indefinite curvature when $\mathrm{II}(e,e)$ may vanish. Write $z=z_\perp+sv$. Fix $z_\perp$ and all other integration variables except $Y=(y,s)$. Set $\Psi(x,Y)=\epsilon_1\phi(x,y)+\epsilon_2\phi(x,z_\perp+sv)$ with $\epsilon_i=\pm1$ and put
\[
 H=|\epsilon_1(y-\widetilde y)+\epsilon_2(s-\widetilde s)v|
                                 +\delta |s-\widetilde s|.
\]
For $Y,\widetilde Y$ in the same product of input slices, uniformly on the patch,
\begin{equation}\label{metric}
 |\nabla_x(\Psi(x,Y)-\Psi(x,\widetilde Y))|\gtrsim H,\qquad
 |\partial_x^\mu(\Psi(x,Y)-\Psi(x,\widetilde Y))|\lesssim_\mu H
                  \quad (|\mu|\ge1).
\end{equation}
Indeed let $M_y$ and $M_z$ be the averages of $\phi_{xy}''$ on the two connecting segments. The gradient is $M_y$ applied to the signed sum in $H$, plus $\epsilon_2(s-\widetilde s)(M_z-M_y)v$. The first matrix has uniformly bounded left inverse. The projection of $(M_z-M_y)v$ on its unit normal has magnitude at least $c'\delta$. Taylor expansion gives the principal term $\delta\,\mathrm{II}(e,v)$ up to the uniformly bounded change of coordinates in the parametrization.

More explicitly use the form $(e,v)\mapsto n\cdot \partial_y^2\phi_x[e,v]$ for the unit normal $n$. The errors are $O(\rho+\delta\,\mathrm{diam}(\mathrm{patch}))$, absorbed by choosing $C_1$ large and patch diameter small. The full difference has size $O(\delta)$. The same upper bound holds after fixed $x$ derivatives. This proves \eqref{metric}.

Integrating by parts in $x$ bounds the kernel of the adjoint composition by $C_M(1+\lambda H)^{-M}$. The fixed factors add phases independent of $Y$ which cancel in the composition. For $M>d$ the integral in either $Y$ variable is at most $C\lambda^{-d}\delta^{-1}$ by the triangular linear change in $H$. Schur's test yields the $L^2$ norm bound $C\lambda^{-d/2}\delta^{-1/2}$, valid with Hilbert coefficients $S^2$. No derivative of a sharply truncated input cube is taken.

The matrix product under the integral is in its original order. Its Hilbert--Schmidt norm is bounded by the product of the $S^{2k}$ norms by Schatten H\"older. In particular, for fixed values of the remaining variables the $L^2_Y(S^2)$ norm is bounded by the square roots of the two slice integrals of squared coefficient norms times the norms of the fixed factors. Apply the last operator estimate and then use Cauchy--Schwarz to integrate over the remaining $h-1+h(k-2)$ variables on sets of diameter $O(\rho)$. The factor in addition to $\lambda^{-d/2}$ is
\[
                 \delta^{-1/2}\rho^{(h(k-1)-1)/2}\lesssim 1 .
\]
This proves \eqref{block}.

\pstep{The trace and the sum over scales}
For bounded compactly supported matrix inputs expand
\[
      \|T_\lambda f\|_{L^{2k}(S^{2k})}^{2k}
              =\int\Tr\!\left(\big((T_\lambda f)^*T_\lambda f\big)^k\right)\dd x ,
\]
where the trace is applied to the $k$th power. In the resulting $2k$ integration variables partition a fixed enclosing cube dyadically, using the first level at which the diameter of the centers of the $2k$ input cubes is at least $K\rho$, for their common side $\rho$. Take $K$ a sufficiently large fixed constant. The parent condition bounds this diameter by $(2K+2\sqrt h)\rho$. The product boxes partition up to the null set on which all variables coincide. For each level a prescribed cube has only a bounded number of possible neighbors, with bounds allowed to depend on $K$.

The exchange of integrals and the countable partition are justified at fixed matrix size by absolute integrability of the expanded integrand. The $2k$ positions in the trace have a cyclic order. There are $k$ ways to cut them into complementary consecutive blocks of length $k$. Call a block separated if its center diameter is at least $C_1\rho$. If one cut has two separated blocks, apply cyclicity of trace, Hilbert--Schmidt Cauchy--Schwarz and \eqref{block} to bound this contribution by
\[
                  C\lambda^{-d}\prod_{j=1}^{2k}m_{I_j}^{1/2}.
\]
To sum, fix the two separated pairs, one in each block. With $M_f=\sum_I m_I$ at a level, the remaining $2k-4$ positions cost at most $M_f^{k-2}$. For the two separated pairs use $\sqrt{m_i m_j m_l m_n}\le (m_i m_j+m_l m_n)/2$. The number of completions of any specified pair at a level is bounded by the neighbor count. Finally,
\[
 \sum_{\rho}\ \sum_{\substack{I,J:\ \ell(I)=\ell(J)=\rho\\
          C_1\rho\le|\mathrm{ctr}(I)-\mathrm{ctr}(J)|\le(2K+2\sqrt h)\rho}}
                    m_I m_J \ \lesssim M_f^2 .
\]
Indeed for fixed distinct input points the admissible scales are comparable to their distance, so only a bounded number occur. This step removes a possible logarithmic loss.

If no cut works, choose one nonseparated block from each cut. Any two chosen blocks intersect, since disjoint ones would be the two halves of a single cut. Their union has at least $2k-1$ positions. To see this, if a position is missing, open the circle there. The $k$ distinct starts on a line span at least $k-1$ steps, and the intervals all have length $k$. The corresponding centers have diameter at most $2C_1\rho$, since the chosen blocks intersect pairwise. Because $K$ is large, exactly one position is outside this union and is separated from the cluster by at least $(K-2C_1)\rho$.

The alternating trace signs sum to zero. Subtract the common phase at one cluster point. The remaining $x$ gradient has size $\gtrsim K\rho$ by the locally bi-Lipschitz map $y\mapsto\phi_x(x,y)$, with errors $O_k(C_1\rho)$, and every higher $x$ derivative is $O_K(\rho)$. Integrating the scalar amplitudes first in $x$ gives a bound $C_M(1+\lambda\rho)^{-M}$. Trace H\"older and then Cauchy--Schwarz in each input variable give
\[
 C_M(1+\lambda\rho)^{-M}\rho^{hk}\prod_{j=1}^{2k}m_{I_j}^{1/2}
       \lesssim\lambda^{-d}\rho\prod_{j=1}^{2k}m_{I_j}^{1/2}
\]
for $M\ge d$, since $hk=d+1$. At each level the product sums to at most $C M_f^k$ by the arithmetic--geometric mean inequality on $m_{I_j}^k$ and the neighbor count. The extra $\rho$ is summable. Combining both cases proves the upper endpoint. Density removes the initial input restrictions.

\pstep{The physical data estimate}
Lemma~\ref{lem:amplitude} gives the assertion about operator-valued amplitudes. To obtain the spacetime estimate we use an exact change of variables.
For the paraboloid let $Ef(X,\tau)=\int e^{i(X\cdot y+\tau |y|^2)}f(y)\dd y$. Localize in $y$ to a fixed ball, take an output cutoff equal to one near zero, and rescale $(X,\tau)=\lambda x$. The factor $\lambda^{d/q}$ from the change of variables cancels $\lambda^{-d/q}$. Exhaustion by growing balls gives the global bound for that input support. Parabolic scaling and $hq/2=h+2$ remove the input support restriction. The physical free evolution has for $t\ne0$ the representation
\[
 e^{it\Delta}f(x)=(4\pi it)^{-h/2}e^{i|x|^2/(4t)}
                      Ef\big(-x/(2t),1/(4t)\big).
\]
The Jacobian of the argument map has modulus $2^{-h-2}|t|^{-h-2}$. Thus the two spacetime norms differ by a scalar factor independent of the coefficient space. This avoids a Fourier isometry for $S^a$-valued data. The equivalence holds initially on smooth finite matrices and extends by density.
Interpolating with the estimate at $b$ proves both assertions.
\end{proof}

\subsection{Sharp spectral projections on the round sphere}
Let $P_n$ be the orthogonal projection on spherical harmonics of degree $n$ on the unit sphere $\mathbb S^d$, with probability measure. Write $\alpha=h/(2(d+1))$. In dimensions two and three, Theorem~\ref{mat} gives the full Schatten range for these projections.

\begin{corollary}\label{sphere}
For $d=2,3$, uniformly in $n\ge1$ and matrix size,
\[
 \|P_n f\|_{L^q(\mathbb S^d;S^a)}
       \lesssim n^\alpha\|f\|_{L^2(\mathbb S^d;S^a)}
       \qquad\Longleftrightarrow\qquad b_d\le a\le q.
\]
This also gives the sharp unit spectral interval bound for $\sqrt{-\Delta_{\mathbb S^d}}$.
\end{corollary}

\begin{proof}
We prove the upper bound directly from Theorem~\ref{mat}. The necessary diagonal tests are in the proof of Theorem~\ref{threeest}. The frequencies $\sqrt{n(n+d-1)}$ have successive gaps greater than one, by differentiation, so a unit interval contains at most one frequency.

The zonal kernel $Z_n(r)$, $r=\operatorname{dist}(x,y)$, has modulus at most $C n^h$ by the addition formula and satisfies $Z_n(\pi-r)=(-1)^n Z_n(r)$. Reflection therefore reduces us to $r\le 2\pi/3$, using smooth cutoffs. For $r\lesssim n^{-1}$ a cover by balls of radius comparable to $n^{-1}$ with bounded overlap gives the bound
\[
            C n^{h-d/2-d/q}=C n^{\alpha-1/2}.
\]
Indeed use Cauchy--Schwarz on each enlarged input ball, then $\ell^2\subset\ell^q$ on the output balls.

On a smooth annulus $r\asymp\rho$, $n\rho\ge1$, the localized kernel is a sum of two terms
\begin{equation}\label{zonal}
 n^{h/2}\rho^{-h/2}e^{\pm i(n+h/2)r}A_\pm(r/\rho),
 \qquad \|\partial^j A_\pm\|_\infty\le C_j ,
\end{equation}
where the amplitudes may depend on $n,\rho$. For $d=3$ this follows from
$Z_n(r)=(n+1)\sin((n+1)r)/\sin r$. For $d=2$ the addition formula gives $(2n+1)$ times the Legendre polynomial at $\cos r$. By the Mehler--Dirichlet formula \cite{NIST} the polynomial equals
\[
 \frac{1}{\sqrt2\,\pi}\int_{-r}^r
              \frac{e^{i(n+1/2)t}}{\sqrt{\cos t-\cos r}}\dd t.
\]
After $t=ru$ the amplitude is $(1-u^2)^{-1/2}$ times a smooth function of $u,r$ with all derivatives bounded for $r\le2\pi/3$. Split smoothly between the two endpoints. Extracting the endpoint phase leaves integrals of $e^{\mp i(n+1/2)rv}v^{-1/2}$ against smooth cutoffs, where $v=1\mp u$. After $j$ scaled derivatives $(r\partial_r)^j$, each term with $\ell$ derivatives on the phase gains a factor $O((nrv)^\ell)$. The region $v\le(nr)^{-1}$ costs $O((nr)^{-1/2})$. On dyadic pieces $v\asymp l\ge(nr)^{-1}$ integrate by parts $M>j+1$ times to obtain $O(l^{1/2}(nrl)^{\ell-M})$. Summation proves \eqref{zonal}.

Cover each annulus by paired input and output balls of radius $\epsilon\rho$, using bounded overlap and a bounded number of partners per ball. In rescaled coordinates the phase is $\pm r/\rho$. The map from the input point to its output distance gradient runs over a unit cosphere, with rank $h$ since $r$ stays away from zero and the cut locus in the rescaled charts. Concretely the angular derivative in transverse directions has size $\rho/\sin r\asymp1$.

Choose one input coordinate along the radial direction at the patch center. For each fixed value of that coordinate the remaining $h$ variables parametrize an open part of the cosphere, an ellipsoid in coordinates. The rank, curvature and derivative bounds are uniform by the explicit spherical metric, or by smooth convergence to the Euclidean distance away from the diagonal as $\rho\to0$.

Apply Theorem~\ref{mat} at frequency $(n+h/2)\rho$ on each slice. Integrate the unit-scale radial coordinate by Minkowski and Cauchy--Schwarz. Restoring the measures, the bound for one pair is
\[
 C n^{h/2}\rho^{-h/2}\rho^{d/2+d/q}(n\rho)^{-d/q}
                   =C n^\alpha\rho^{1/2}.
\]
Bounded overlap and $\ell^2\subset\ell^q$ give the same bound at that scale. The positive power $1/2$ makes the dyadic sum in $\rho$ finite uniformly in $n$.
\end{proof}

The corollary uses the explicit zonal kernel. The same conclusion for sharp unit intervals on an arbitrary closed manifold does not follow from this argument.

\section{Helmholtz waves}\label{sec:helm}
The two directions of Theorem~\ref{thm:helm} use different tests. Spherical harmonics recover an operator density from Gaussian growth. Shrinking caps detect the geometry forced by ordinary mean-square growth. Comparing the two norms then separates type from cotype.

Throughout, $d\ge2$, $\sigma$ is surface measure on $\mathbb S^{d-1}$, and $c_d=2(2\pi)^{d-1}$. A \emph{solution} is a smooth $u:\R^d\to X$ with $\Delta u+u=0$. For $g\in L^2(\sigma;X)$ the Herglotz wave $\mathcal Eg(x)=\int e^{ix\cdot\omega}g(\omega)\dd\sigma(\omega)$ is a solution, since $\Delta_xe^{ix\cdot\omega}=-e^{ix\cdot\omega}$ for $|\omega|=1$. We write
\[
 A_R(u)=\left(\frac1R\int_{B_R}\norm{u(x)}^2\dd x\right)^{1/2},\qquad A(u)=\sup_{R\ge1}A_R(u).
\]

\subsection{Gaussian norms on balls and \texorpdfstring{$\gamma$}{gamma}-summing densities}
For a smooth $u$ and $R>0$ let $I_{u,R}:L^2(B_R)\to X$, $I_{u,R}h=\int_{B_R}h(x)u(x)\dd x$. This operator is $\gamma$-radonifying. Indeed, extend $u|_{B_R}$ smoothly to a periodic function on a cube containing $B_R$. Its Fourier coefficients $c_k\in X$ are rapidly decreasing, so $I_{u,R}$ is given by the absolutely convergent series of rank-one operators $h\mapsto c_k\int_{B_R}e^{ik\cdot x}h(x)\dd x$, and $\norm{I_{u,R}}_\ga\le\sum_k\norm{c_k}\norm{e^{ik\cdot x}}_{L^2(B_R)}<\infty$ by \eqref{eq:ideal}. We put
\[
 \mathcal G_{B_R}(u)=\norm{I_{u,R}}_{\ga(L^2(B_R),X)}.
\]
For a finite tensor this is the Gaussian norm of Definition~\ref{def:gamma}. Similarly, a density $g$ defines $J_g:L^2(\sigma)\to X$, $J_gh=\int hg\dd\sigma$, and we write $\mathcal G_\sigma(g)=\norm{J_g}_\ga$.

A bounded operator $T:H\to X$ is \emph{$\gamma$-summing}, $T\in\ga_\infty(H,X)$, if
\[
 \norm T_{\ga_\infty}=\sup\left(\E\norm{\sum_kg_kTh_k}^2\right)^{1/2}<\infty,
\]
the supremum over all finite orthonormal families $(h_k)$ in $H$ \cite{vN}. Every $\gamma$-radonifying operator is $\gamma$-summing, with the same norm. For $T\in\ga_\infty(L^2(\sigma),X)$ put $\mathcal ET(x)=T(e_x)$, where $e_x(\omega)=e^{ix\cdot\omega}$. The map $x\mapsto e_x\in L^2(\sigma)$ is smooth with $\Delta_xe_x=-e_x$, so $\mathcal ET$ is a solution, and $\mathcal EJ_g=\mathcal Eg$.

\subsection{Far-field asymptotics}
The first lemma is the classical far-field expansion of a Herglotz wave, written for vector-valued densities. It identifies the limit of the mean square in terms of the density.

\begin{lemma}\label{lem:farfield}
Let $g$ be a smooth finite tensor on $\mathbb S^{d-1}$ and $\alpha=(d-1)/2$. Uniformly in $\theta\in\mathbb S^{d-1}$ and $r\ge1$,
\begin{equation}\label{eq:farfield}
 r^\alpha\mathcal Eg(r\theta)=(2\pi)^\alpha\Big(e^{i(r-\pi\alpha/2)}g(\theta)+e^{-i(r-\pi\alpha/2)}g(-\theta)\Big)+O_g(r^{-1}).
\end{equation}
Consequently
\begin{equation}\label{eq:meanlimit}
 \lim_{R\to\infty}A_R(\mathcal Eg)^2=\frac{c_d}2\int_{\mathbb S^{d-1}}\frac1{2\pi}\int_0^{2\pi}\norm{g(\theta)+e^{is}g(-\theta)}^2\dd s\dd\sigma(\theta).
\end{equation}
\end{lemma}
\begin{proof}
\pstep{The expansion} Apply stationary phase on the sphere to each scalar component of $g$ \cite[Chapter~VIII]{Stein}. The phase $\omega\mapsto r\theta\cdot\omega$ has two critical points, $\omega=\theta$, a nondegenerate maximum, and $\omega=-\theta$, a nondegenerate minimum. In both cases the Hessian on the tangent space is $\mp r$ times the identity. The leading terms are $(2\pi/r)^\alpha e^{\pm ir}e^{\mp i\pi\alpha/2}g(\pm\theta)$, and the remainder is $O(r^{-\alpha-1})$, uniformly in $\theta$, with a constant depending on finitely many derivatives of $g$. This is \eqref{eq:farfield}.

\pstep{The mean} In polar coordinates $\dd x=r^{d-1}\dd r\dd\sigma(\theta)$, so
\[
 A_R(\mathcal Eg)^2=\frac1R\int_0^R\int_{\mathbb S^{d-1}}\norm{r^\alpha\mathcal Eg(r\theta)}^2\dd\sigma(\theta)\dd r.
\]
Write $r^\alpha\mathcal Eg(r\theta)=m(r,\theta)+e(r,\theta)$, with $m$ the main term in \eqref{eq:farfield}. Then $m$ is bounded, $\norm e\le C/r$ for $r\ge1$, and $\mathcal Eg$ is bounded on $B_1$. Hence $\norm{m+e}^2-\norm m^2=O(1/r)$, and the error in the mean is $O((1+\log R)/R)$. For the main term,
\[
 \norm{m(r,\theta)}^2=(2\pi)^{d-1}F_\theta(\pi\alpha-2r),\qquad F_\theta(s)=\norm{g(\theta)+e^{is}g(-\theta)}^2.
\]
The functions $F_\theta$ are continuous and $2\pi$-periodic, and equicontinuous in $\theta$. Their averages over $r\in[0,R]$ therefore converge to their means over a period, uniformly in $\theta$. Since $(2\pi)^{d-1}=c_d/2$, this proves \eqref{eq:meanlimit}.
\end{proof}

For a Hilbert space the right side of \eqref{eq:meanlimit} equals $c_d\norm g_2^2$, because the cross term has mean zero. This is the classical identity of Agmon and H\"ormander \cite{AH}.

\subsection{The Gaussian representation}
We prove part (iii) of Theorem~\ref{thm:helm} first, since the Bochner criterion in parts (i) and (ii) uses it. Let $(Y_j)_{j\ge1}$ be a real orthonormal basis of $L^2(\sigma)$ consisting of spherical harmonics, with $Y_j$ of degree $l_j$. Put $\nu=d/2-1$ and
\[
 b_l(r)=(2\pi)^{d/2}i^lr^{-\nu}J_{\nu+l}(r),\qquad
 \lambda_l(R)=\frac{(2\pi)^d}{R}\int_0^RrJ_{\nu+l}(r)^2\dd r .
\]
By the Funk--Hecke formula \cite[Chapter~IV]{SW}, $\mathcal EY_j(r\theta)=b_{l_j}(r)Y_j(\theta)$, and $\lambda_l(R)=A_R(\mathcal EY_j)^2$ for every $j$ with $l_j=l$. For the sharp scalar constant at each radius and the changes in the maximizing harmonic degree, see Negro and Oliveira e Silva \cite{NO}. Here we only need the following two properties of the Bessel energies.

\begin{lemma}\label{lem:bessel}
For each $l$, $\lambda_l(R)\to c_d$ as $R\to\infty$. Moreover
\[
 \lambda_l(R)-\lambda_{l+2}(R)=\frac{2(2\pi)^d(\nu+l+1)}{R}J_{\nu+l+1}(R)^2\ge0 .
\]
Hence $\Lambda(R)=\sup_l\lambda_l(R)=\max\{\lambda_0(R),\lambda_1(R)\}$, $\Lambda(R)\to c_d$, and $\sup_{R\ge1}\Lambda(R)<\infty$.
\end{lemma}
\begin{proof}
The asymptotic formula $J_a(r)^2=\frac2{\pi r}\cos^2(r-a\pi/2-\pi/4)+O(r^{-2})$ \cite[Section~7.21]{Watson} gives $\int_0^RrJ_a^2\dd r=R/\pi+O(1+\log R)$, and $(2\pi)^d/\pi=c_d$. For the difference, the identities $J_a'=-J_{a+1}+(a/r)J_a$ and $J_{a+1}'=J_a-((a+1)/r)J_{a+1}$ give $(rJ_aJ_{a+1})'=r(J_a^2-J_{a+1}^2)$. For $a\ge0$ the boundary term at zero vanishes. Hence
\[
 \int_0^Rr\big(J_a^2-J_{a+2}^2\big)\dd r=R\,J_{a+1}(R)\big(J_a(R)+J_{a+2}(R)\big)=2(a+1)J_{a+1}(R)^2,
\]
by the recurrence $J_a+J_{a+2}=(2(a+1)/r)J_{a+1}$. Take $a=\nu+l$. The remaining assertions follow, since $\lambda_0$ and $\lambda_1$ are continuous and converge.
\end{proof}

The following theorem is part (iii) of Theorem~\ref{thm:helm}. It holds for every Banach space.

\begin{theorem}\label{thm:herg}
Let $u$ be a solution. Then $\sup_{R\ge1}R^{-1/2}\mathcal G_{B_R}(u)<\infty$ if and only if $u=\mathcal ET$ for some $T\in\ga_\infty(L^2(\sigma),X)$. The operator $T$ is unique, and
\[
 \lim_{R\to\infty}R^{-1}\mathcal G_{B_R}(u)^2=c_d\norm T_{\ga_\infty}^2 .
\]
Moreover, every such $T$ is $\gamma$-radonifying if and only if $X$ contains no isomorphic copy of $c_0$.
\end{theorem}
\begin{proof}
\pstep{Step 1. Angular coefficients} For a solution $u$ put $u_j(r)=\int u(r\theta)Y_j(\theta)\dd\sigma(\theta)$. Since $\Delta=\partial_r^2+\frac{d-1}r\partial_r+r^{-2}\Delta_{\mathbb S}$ and $\Delta_{\mathbb S}Y_j=-l_j(l_j+d-2)Y_j$, each $u_j$ solves
\[
 w''+\frac{d-1}rw'+\Big(1-\frac{l(l+d-2)}{r^2}\Big)w=0,\qquad l=l_j,
\]
on $(0,\infty)$. For every $x^*\in X^*$, the scalar function $x^*(u_j)$ solves this equation and is bounded near zero. The solutions bounded near zero are the multiples of $r^{-\nu}J_{\nu+l}(r)$, since $r^{-\nu}$ times a Bessel function of the second kind is unbounded there. Choose $r_0$ with $b_{l_j}(r_0)\ne0$ and put $x_j=u_j(r_0)/b_{l_j}(r_0)$. Then $x^*(u_j(r))=b_{l_j}(r)x^*(x_j)$ for every $x^*$, so $u_j(r)=b_{l_j}(r)x_j$ for all $r$. Since $u(r\,\cdot)$ is smooth on the sphere, its coefficients decay faster than any power of $1+l_j$, uniformly for $r\le R$. Hence $u(r\theta)=\sum_jb_{l_j}(r)Y_j(\theta)x_j$, uniformly on $B_R$.

\pstep{Step 2. The Gaussian norm on a ball} The functions $w_j(x)=b_{l_j}(|x|)Y_j(x/|x|)$ are pairwise orthogonal in $L^2(B_R)$, with $\norm{w_j}^2=R\lambda_{l_j}(R)>0$. By Step~1, $I_{u,R}$ maps $\overline{w_j}/\norm{w_j}$ to $\sqrt{R\lambda_{l_j}(R)}\,x_j$ and vanishes on the orthogonal complement of these functions. Hence
\begin{equation}\label{eq:ballnorm}
 R^{-1/2}\mathcal G_{B_R}(u)=\sup_N\gN{\big(\sqrt{\lambda_{l_j}(R)}\,x_j\big)_{j\le N}},
\end{equation}
where $\gN{(y_j)}=(\E\norm{\sum_jg_jy_j}^2)^{1/2}$.

\pstep{Step 3. The limit} Put $M=\sup_N\gN{(x_j)_{j\le N}}\in[0,\infty]$. By \eqref{eq:ballnorm}, the contraction principle and Lemma~\ref{lem:bessel}, $R^{-1}\mathcal G_{B_R}(u)^2\le\Lambda(R)M^2$. For each fixed $N$, \eqref{eq:ballnorm} and $\lambda_l(R)\to c_d$ give $\liminf_RR^{-1}\mathcal G_{B_R}(u)^2\ge c_d\gN{(x_j)_{j\le N}}^2$. Hence $R^{-1}\mathcal G_{B_R}(u)^2\to c_dM^2$, also when $M=\infty$, and $\sup_{R\ge1}R^{-1/2}\mathcal G_{B_R}(u)<\infty$ if and only if $M<\infty$.

\pstep{Step 4. The density} Let $M<\infty$. For scalars $c_j$ and $x^*\in X^*$,
\[
 \Big|x^*\Big(\sum_jc_jx_j\Big)\Big|\le|c|\Big(\sum_j|x^*(x_j)|^2\Big)^{1/2}=|c|\Big(\E\Big|x^*\Big(\sum_jg_jx_j\Big)\Big|^2\Big)^{1/2}\le|c|\norm{x^*}M .
\]
So $TY_j=x_j$ extends to a bounded operator $T:L^2(\sigma)\to X$. Let $(h_k)$ be a finite orthonormal family and $P_N$ the orthogonal projection onto the span of $Y_1,\dots,Y_N$. The Gram matrix of $(P_Nh_k)$ is dominated by the identity, so the covariance argument after Definition~\ref{def:gamma} gives $\gN{(TP_Nh_k)}\le\gN{(x_j)_{j\le N}}\le M$. Letting $N\to\infty$ gives $\gN{(Th_k)}\le M$, and testing on the finite families $(Y_1,\ldots,Y_N)$ gives the reverse inequality. Thus $\norm T_{\ga_\infty}=M$.

The Funk--Hecke formula gives $e_{r\theta}=\sum_j b_{l_j}(r)Y_j(\theta)Y_j$ in $L^2(\sigma)$. Applying $T$ yields
\[
      \mathcal ET(r\theta)=\sum_j b_{l_j}(r)Y_j(\theta)x_j=u(r\theta).
\]
Conversely, if $u=\mathcal ET$, then $x_j=TY_j$ and $M\le\norm T_{\ga_\infty}<\infty$. The same identity shows that $T$ is determined by $u$.

\pstep{Step 5. The role of $c_0$} If $X$ contains no copy of $c_0$, every $\gamma$-summing operator into $X$ is $\gamma$-radonifying by the theorem of Hoffmann-J{\o}rgensen and Kwapie\'n \cite[Theorem~4.3]{vN}. Conversely, let $J:c_0\to X$ be an isomorphic embedding and put $TY_j=Je_j/\sqrt{\log(j+1)}$. Since $|g_j|^2$ has the standard exponential law, $\mathbb P(|g_j|^2>s\log(j+1))=(j+1)^{-s}$, and a union bound gives $\E\sup_j|g_j|^2/\log(j+1)<\infty$. Hence $T\in\ga_\infty$.

If $T$ were $\gamma$-radonifying, the series $\sum_jg_jTY_j$ would converge almost surely \cite{vN}, so $|g_j|^2/\log(j+1)\to0$ almost surely. But the events $\{|g_j|^2>\log(j+1)\}$ are independent with probabilities $1/(j+1)$, whose sum diverges. By the Borel--Cantelli lemma infinitely many of them occur, a contradiction. The solution $\mathcal ET$ therefore has finite Gaussian energy growth, but its density is not $\gamma$-radonifying.
\end{proof}

For a scalar or Hilbert-valued solution the Gaussian norm on a ball is the $L^2$ norm, and $\gamma$-summing operators into a Hilbert space are the Hilbert--Schmidt operators. Theorem~\ref{thm:herg} then contains the classical characterization (H5) and the uniform bound $A(\mathcal Eg)^2\le\sup_{R\ge1}\Lambda(R)\norm g_2^2$ \cite{HW,AH}.

\subsection{The Bochner criterion}
The next theorem gives parts (i) and (ii) of Theorem~\ref{thm:helm}. Already the forward estimate on all densities forces Hilbertian geometry.

\begin{theorem}\label{thm:boch}
Let $d\ge2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $A(\mathcal Eg)<\infty$ for every $g\in L^2(\sigma;X)$, then $X$ is Hilbertian.
\item If $X$ is Hilbertian, a solution $u$ satisfies $A(u)<\infty$ if and only if $u=\mathcal Eg$ for some $g\in L^2(\sigma;X)$.
\item The identity $\lim_{R\to\infty}A_R(\mathcal Eg)^2=c_d\norm g_{L^2(\sigma;X)}^2$ holds for every smooth finite tensor $g$ if and only if the norm of $X$ is given by an inner product.
\end{enumerate}
\end{theorem}
\begin{proof}
\pstep{Uniform boundedness in part (a)} For each $R\ge1$ the map $g\mapsto R^{-1/2}\one_{B_R}\mathcal Eg$ is bounded from $L^2(\sigma;X)$ to $L^2(B_R;X)$, since $\norm{\mathcal Eg(x)}\le\sigma(\mathbb S^{d-1})^{1/2}\norm g_2$. By hypothesis these maps are pointwise bounded in $R$. The uniform boundedness principle gives a constant $C$ with $A(\mathcal Eg)\le C\norm g_2$.

\pstep{The shrinking cap in part (a)} Put $k=d-1$ and parametrize the northern cap by $\omega=(y,h(y))$, $h(y)=\sqrt{1-|y|^2}$, so that $\dd\sigma=\dd y/h(y)$. Let $f$ be a smooth finite tensor on $\R^k$ supported in the unit ball, let $0<\delta\le1/2$, and put $g_\delta(y,h(y))=\delta^{-k/2}h(y)f(y/\delta)$, extended by zero. Then $\norm{g_\delta}_2\le\norm f_{L^2(\R^k;X)}$ and, substituting $y=\delta v$,
\[
 \delta^{-k/2}e^{-it/\delta}\mathcal Eg_\delta(z/\delta,t/\delta)=\int_{\R^k}e^{iz\cdot v+it(h(\delta v)-1)/\delta}f(v)\dd v .
\]
Since $|h(\delta v)-1|\le\delta^2|v|^2$, the right side tends to $F(z)=\int e^{iz\cdot v}f(v)\dd v$ uniformly for $|z|,|t|\le L$. Take $R=2L/\delta$. The points $(z/\delta,t/\delta)$ with $|z|,|t|<L$ lie in $B_R$, so a change of variables gives
\[
 C^2\norm f_2^2\ge A_R(\mathcal Eg_\delta)^2\ge\frac{\delta^{k-d}}{R}\int_{|z|<L}\int_{|t|<L}\norm{\delta^{-k/2}e^{-it/\delta}\mathcal Eg_\delta(z/\delta,t/\delta)}^2\dd t\dd z .
\]
The factor $\delta^{k-d}/R=1/(2L)$ cancels the length of the $t$-interval. Letting $\delta\to0$ gives $\int_{|z|<L}\norm{F(z)}^2\dd z\le C^2\norm f_2^2$, and letting $L\to\infty$ shows that the Fourier transform is bounded on such $f$. Dilations extend this to all compactly supported smooth finite tensors, so the Fourier transform is bounded on $L^2(\R^k;X)$. Kwapie\'n's theorem \cite{Kwapien} shows that $X$ is Hilbertian.

\pstep{(b)} Both the finiteness of $A$ and the range of $\mathcal E$ are preserved by an isomorphism of $X$ onto a Hilbert space $H$, so we may assume $X=H$. Then $\mathcal G_{B_R}(u)=\norm u_{L^2(B_R;H)}$ and $\ga_\infty(L^2(\sigma),H)=\ga(L^2(\sigma),H)$ is the Hilbert--Schmidt class, which is identified with $L^2(\sigma;H)$ via $g\mapsto J_g$. Theorem~\ref{thm:herg} gives the claim.

\pstep{(c)} If the norm comes from an inner product, the cross term in \eqref{eq:meanlimit} has mean zero. Conversely, let $\varphi$ be a real smooth bump of $L^2$ norm one supported in a cap $K$ with $K\cap(-K)=\emptyset$, and for $x,y\in X$ let $g(\theta)=\varphi(\theta)x+\varphi(-\theta)y$. Then $\norm g_2^2=\norm x^2+\norm y^2$, and \eqref{eq:meanlimit} equals $c_d$ times the mean of $\norm{x+e^{is}y}^2$ over $s$. The identity therefore gives
\[
 \frac1{2\pi}\int_0^{2\pi}\norm{x+e^{is}y}^2\dd s=\norm x^2+\norm y^2\qquad(x,y\in X).
\]
Fix $x,y$ and put $\Phi(z)=\norm{x+zy}^2-|z|^2\norm y^2$ for $z\in\C$. Applying the identity to the pair $x+zy$, $\rho y$ shows that the mean of $\Phi$ over every circle $|w-z|=\rho$ equals $\Phi(z)$. So $\Phi$ is a continuous function with the mean value property, hence harmonic. Moreover $|\Phi(z)|\le\norm x(\norm x+2|z|\norm y)$, by the triangle inequality applied to both factors of $\norm{x+zy}^2-|z|^2\norm y^2$. A harmonic function of linear growth is affine, so $\Phi(1)+\Phi(-1)=2\Phi(0)$. This is the parallelogram law $\norm{x+y}^2+\norm{x-y}^2=2\norm x^2+2\norm y^2$, and the theorem of Jordan and von Neumann \cite{JvN} gives an inner product.
\end{proof}

The distinction in (c) between an equivalent norm and the given norm is already visible in two dimensions. The next remark gives the example.

\begin{remark}\label{rem:l4}
Let $X=\ell^4_2$ with unit vectors $e_1,e_2$, and let $g(\theta)=\varphi(\theta)e_1+\varphi(-\theta)e_2$ as in the proof of (c). Then $\norm{e_1+e^{is}e_2}^2=\sqrt2$ for every $s$, so $\lim_RA_R(\mathcal Eg)^2=\sqrt2\,c_d$, while $c_d\norm g_2^2=2c_d$. The ratio of these energies is $1/\sqrt2$.
\end{remark}

The next observation connects the representation theorem with the Hermite criterion for spherical Fourier restriction.

\begin{remark}\label{rem:restriction-link}
Let $d\ge2$, $1<p\le 2(d+1)/(d+3)$ and $p'=p/(p-1)$. Let $G$ be a standard Gaussian vector in $\R^d$ and let $h_\alpha$ be the product of the normalized probabilists' Hermite polynomials. The condition $(\mathrm H_{d,p})$ of \cite[Section~2.1]{I} asks that for every $n\ge1$ and every simple $F:\R^d\to X$,
\[
 \left(\E_g\left\|\sum_{|\alpha|=n}g_\alpha\,
        \E_G\big[h_\alpha(G/\sqrt{p'})F(G)\big]\right\|_X^2\right)^{1/2}
 \lesssim n^{(d-2)/4-d/(2p')}\|F(G)\|_{L^p(X)} .
\]
Here the $g_\alpha$ are independent standard circular complex Gaussians, independent of $G$. The constant is uniform in $n$ and $F$. At $d=3$, $p=4/3$ the test uses $G/2$ and the power $n^{-1/8}$.

Write $g=\widehat f|_{\mathbb S^{d-1}}$ and $u_f=\mathcal Eg$ for a Schwartz finite tensor $f$. Since $J_g$ has finite rank, $\|J_g\|_{\ga_\infty}=\mathcal G_\sigma(g)$. Theorem~\ref{thm:herg} gives the exact identity
\[
 \lim_{R\to\infty}R^{-1/2}\mathcal G_{B_R}(u_f)
         =\sqrt{c_d}\,\mathcal G_\sigma(\widehat f|_{\mathbb S^{d-1}}).
\]
Thus bounding the left side by $C\|f\|_{L^p(\R^d;X)}$ is equivalent to the Gaussian Stein--Tomas estimate. By \cite[Theorem~1.1]{I} this holds exactly when $X$ satisfies $(\mathrm H_{d,p})$. The probability surface measure and the unnormalized Fourier transform in \cite{I} change the restriction constant only by a dimensional factor. The identity above uses our conventions throughout. Compactly supported smooth tensors suffice, since smooth truncations of a Schwartz tensor converge in the Schwartz topology.

For example, $X=\ell^{4/3}$ satisfies this estimate for $d=3$ and $p=4/3$ although the Bochner criterion of Theorem~\ref{thm:boch}(a) fails. Apply scalar Stein--Tomas \cite{Stein} to each coordinate, take the $\ell^{4/3}$ norm and use Lemma~\ref{lem:square}. The estimate concerns the particular waves $u_f$ generated by restriction. The Gaussian representation in Theorem~\ref{thm:herg} applies to all solutions of finite Gaussian growth.
\end{remark}

\subsection{Type and cotype}
Recall that $X$ has \emph{type $2$} if $\gN{(x_j)}\lesssim(\sum_j\norm{x_j}^2)^{1/2}$ and \emph{cotype $2$} if the reverse inequality holds, for all finite families. The last result of this section shows that each of the two inequalities between the Gaussian and the ordinary energy of a Herglotz wave is one of these properties.

\begin{proposition}\label{prop:typecotype}
For smooth finite tensors $g$ on $\mathbb S^{d-1}$, with a constant independent of $g$,
\begin{align*}
 A(\mathcal Eg)\lesssim\mathcal G_\sigma(g)&\quad\Longleftrightarrow\quad X\text{ has cotype }2,\\
 \mathcal G_\sigma(g)\lesssim A(\mathcal Eg)&\quad\Longleftrightarrow\quad X\text{ has type }2.
\end{align*}
\end{proposition}
\begin{proof}
\pstep{Sufficiency} Let $v$ be smooth in a neighborhood of $\overline{B_R}$, and let $P_n$ be the orthogonal projection of $L^2(B_R)$ onto functions constant on the cells of a grid of mesh $2^{-n}$. Then $v_n=P_nv$ is a simple function, and writing it with normalized indicators of the cells gives $\mathcal G_{B_R}(v_n)=\gN{(|Q|^{1/2}y_Q)_Q}$ and $\norm{v_n}_{L^2(X)}=(\sum_Q|Q|\norm{y_Q}^2)^{1/2}$, where $y_Q$ is the value on the cell $Q$. If $X$ has cotype $2$, then $\norm{v_n}_{L^2(X)}\lesssim\mathcal G_{B_R}(v_n)\le\mathcal G_{B_R}(v)$ by \eqref{eq:ideal}, and $v_n\to v$ uniformly, so $\norm v_{L^2(B_R;X)}\lesssim\mathcal G_{B_R}(v)$. If $X$ has type $2$, then $\mathcal G_{B_R}(v_n)\lesssim\norm{v_n}_{L^2(X)}\le\norm v_{L^2(X)}$. Since $I_{v_n,R}=I_{v,R}P_n\to I_{v,R}$ strongly, $\gN{(I_{v,R}h_k)}\le\liminf_n\mathcal G_{B_R}(v_n)$ for every finite orthonormal family, and so $\mathcal G_{B_R}(v)\lesssim\norm v_{L^2(B_R;X)}$.

Now apply these comparisons to $v=\mathcal Eg$. With cotype $2$, Theorem~\ref{thm:herg} and $\norm{J_g}_{\ga_\infty}=\mathcal G_\sigma(g)$ give $A_R(\mathcal Eg)^2\lesssim\Lambda(R)\mathcal G_\sigma(g)^2$. With type $2$, the limit in Theorem~\ref{thm:herg} gives $c_d\mathcal G_\sigma(g)^2\lesssim\limsup_RA_R(\mathcal Eg)^2\le A(\mathcal Eg)^2$.

\pstep{Necessity of cotype $2$} Let $K$ be a closed cap with $K\cap(-K)=\emptyset$, let $h_1,\dots,h_N$ be smooth bumps in $K$ with disjoint supports and $\norm{h_j}_2=1$, and put $g=\sum_jh_jx_j$. Then $\mathcal G_\sigma(g)=\gN{(x_j)}$. On $K$ we have $g(-\theta)=0$, and on $-K$ we have $g(\theta)=0$, so \eqref{eq:meanlimit} gives $\lim_RA_R(\mathcal Eg)^2=c_d\sum_j\norm{x_j}^2$. The first bound therefore gives cotype $2$.

\pstep{Necessity of type $2$} The supremum in $A$ includes small radii, which must be removed. Choose a unit vector $v$ with $\pm v\notin K$ and put $g_L(\omega)=e^{-iLv\cdot\omega}g(\omega)$. Multiplication by a unimodular function preserves the Gaussian norm, so $\mathcal G_\sigma(g_L)=\mathcal G_\sigma(g)$, and $\mathcal Eg_L(x)=\mathcal Eg(x-Lv)$.

Fix $\eta>0$ so small that for $|x|\le\eta L$ the directions $\pm(x-Lv)/|x-Lv|$ stay at a positive distance from $K$. For such $x$ the phase $\omega\mapsto(x-Lv)\cdot\omega$ has no critical point near the support of $g$, and nonstationary phase gives $\mathcal Eg(x-Lv)=O_{g,N}(L^{-N})$. Hence $A_R(\mathcal Eg_L)\to0$ uniformly for $1\le R\le\eta L$.

For $R\ge\eta L$, the inclusion $B_R-Lv\subset B_{R+L}$ gives $A_R(\mathcal Eg_L)^2\le(1+\eta^{-1})A_{R+L}(\mathcal Eg)^2$. As $L\to\infty$, Lemma~\ref{lem:farfield} gives $\limsup_LA(\mathcal Eg_L)^2\le(1+\eta^{-1})c_d\sum_j\norm{x_j}^2$. The second bound applied to $g_L$ now gives $\gN{(x_j)}^2\lesssim(1+\eta^{-1})c_d\sum_j\norm{x_j}^2$, which is type $2$.
\end{proof}

\section{Sectoriality, oscillatory generation, and maximal regularity}\label{sec:sectorial}
\sectionmark{Sectoriality and oscillatory generation}
There are three questions about a closed operator $A$. Does it generate the required group or cosine family? In which spaces does the variation-of-constants formula give a mild solution? When does the forcing control $Au$ in the same time norm? We address them in this order.

\subsection{The distinction between the calculi}

For $0<\theta<\pi$, write $\Sigma_\theta=\{z\ne0:|\arg z|<\theta\}$. A densely defined closed operator $A$ is sectorial of angle $\omega$ if its spectrum lies in $\overline{\Sigma_\omega}$ (with the positive half-axis used at angle zero), and for each $\theta>\omega$,
\[
 \sup_{z\notin\overline{\Sigma_\theta},\ z\ne0}\norm{z(z-A)^{-1}}<\infty.
\]
Sectoriality of angle less than $\pi/2$ gives an analytic heat semigroup $e^{-tA}$ under the standard dense-domain assumptions. Bounded $H^\infty$ calculus, bounded imaginary powers, Schr\"odinger group generation, and wave cosine generation are different properties. In particular, $A^{it}=e^{it\log A}$ for a suitable invertible sectorial operator does not mean $e^{itA}$.

A $C_0$-group is a strongly continuous representation $U(t)$ of $(\R,+)$ by bounded invertible operators. Its norm is bounded on compact time intervals by the uniform boundedness principle. A cosine family $C(t)$ is strongly continuous, $C(0)=I$, and satisfies $C(t+s)+C(t-s)=2C(t)C(s)$. If $iB$ generates a $C_0$-group and $A=B^2$, then $C(t)=(e^{itB}+e^{-itB})/2$ has generator $-A$. The converse is not automatic. By Haase \cite{HaaseCos}, if $-A$ generates a bounded cosine family on a UMD space, then $iA^{1/2}$ generates a bounded $C_0$-group.

\subsection{Generation and regularization}
The abstract Cauchy problems \eqref{eq:schr} and \eqref{eq:wave} have a long history. Lions introduced distribution semigroups in 1960. Da Prato studied regularizable semigroups in 1966. Sova \cite{Sova} in 1966 and Da Prato and Giusti \cite{DPGi} in 1967 gave the cosine generation criterion independently. Fattorini's 1969 work on the square-root reduction for $L^p$ used the Hilbert transform \cite{FattII}. See the historical notes in \cite[pp.~231--232 and 238]{ArendtLaplace}, Fattorini's monographs \cite{Fatt} and the treatment of regularized partial differential equations in \cite{HHN}.

The distinction between two regularizations matters here. Time integration changes the order of the integrated family. Spatial smoothing acts on the data by $(I+A)^{-s}$. For the scalar Schr\"odinger obstruction, the cosine resolvent criterion, the square-root reduction and scalar integrated orders, see \cite[Theorems 3.9.4, 3.15.3, 3.16.7, 8.3.9 and 8.3.12]{ArendtLaplace}. The type and cotype calculus in \cite{RozendaalGroup} starts with a group. Section~\ref{euler} tests existence and optimal bounds after spatial smoothing.

For comparison, the operator sum theorems of Da Prato and Grisvard \cite{DPG} and Dore and Venni \cite{DV}, and the multiplier criterion of Weis \cite{Weis}, give routes to time regularity under their respective hypotheses. In the undamped equations a forcing can follow a homogeneous orbit exactly. This yields a direct obstruction to the corresponding same-space estimates.

The next example separates the bounded holomorphic calculus from oscillatory generation even in a Hilbert space.

\begin{proposition}\label{prop:jordan}
There exists a densely defined invertible operator $A$ on a Hilbert space with positive real spectrum, sectorial angle zero, and bounded $H^\infty(\Sigma_\theta)$ calculus for every $\theta>0$, for which the formal spectral-block operators $e^{itA}$ and $e^{itA^{1/2}}$ are unbounded for every $t\ne0$. Moreover, the formal cosine $\cos(tA^{1/2})$ is unbounded at some nonzero times.
\end{proposition}
\begin{proof}
\pstep{Step 1. The operator and its resolvent} Take $E=\ell^2(\N;\C^2)$ with the standard Hilbert norm and let
\[
 J=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad A_n=n^2(I+J),\qquad
 A=\bigoplus_{n\ge1}A_n,
\]
on the domain $D(A)=\{x:\sum_n n^4\norm{x_n}_{\C^2}^2<\infty\}$. Because $I+J$ and its inverse $I-J$ are bounded, this is the natural maximal domain, and $A$ is closed and densely defined. For $z\ne n^2$,
\[
 (z-A_n)^{-1}=(z-n^2)^{-1}I+n^2(z-n^2)^{-2}J.
\]
For each fixed $z\notin\{n^2:n\ge1\}$, the block resolvents are uniformly bounded, and $\sup_n n^2\norm{(z-A_n)^{-1}}<\infty$, so they assemble to the resolvent on $E$. Thus the spectrum is exactly the positive eigenvalue set. If $z\notin\overline{\Sigma_\theta}$, elementary planar geometry gives $|z-n^2|\ge c_\theta(|z|+n^2)$. Hence $|z|\norm{(z-A_n)^{-1}}$ is bounded uniformly in $n$ and $z$. This proves sectoriality of angle zero.

\pstep{Step 2. The bounded holomorphic calculus} For a bounded holomorphic function $h$ on $\Sigma_\theta$, the finite-dimensional holomorphic functional calculus gives
\[
 h(A_n)=h(n^2)I+n^2h'(n^2)J,
\]
because $J^2=0$. The disk centered at $n^2$ with radius $c_\theta n^2$ lies in the sector, so the Cauchy derivative estimate bounds $n^2|h'(n^2)|$ by $C_\theta\norm h_\infty$. The block action therefore defines a bounded operator $h(A)$, with norm $\le C_\theta\norm h_\infty$. It agrees on finite-coordinate vectors with the sectorial holomorphic calculus (apply the defining contour integral first to decaying holomorphic functions). The bounded extension is the $H^\infty$ calculus, as is also seen by regularizing a bounded $h$ and using the uniform block bound. The square root, by the same Jordan-block computation, is $A_n^{1/2}=n(I+J/2)$.

\pstep{Step 3. The oscillatory functions} On a single block the exponential is explicit.
\begin{align*}
 e^{itA_n}&=e^{itn^2}(I+itn^2J),\\
 e^{itA_n^{1/2}}&=e^{itn}(I+itnJ/2),\\
 \cos(tA_n^{1/2})&=\cos(nt)I-\tfrac12nt\sin(nt)J.
\end{align*}
Test the first two formulas on $(0,1)$ and let $n\to\infty$. Their norms diverge for every nonzero $t$. At $t=\pi/2$ use odd $n$ in the cosine formula. No bounded group or cosine family with these block actions can exist. In particular a hypothetical group generated by $iA$ would restrict on each finite coordinate block to its finite-dimensional exponential, by uniqueness of classical solutions there. The same applies to the square root and to the wave equation. This proves the assertion without using an unbounded functional calculus for the oscillatory functions.
\end{proof}
The distinction between the sectorial holomorphic calculus and oscillatory generation is foundational. Compare \cite{HaaseCos,ArendtLaplace,RozendaalGroup}. Proposition~\ref{prop:jordan} is an explicit example that keeps positive real spectrum, sectorial angle zero and a bounded holomorphic calculus while losing both oscillatory exponentials. The Jordan-block mechanism itself is not new.

Conversely, an oscillatory group can act isometrically on a space that is not Hilbertian.

\begin{example}\label{ex:diag}
Let $1<a<\infty$, let $\lambda_j\ge1$ be real, and define $A(x_j)=(\lambda_jx_j)$ on $E=\ell^a$, with domain $\{x:(\lambda_jx_j)\in\ell^a\}$. The operator is sectorial of angle zero and has a contractive bounded holomorphic calculus for bounded functions on a sector containing the positive axis. Indeed the resolvent bound follows coordinatewise from the distance estimate used above, and $h(A)$ is the diagonal multiplier $h(\lambda_j)$. Its group is
\[
 e^{itA}x=(e^{it\lambda_j}x_j)_j,
\]
which is isometric for every $t$. Strong continuity follows from dominated convergence in the summable $a$-th powers. The cosine and half-wave with $\sqrt{\lambda_j}$ are also contractive and isometric, respectively. This standard diagonal example (compare \cite{ArendtLaplace}) is non-Hilbert for $a\ne2$, and demonstrates that abstract oscillatory generation does not characterize Hilbert spaces. The Hilbert rigidity of Section~\ref{sec:fixedtime} depends on spatial Fourier mixing.
\end{example}

\subsection{Natural mild solution spaces}

We record the standard mild-solution theory \cite{ArendtLaplace,HaaseCos} in the form used later, with the state and forcing spaces made explicit.

\begin{theorem}\label{thm:mild}
Suppose $iA$ generates a $C_0$-group $U(t)$ on $E$. For $\alpha\in E$, $F\in L^1(0,T;E)$, the equation $iu'+Au=F$ has a unique mild solution
\[
 u(t)=U(t)\alpha-i\int_0^tU(t-s)F(s)\dd s
\]
in $C([0,T];E)$, and
\begin{equation}\label{eq:schrenergy}
 \sup_{0\le t\le T}\norm{u(t)}_E
 \le C_T(\norm\alpha_E+\norm F_{L^1(0,T;E)}).
\end{equation}
Suppose instead that $iB$ generates a $C_0$-group $V(t)$ and $A=B^2$. For $\alpha\in D(B)$, $\beta\in E$, $F\in L^1(0,T;E)$, the wave equation has a unique mild solution in $C([0,T];D(B))\cap C^1([0,T];E)$, and
\begin{equation}\label{eq:waveenergy}
 \sup_{0\le t\le T}\big(\norm u_E+\norm{Bu}_E+\norm{u'}_E\big)
 \le C_T\big(\norm\alpha_{D(B)}+\norm\beta_E+\norm F_{L^1}\big).
\end{equation}
Here $D(B)$ has the graph norm. In either setting a locally Lipschitz $f:E\to E$ gives local semilinear mild well-posedness, with continuation as long as the relevant solution norm remains bounded if $f$ is Lipschitz on bounded balls. A globally Lipschitz $f$ gives global mild solutions. The linear estimates also imply finite-time $L^q(0,T;E)$ bounds for every $1\le q\le\infty$.
\end{theorem}
\begin{proof}
\pstep{The Schr\"odinger equation} The stated integral is a Bochner integral. Since $\sup_{|t|\le T}\norm{U(t)}<\infty$, its norm is bounded by the right-hand side of \eqref{eq:schrenergy}. Strong continuity and dominated convergence, together with absolute continuity of the $L^1$ integral, show that $u$ is continuous. The formula is the definition of a mild solution. It agrees with the classical solution for sufficiently regular data by differentiation and extends by density. Hence mild uniqueness is immediate.

\pstep{The wave equation} Put
\[
 C(t)=\frac{V(t)+V(-t)}2,\qquad S(t)=\int_0^t C(s)\dd s.
\]
The integral here is a strong operator integral. On $D(B)$ the group derivative implies
\[
 BS(t)x=\frac{V(t)-V(-t)}{2i}x.
\]
This identity extends to every $x\in E$ by approximation in $E$ and closedness of $B$. Thus $S(t):E\to D(B)$ is bounded on compact time intervals and $S'(t)=C(t)$ strongly. On $D(B)$ we also have $C'(t)x=iB(V(t)-V(-t))x/2=-BS(t)Bx$. The mild solution is
\begin{equation}\label{eq:mildwave}
 u(t)=C(t)\alpha+S(t)\beta+\int_0^t S(t-s)F(s)\dd s.
\end{equation}
The formula for $BS(t)$ bounds the graph-norm integral, while $C'(t)$ on $D(B)$ and $S'(t)=C(t)$ give the derivative in $E$. These are continuous by strong continuity and dominated convergence. This proves \eqref{eq:waveenergy}. Differentiating on regular data verifies the equation and initial conditions, and passage to the graph-norm completion gives the mild formulation.

\pstep{Nonlinear problems} On a sufficiently short interval consider the closed ball about the free solution in $C_tE$ (or in $C_tD(B)\cap C_t^1E$ for the wave). Local Lipschitz continuity provides a Lipschitz constant and bound in a neighborhood of the initial value. By shortening the interval the free trajectory lies there. The Duhamel difference bound is $C_T T$ times the Lipschitz constant times the solution-norm difference. Thus the map is contractive and maps the ball into itself. The Banach fixed-point theorem gives local existence and continuous dependence.

Lipschitz constants and bounds uniform on bounded balls give the stated continuation criterion by restarting with a uniform local time. For globally Lipschitz $f$, the integral inequalities imply an at-most-exponential bound on each compact time interval by Gronwall's inequality. There can be no finite-time breakdown. The same argument with a linear growth bound gives a norm bound when local solutions exist, although continuation also needs a suitable uniform Lipschitz hypothesis or equivalent continuation argument. Finally $\norm u_{L^q(0,T;E)}\le T^{1/q}\sup_t\norm u(t)_E$ for finite $q$, and the case $q=\infty$ is immediate.
\end{proof}

Boundedness of the group must not be confused with dispersion.

\begin{remark}\label{rem:nodispersion}
If $U$ is uniformly bounded on the whole real line, then $\norm x\le\sup_t\norm{U(-t)}\norm{U(t)x}$. Hence no nonzero free orbit has finite $L^q(\R;E)$ norm for finite $q$. The classical Strichartz estimate is instead an observation estimate $\norm{U(\cdot)x}_{L_t^q(F)}\lesssim\norm x_E$ in a different space $F$, often a different spatial integrability exponent. The distinction between group generation and dispersion is already visible for $A=I$, when there is no spreading at all.
\end{remark}

\subsection{A resonance obstruction to oscillatory maximal regularity}
Maximal regularity is the basic linear tool for parabolic problems. The next theorem shows that for an oscillatory group it holds only when the generator is bounded.

\begin{theorem}\label{thm:maxregS}
Suppose $iA$ generates a $C_0$-group on $E$. Fix $T>0$ and $1\le q\le\infty$. The zero-initial-data estimate
\begin{equation}\label{eq:maxregS}
 \norm{u'}_{L^q(0,T;E)}+\norm{Au}_{L^q(0,T;E)}
 \le C_T\norm F_{L^q(0,T;E)}
\end{equation}
for $iu'+Au=F$ holds for every forcing if and only if $A$ is bounded. Necessity already follows from testing classical solutions with $x\in D(A)$ as below.
\end{theorem}
\begin{proof}
Let $U(t)=e^{itA}$ and choose $F(t)=U(t)x$ for $x\in D(A)$. The group commutes with its generator on its domain, and Duhamel yields
\[
 u(t)=-itU(t)x,\qquad Au(t)=-itU(t)Ax.
\]
Let $M_T=\sup_{|t|\le T}\norm{U(t)}$. Then $\norm F_{L^q}\le M_T T^{1/q}\norm x$ (with $T^{1/\infty}=1$), while
\[
 \norm{Au}_{L^q}\ge M_T^{-1}\norm{t}_{L^q(0,T)}\norm{Ax}.
\]
Since $\norm{t}_{L^q(0,T)}>0$, \eqref{eq:maxregS} implies $\norm{Ax}\le C\norm x$ for all $x\in D(A)$. A closed densely defined operator bounded on its domain extends to a bounded operator on all of $E$ by taking a norm-convergent sequence in the dense domain and closedness of the graph. Conversely, for bounded $A$, the group formula and Young's time-convolution inequality give $\norm u_{L^q}\le C_T\norm F_{L^q}$, hence $\norm{Au}_{L^q}\le C_T\norm F_{L^q}$ and $u'=iAu-iF$ gives the derivative estimate. The argument applies also to the endpoint $q=\infty$ in the a.e. strong-derivative sense.
\end{proof}

For $1<q<\infty$ the conclusion also follows from the analyticity implied by maximal regularity \cite{ArendtLaplace}. An analytic semigroup that extends to a strongly continuous group has a bounded generator, since its positive-time range lies in the generator domain and equals the whole space. At the endpoint, compare Jacob, Schwenninger and Wintermayr \cite{JSW}, who characterize bounded generators by the relevant $L^\infty$ maximal-regularity property. The resonant forcing treats all exponents at once under the group hypothesis.

\Needspace{14\baselineskip}
For the wave equation the cosine identity itself supplies the test. Write $C(t)$ for the cosine generated by $-A$ and $S(t)=\int_0^t C(r)\dd r$ for its sine family.

\begin{theorem}\label{thm:maxregW}
Let $-A$ generate a strongly continuous cosine family on $E$. For $T>0$ and $1\le q\le\infty$, the zero-data estimate
\begin{equation}\label{eq:maxregW}
 \|u''\|_{L^q(0,T;E)}+\|Au\|_{L^q(0,T;E)}
   \le K_T\|F\|_{L^q(0,T;E)},\qquad u''+Au=F ,
\end{equation}
holds for every $F$ if and only if $A$ is bounded. For necessity it suffices to have
\[
 \int_{T/4}^{3T/4}\|Au_x(t)\|\dd t\le K\|x\|,\qquad
 F_x(t)=C(t)x,\quad x\in D(A),
\]
where $u_x$ solves the zero-data problem with forcing $F_x$.
\end{theorem}
\begin{proof}
Put $M=\sup_{|t|\le T}\|C(t)\|$. H\"older's inequality shows that \eqref{eq:maxregW} implies the displayed test. Since $S'=C$ and $S''x=-ASx$ for $x\in D(A)$, direct differentiation gives
\[
      u_x(t)=\tfrac12 t S(t)x,\qquad
      Au_x(t)=-\tfrac12 t C'(t)x .
\]
Thus $\int_{T/4}^{3T/4}\|C'(r)x\|\dd r\lesssim_T K\|x\|$.
Differentiating the cosine identity in its second variable gives
\[
 C'(h)x=2C(t)C'(t+h)x-C'(2t+h)x .
\]
Average the norms on the right over $T/4\le t\le5T/16$. If $0<h<T/8$, both time arguments are in $[T/4,3T/4]$. The preceding integral bound gives $\|C'(h)x\|\lesssim_{T,M}K\|x\|$. Integrating from zero and using density gives $\|C(h)-I\|=O(h)$.

Finally $L_h=2h^{-2}\int_0^h(h-r)C(r)\dd r$ tends to $I$ in operator norm. On $D(A)$ twice integrating the equation gives $AL_h=2h^{-2}(I-C(h))$. Closedness extends this identity to $E$. For small $h$ the operator $L_h$ is invertible, so $D(A)=E$ and $A$ is bounded. Conversely, for bounded $A$, the formula $u=S*F$ on the half-line gives the estimate on each finite time interval by Young's inequality and $u''=F-Au$.
\end{proof}

Chyan, Shaw and Piskarev \cite{ChyanShawPiskarev} characterize boundedness of the generator by continuous maximal regularity and by local bounded semivariation. The argument above works for every $L^q$ exponent, including $1$ and $\infty$, and uses only the integral of the response to a single orbit per datum on an interior time interval. No square-root group is needed.

\begin{remark}\label{rem:resonancescope}
Theorems \ref{thm:maxregS} and \ref{thm:maxregW} concern the unregularized parabolic-style maximal-regularity estimate for arbitrary forcing in the same Banach space. They do not contradict Strichartz estimates, smoothing estimates between different spatial spaces, or estimates with additional time regularity on the forcing. They fail even for an unbounded positive self-adjoint operator on a Hilbert space at time exponent two. The obstruction comes from the resonant forcing itself.
\end{remark}

\section{Regularized oscillatory evolution}\label{euler}

We prove Theorem~\ref{thm:G} in two steps. Theorem~\ref{EulerT} recovers the state bound from a maximum. Theorem~\ref{observe} recovers the spacetime bound from a sum. We then study the error of the implicit steps and its dependence on the coefficient dimension.

\subsection{One resolvent per sign and scale}\label{sec:steps}
Let $A$ be densely defined sectorial of angle $<\pi$ on a complex Banach space $E$, in the positive-sector convention. Fix $s,\nu\ge0$ and put $C=(I+A)^{-s}$. For the first-order equation take $B=\pm iA$ or $\pm iA^{1/2}$. The sign is tested separately. For the cosine take $B=iA^{1/2}$, so $B^2=-A$. Write $R(z,B)=(z-B)^{-1}$. For each dyadic integer $N=2^j$ define
\[
 Q_\pm=(I\mp B/N)^{-1},\qquad
 V_{N,k}=
 \begin{cases}
 Q_+^k C &\text{for first order},\\[2pt]
 (Q_+^k+Q_-^k)C/2 &\text{for the cosine},
 \end{cases}
 \qquad 0\le k\le N^2 .
\]
For each $N$ only the indicated resolvents are required. A missing pole makes the corresponding test infinite. For the cosine all the entries can instead be generated by
\[
 V_0=C,\quad V_1=(I+A/N^2)^{-1}C,\quad
 V_{k+1}=(I+A/N^2)^{-1}(2V_k-V_{k-1})\quad(k\ge1).
\]
Thus this test needs only a resolvent of $A$ on the negative real axis.

A regularized evolution means a strongly continuous $U(t)$, $t\ge0$, with $U(0)=C$ and, respectively,
\[
 U'(t)x=U(t)Bx\quad(x\in D(B)),\qquad
 U''(t)x=-U(t)Ax,\quad U'(0)x=0\quad(x\in D(A)).
\]
The family constructed below commutes with the resolvents of $A$, so these are also the usual evolution equations on the indicated cores. Denote the least bound in $\|U(t)\|\le M(1+t)^\nu$ by $M_{s,\nu}$, with value infinity if there is no such family. The first theorem recovers this constant from a maximum of resolvent powers.

\begin{theorem}\label{EulerT}
For each of the above evolutions,
\[
 \boxed{\displaystyle
 M_{s,\nu}=\lim_{j\to\infty}\ \max_{0\le k\le N^2}
              \frac{\|V_{N,k}\|}{(1+k/N)^\nu},\qquad N=2^j .}
\]
In particular a bounded subsequence suffices. No unregularized group on $E$ is assumed.
\end{theorem}
\begin{proof}
\pstep{Necessity and the constant}
For first order the Laplace transform $F(z)$ satisfies $F(z)(z-B)x=Cx$. For $B=\pm iA^{1/2}$ all positive poles are available by sectoriality. For $B=\pm iA$ we explain why a missing positive pole is impossible even with regularization. Initially, near any available pole in $\Re z>0$, $F(z)=CR(z,B)$. Such poles exist by sectoriality, by choosing $z$ close in argument to the imaginary ray corresponding to the negative real axis for $A$. Thus $F$ commutes with a fixed resolvent and $(z-B)F(z)=C$ on the entire right half-plane by analytic continuation, first on $D(B)$ and then by closedness. Multiply by $(1+A)^{-(m-s)}$ for an integer $m>s$ to replace $C$ by $D=(1+A)^{-m}$. For real $z>0$, write $B=cA$, $c=\pm i$. The rational identity
\[
 D=(1+z/c)^{-m}I+(z-B)K
\]
has $K$ a rational function of $A$ mapping into $D(A)$, since division of the difference by $z-c\,\cdot$ removes the apparent pole and gives decay of order one. Subtracting $K$ from the modified transform and dividing by the scalar coefficient gives a two-sided inverse of $z-B$. This also proves uniqueness by Laplace transformation. For the cosine, directly $F(z)=z(z^2+A)^{-1}C$ on $z>0$, the half-sum of the two regularized resolvents.

Differentiating these transforms $k-1$ times at $N$ gives for $k\ge1$
\[
 V_{N,k}=\int_0^\infty U(t)\frac{N^k t^{k-1}e^{-Nt}}{(k-1)!}\dd t .
\]
The density is that of a gamma variable $Y$ of mean $k/N$ and variance $k/N^2$. The ratio $Z=(1+Y)/(1+k/N)$ satisfies $\E(Z-1)^2\le1/(4N)$ and has uniformly bounded moments of every fixed integer order by the gamma moment formula. Hence $\E Z^\nu\to1$ uniformly in $k$ by truncation. As $V_{N,0}=C$, the limit superior of the maxima is at most $M_{s,\nu}$.

\pstep{Sufficiency without a compactness assumption}
Take a subsequence with bounded maxima approaching their lower limit. Join the values $V_{N,k}$ linearly at $t=k/N$ to form $V_N$ on $[0,N]$. These maps are uniformly bounded on every compact time interval. All entries commute. With $h=1/N$, on $((k-1)h,kh)$ the first-order derivative is $V_{N,k}B$ on $D(B)$. Hence on $D(B^2)$
\[
 \|V_N'(t)x-V_N(t)Bx\|\le C_T h\|B^2x\|,\qquad 0<t<T .
\]
For the cosine the recurrence gives, on $D(A)$,
\[
 V'_N(t)x=-h\sum_{j=1}^k V_{N,j}Ax,\qquad
 \left\|V'_N(t)x+\int_0^t V_N(u)Ax\dd u\right\|
                      \le 2 C_T h\|Ax\|.
\]
Indeed the integral to $kh$ is the trapezoidal sum, whose difference from the right-endpoint sum telescopes. The last partial interval costs at most $C_T h\|Ax\|$. The derivative inequalities hold away from the nodes.

Now compare two meshes $N,L$ by integrating the derivative of $V_N(t-u)V_L(u)x$ for $0\le u\le t$. In the first-order case the terms with $B$ cancel. In the cosine case the two leading integrals agree by associativity of convolution,
$(\one*V_N)*V_L=V_N*(\one*V_L)$ with $\one(t)=1$ on the half-line. Commutation with the generators on their domains justifies moving $B$ or $A$ to $x$. Consequently
\[
 \sup_{0\le t\le T}\|(V_N(t)-V_L(t))Cx\|
 \lesssim_T (N^{-1}+L^{-1})
 \begin{cases}\|B^2x\| &\text{for first order},\\
               \|Ax\| &\text{for the cosine}.
 \end{cases}
\]
The test domains are dense by the resolvent identity and dense definition, and $C$ has dense range. Uniform boundedness on compact intervals extends strong convergence from this dense set to $E$. The limit $U$ is strongly continuous. Integrating the defect identities proves the equations, using graph density of $D(B^2)$ in $D(B)$ for first order. The resolvent commutation passes to the limit. At every fixed time, the two adjacent weights converge to $(1+t)^\nu$, giving the lower-limit constant as a bound. Together with necessity this proves the formula, including the case of infinity.
\end{proof}

\subsection{Spacetime observations}
Suppose $M_{s,\nu}<\infty$ for some $\nu$. Let $\Phi:E\to[0,\infty]$ be a lower semicontinuous extended seminorm. A typical choice on $E=L^2(\R^m;X)$ is $\Phi(g)=\|g\|_{L^R(\R^m;X)}$, with value infinity outside $L^R$, by subsequence convergence and Fatou. For $1\le Q<\infty$ write
\[
 \mathcal C_Q=\sup_{\|x\|_E\le1}
          \left(\int_0^\infty \Phi(U(t)x)^Q\dd t\right)^{1/Q}.
\]
To recover $\mathcal C_Q$, we sum the $Q$th powers of the observations along each discrete orbit before taking the supremum over the initial data.

\begin{theorem}\label{observe}
With the entries of Theorem~\ref{EulerT},
\[
 \boxed{\displaystyle
 \mathcal C_Q=\lim_{j\to\infty}\ \sup_{\|x\|_E\le1}
       \left(\frac1N\sum_{k=1}^{N^2}\Phi(V_{N,k}x)^Q\right)^{1/Q},
                         \qquad N=2^j .}
\]
Every finite expression is bounded above by the continuous constant. The assertion includes infinity.
\end{theorem}
\begin{proof}
The densities in the proof of Theorem~\ref{EulerT} form a partition of unity after division by $N$,
\[
      \frac1N\sum_{k=1}^{\infty}
             \frac{N^k t^{k-1}e^{-Nt}}{(k-1)!}=1 .
\]
Jensen's inequality for the lower semicontinuous convex function $\Phi^Q$ proves the upper bound. For fixed $x$ and $t>0$ use $k=\lceil Nt\rceil$. The gamma averages converge strongly to $U(t)x$ by continuity, concentration at $t$ and the polynomial bound with the gamma moment formula. Set the step function equal to zero beyond time $N$. Lower semicontinuity and Fatou give the reverse inequality for each $x$ before taking the supremum. This order of the two operations requires no uniform convergence on the unit ball.
\end{proof}

\pstep{An exact criterion without a bounded group on the data space}
The preceding proof needs only the gamma identity and strong convergence on a dense class if all norms are taken there. In particular, let $X$ be \emph{any} complex Banach space, $m\ge1$ and $2\le Q,R<\infty$. The best constant for
$\|e^{it\Delta}f\|_{L^Q(\R;L^R_x(X))}\le C\|f\|_{L^2_x(X)}$
is exactly
\begin{equation}\label{resST}
 \lim_{j\to\infty}\ \sup_{\|f\|_{L^2_x(X)}\le1}
 \left(\frac1N\sum_{\pm}\sum_{k=1}^{N^2}
       \|(I\mp i\Delta/N)^{-k}f\|_{L^R_x(X)}^Q\right)^{1/Q}.
\end{equation}
Here take finite sums of Schwartz functions times vectors, on both sides, and $N=2^j$. On this class the scalar Fourier multipliers give the gamma identity directly. Continuity and boundedness in $L^2_x(X)$ follow termwise from scalar unitarity. The polynomial bound may depend on the particular tensor, which suffices for the lower limit. Density gives the spacetime extension whenever the constant is finite. The same proof applies to the half-wave with $\Delta$ replaced by $|D|$, or to the two time directions of any scalar self-adjoint generator on $L^2$. In the latter case use finite scalar $L^2$ tensors and the spectral theorem.

For example, by Theorem~\ref{threeest}, in two spatial dimensions with $Q=R=4$ and rich $X=L^a$, the expression in \eqref{resST} is finite precisely for $8/5\le a\le4$. By Theorem~\ref{thm:schr-rigidity} the unregularized state on $L^2_x(X)$ is bounded at nonzero time only at $a=2$ for these coefficient spaces. Thus the two tests ask different questions even though they sample exactly the same resolvent.

\pstep{What the criterion gives for a forced equation}
In the first-order case a regularized datum $Cx$ and source $Cf(t)$ yield the mild solution
\[
 u(t)=U(t)x+\int_0^t U(t-r) f(r)\dd r
 \quad\text{of}\quad u'=Bu+Cf .
\]
For the cosine put $S(t)=\int_0^t U(r)\dd r$. The displacement for $u''+Au=Cf$ with data $Cx,Cy$ is $U(t)x+S(t)y+\int_0^t S(t-r)f(r)\dd r$. Differentiation on the respective domains and approximation prove the formulas. They control the state through the regularized inputs. Spacetime control needs a separate observation estimate as in Sections~\ref{transfer} and~\ref{sec:applications}.

\subsection{Consistency and stability}
The formulas in Theorems~\ref{EulerT} and~\ref{observe} have a direct numerical meaning. With $h=1/N$ and first-order generator $B$, $V_{N,j}x$ is the result of implicit steps $(I-hB)u_j=u_{j-1}$ with $u_0=Cx$. For the cosine, apply implicit Euler to $u'=v$, $v'=-Au$ with zero initial velocity. Eliminating $v$ gives exactly the displacement recurrence there. The averaging of the two signs precedes the norm. For a real scalar frequency $\lambda$ the modulus of a Schr\"odinger step is $(1+h^2\lambda^2)^{-1/2}$. The method damps high frequencies.

For an existing polynomially bounded regularized evolution, the same gamma average gives for $t_j=jh\le T$, $x\in D(B^2)$,
\[
 \|V_{N,j}x-U(t_j)x\|\le C_{T,\nu}M_{s,\nu}\,h\,\|B^2x\|.
\]
For the cosine use $x\in D(A)$ and replace $B^2x$ by $Ax$. Taylor expansion about $t_j$ cancels the linear term. The remainder is bounded by a constant times
$\E[|Y-t_j|^2(1+T+Y)^\nu]$, with $Y$ of shape $j$ and rate $N$. Cauchy--Schwarz, the fourth central moment $(3j^2+6j)/N^4$ and uniform moments give $O_T(h)$. The zero step is exact. See \cite{GT} for rates in the semigroup setting.

Thus convergence on smooth data can coexist with growing operator norms. Theorem~\ref{observe} also recovers the spacetime constant by a time sum, with no rate asserted for its convergence. These facts concern time discretization. A spatial grid, spectral truncation or explicit time step requires a separate stability analysis.

\subsection{Sharp losses from two spectral values}
The following example evaluates the criterion without checking high powers. Take an $\ell^p$-sum, $1\le p<\infty$, of pairs of any fixed nonzero Banach space, with diagonal action by scalar blocks
\[
 A_j=\begin{pmatrix}L_j&c_j\\0&L_j+\delta_j\end{pmatrix},\qquad
 L_j\to\infty,\quad L_j\ge1,\quad 0<\delta_j\le L_j,\quad 0\le c_j\le L_j .
\]
Use the maximal domain. The operator is sectorial of angle zero with bounded $H^\infty$ calculus on every positive sector. Indeed the off-diagonal entry of $f(A_j)$ is $c_j$ times the divided difference of $f$, bounded by $C_\theta c_j\|f\|_\infty/L_j$ by Cauchy's estimate on the spectral segment. The same bound for the scaled exterior resolvent gives sectoriality. Truncation to finitely many blocks gives density. For these operators the criterion of Theorem~\ref{EulerT} can be evaluated exactly.

\begin{proposition}\label{pairs}
For $\rho=1$ or $1/2$, the estimate
$\|(I+A)^{-s}e^{it A^\rho}\|\lesssim(1+|t|)^\nu$ holds exactly when
\[
 \sup_j L_j^{-s}\frac{c_j}{\delta_j}
 \min\{1,(\delta_j L_j^{\rho-1})^{\min(\nu,1)}\}<\infty .
\]
The same criterion holds with cosine in place of the exponential.
\end{proposition}
\begin{proof}
On finite blocks take the divided difference of $f(x)=(1+x)^{-s}e^{itx^\rho}$. The change of the weight contributes at most $C_s c_j L_j^{-1-s}$, uniformly bounded. The two frequencies differ by $\omega\asymp\delta_jL_j^{\rho-1}$. The supremum of $|e^{it\omega}-1|/(1+|t|)^\nu$ is comparable to $\min(1,\omega^{\min(\nu,1)})$, by splitting at $1/\omega$ and testing $t=1$ or $t=1/\omega$ as appropriate.

For cosine the difference has modulus $2|\sin(t\omega/2)\sin(t\Sigma/2)|$ where $\Sigma$ is the sum of frequencies, $\Sigma\ge2$ and $\Sigma\ge\omega$. If $\omega\le1$ and $\nu\ge1$, use $1\le t\le2$ and maximize the second sine there. Otherwise use $1/\omega\le t\le2/\omega$. The second sine has a uniformly positive maximum on either interval because its argument ranges over an interval of length at least $1/2$. This proves both lower bounds. The block estimates extend by density and local uniform boundedness, and necessity follows by testing individual blocks.
\end{proof}
For example $\delta_j=1$, $c_j=L_j^\eta\log L_j$ with $0<\eta<1$ and $L_j$ sufficiently large gives the first-order threshold $s>\eta$ for $\rho=1$, excluding equality for every $\nu$. Removing the logarithm includes equality. For $\rho=1/2$ the threshold without the logarithm is $s\ge\max(0,\eta-\min(\nu,1)/2)$. All these examples have a bounded holomorphic calculus.

\subsection{Time steps and coefficient dimension}\label{modelsteps}
We give an example in which the dependence of the error on time, step count and coefficient dimension can be read separately. The example uses a fixed bounded generator. The natural unbounded differential generators in Sections~\ref{critsec} and~\ref{newwave} behave differently.

Let $A=-\Delta$ on $\R^d$, $2<q<\infty$, $p=q'$, $\delta=1/2-1/q$ and $J=(I+A)^{-d\delta/2}$. In this subsection the operator norm is from $L^2(\R^d;X_{a,n})$ to $L^q(\R^d;X_{a,n})$, where $X_{a,n}=\ell_n^a$ or $\Sh_n^a$. For $1<a<\infty$ set
\[
 G_n(a)=
 \begin{cases}
 n^{1/a-1/p}, &a<p,\\
 (1+\log n)^\delta,&a=p,\\
 1,& p<a\le q,\\
 n^{1/q-1/a},& a>q.
 \end{cases}
\]
The following comparison is the only external input in this example. We state it separately to identify exactly what is needed from the model. For $H=h(\sqrt A)$, with $h$ taking values in $[0,1]$, suppose that
\begin{equation}\label{modelosc}
       \|J b(H)\|\asymp \|b\|_{\infty}
              +G_n(a)\max_{u,v\in[0,1]}|b(u)-b(v)|,\qquad b\in C([0,1]).
\end{equation}
The comparison constants must be independent of $b$ and $n$. The construction in \cite[Theorems~1.2 and~1.5]{SobComp} gives a single smooth $h$ by repeating smooth approximations to step functions on disjoint, increasingly dilated frequency intervals. Its positive-order derivatives tend to zero, although the rescaled derivatives need not be uniformly bounded. The same work identifies $G_n(a)$ as the order of the supremum of $\|JU\|$ over scalar $L^2$ contractions $U$. Only the next proposition uses \eqref{modelosc}.

\begin{proposition}\label{modelerror}
Assume \eqref{modelosc} and put $R_N(t)=(I-itH/N)^{-N}$ for $N\ge1$. Uniformly in $N,n$ and $t\in\R$,
\begin{align*}
 \|J R_N(t)\| &\asymp \|J e^{itH}\|\asymp 1+\min(|t|,1)G_n(a),\\
 \|J(R_N(t)-e^{itH})\| &\asymp \min(t^2/N,1)G_n(a).
\end{align*}
\end{proposition}
\begin{proof}
Write $r_N(x)=(1-ix/N)^{-N}$. Both symbols $u\mapsto r_N(tu)$ and $u\mapsto e^{itu}$ have supremum norm one on $[0,1]$ and oscillation at most $\min(2,|t|)$ by differentiation. To bound their oscillations below take $x=\min(1,|t|)$. This is attained in absolute value by $tu$ for $u\in[0,1]$. For $0\le x\le1$,
\[
   |r_N(x)|\ge e^{-1/2},\qquad x/2\le N\arctan(x/N)\le x.
\]
The imaginary part therefore has modulus at least $c x$, and the same is true for $e^{ix}$. Compare with the real value at zero and apply \eqref{modelosc}.

The difference vanishes at zero, so its oscillation lies between its supremum norm and twice that norm. For a gamma variable $Y$ of shape and rate $N$ one has $\E Y=1$, $\E(Y-1)^2=1/N$ and $r_N(x)=\E e^{ixY}$. Taylor's formula around the mean gives $|r_N(x)-e^{ix}|\le\min(2,x^2/(2N))$. At $u=1$ the reverse triangle inequality gives
\[
 |r_N(t)-e^{it}|\ge 1-(1+t^2/N^2)^{-N/2}
            \ge 1-(1+t^2/N)^{-1/2}\gtrsim\min(t^2/N,1)
\]
by Bernoulli's inequality. Equation~\eqref{modelosc} and $G_n(a)\ge1$ finish the proof.
\end{proof}

At $q=4$, $a=4/3$ and any fixed $t\ne0$, the error tends to zero along a sequence $n=n(N)$ exactly when $\log n=o(N^4)$. This is a condition on the number of coefficients. The dimension $n$ is the matrix side length or the number of scalar coordinates. Space remains continuous. All products here are defined by scalar functional calculus first. No bounded extension of $H$ to an infinite-dimensional Bochner space is assumed.

\section{Critical smoothing for phases of degree greater than one}\label{critsec}
\sectionmark{Critical smoothing for homogeneous phases}
A bound on each annulus fixes the candidate smoothing order but leaves the equality case undecided. We first sum the annuli away from the exceptional pair, then construct the obstruction at conjugate exponents and determine its logarithmic size. The same obstruction governs the growth of the discretized propagator.

We work at equal spatial exponents. Throughout Sections~\ref{critsec} and~\ref{newwave}, $1<p,a<\infty$ and $X_a$ is a rich $L^a$ space or an infinite Schatten class $S^a=\Sh^a$. Equivalently one may ask for uniform bounds on finite coordinate or matrix spaces. Write
\[
 D_p=|1/p-1/2|,\quad D_a=|1/a-1/2|,\quad
 D_*=\max(D_p,D_a),\qquad s_*=\nu_*=dD_* .
\]
For $P(\xi)=|\xi|^2$ the next theorem gives the full Schr\"odinger endpoint. The proof applies to any degree $m>1$ under the Hessian assumption below. Compare the scalar estimates in \cite{Miyachi,Chen} and the noncommutative estimates in \cite{FHW}.

\begin{theorem}\label{critical}\label{homogeneous}
Let $P$ be real, positive and smooth off zero, homogeneous of degree $m>1$ on $\R^d$, with $\det P''\ne0$ there. Set $A=P(D)$, with maximal multiplier domain on $L^p(\R^d;X_a)$. For $s,\nu\ge0$ and either $V(t)=e^{itA}$ or $V(t)=\cos(tA)$, uniformly in $t\in\R$,
\[
 \|(I+A)^{-s}V(t)\|\lesssim(1+|t|)^\nu
 \quad\Longleftrightarrow\quad
 \nu\ge dD_*,\qquad
 \begin{cases}
 s>dD_* & a=p',\ p\ne2,\\
 s\ge dD_* & \text{otherwise}.
 \end{cases}
\]
\end{theorem}

Euler's identity $P''(\xi)\xi=(m-1)\nabla P(\xi)$ excludes $m=1$. Examples include $P(\xi)=(\xi^\top G\xi)^{m/2}$ for every positive definite $G$ and $m>1$. The result concerns uniform bounds on the indicated Lebesgue and Schatten scales. For example, when $p=4$, $d=2$ and $A=-\Delta$, the critical power is $1/2$ both for $a=4$ and for $a=4/3$. Only the former includes equality.

\subsection{Annuli and reduction to unit time}

The Mihlin estimates for $z(z-A)^{-1}$ outside any positive sector give sectoriality of angle zero. Equivalently construct the domain as the range of the injective bounded multiplier $(1+P)^{-1}$, which contains the dense annular test functions. The multiplier is injective since any kernel element has Fourier support at zero and lies in $L^p$. All regularized expressions are defined first on annular test functions.

For $|\xi|\asymp R$ rescale to a unit patch. The large parameter is $\tau=|t|R^m$. Each small patch has invertible frequency gradient map with smooth local inverse. Stationary phase gives amplitude $O(\tau^{-d/2})$ on a region of volume $O(\tau^d)$ in rescaled spatial variables, with a matching lower bound on an interior subpatch when the amplitude is nonzero. Integration by parts gives rapid decay beyond this region.

The sign of the stationary direction reverses for the opposite phase and the two direction patches can be separated since $\nabla P\ne0$. Hence the identical upper and lower tests of Theorem~\ref{thm:dyadic}, including the translated test and its dual, give norm comparable to $(1+\tau)^{dD_*}$ for small conical annular cutoffs. For necessity at large $\tau$ the cosine has the same lower bound on either separated patch.
Test first at $|t|=1$ and $R\to\infty$, then at $R=1$ and $|t|\to\infty$. Removing the Bessel factor on a band costs $O((1+R^m)^s)$ by rescaled smooth kernel bounds. This gives $s\ge s_*$ and $\nu\ge\nu_*$.

At the critical order it suffices to prove a unit-time estimate for each sign. At $b=|t|^{1/m}$ the dilation factor is
\[
        \left(\frac{1+P(\xi)}{1+P(\xi)/b^m}\right)^s .
\]
Its Mihlin bounds are $O(\max(1,|t|^s))$ by differentiation, so this gives the desired growth when $s=s_*$ by the UMD multiplier theorem \cite{HNVW,Weis}. For $s>s_*$ we instead sum directly on $R\ge1$ using
$R^{-ms}(1+|t|R^m)^{s_*}\lesssim R^{-m(s-s_*)}(1+|t|)^{s_*}$.
On $R<1$ and $|t|R^m\ge1$ the geometric sum has the same time bound when $s_*>0$. Below this range subtract the identity, sum the rescaled kernel errors $O(|t|R^m)$ and retain one low cutoff. The factor $(1+P)^{-s}$ is a bounded multiplier throughout. For $s_*=0$ use Plancherel.

\subsection{Local oscillation}
Take a smooth high cutoff $\chi$ vanishing near zero and equal to one outside a ball, and use the analytic family
\[
         F_z=e^{\pm iP(D)}(I+A)^{-dz/2}\chi(D),
                       \qquad 0\le\Re z\le1 .
\]
We take $0\le\chi\le1$. Let $M_b h=(M|h|^b)^{1/b}$ with $M$ the Hardy--Littlewood maximal operator, write $g_Q$ for the mean on $Q$ and let $C_u=C(1+|u|)^C$, allowing $C$ to increase. The key local estimate controls the mean oscillation of the endpoint operator on every cube.

\begin{lemma}\label{top}
For Hilbert-valued $h$ and $1<b<2$, put $H=M_b(\|h\|)$. On every cube $Q$,
\begin{equation}\label{osc}
 \left(\fint_Q\|F_{1+iu}h-(F_{1+iu}h)_Q\|^b\right)^{1/b}
              \le C_u\inf_Q H.
\end{equation}
The constants are independent of Hilbert dimension. For $X_c$, $1<c<\infty$, the corresponding mean oscillation of order one is bounded by $C_{u,c}\|h\|_{L^\infty(X_c)}$ on compactly supported inputs.
\end{lemma}

\begin{proof}

Use a smooth dyadic partition in frequency. On $\Re z=1$, the kernel of a piece with $|\xi|\asymp R$, $R\ge1$, satisfies the following bounds with $L=R^{m-1}$ and any fixed $M$.
\[
 |K_R(x)|+R^{-1}|\nabla K_R(x)|\lesssim C_u L^{-d}(1+|x|/L)^{-M},
 \qquad \|\widehat K_R\|_\infty\lesssim C_u R^{-md/2}.
\]
These are the same stationary phase estimates. Localize further in the spatial variable by a smooth cutoff expanding to radius $S=2^l L$, $l\ge0$, using a ball for $l=0$ and annuli thereafter. The first bound gains arbitrary decay in $l$ when expressed at scale $S$. The second remains valid since the Fourier transform of the spatial cutoff has bounded integral norm. Interpolation for Hilbert coefficients yields the bounds
\[
 \|K_{R,l}*\|_{b\to b'}\lesssim C_u2^{-lM}S^{-d(2/b-1)}R^{-md/b'},
 \qquad
 \|K_{R,l}*\|_{b\to b}\lesssim C_u2^{-lM}R^{-md/b'}
\]
for $1<b<2$ by starting with enough spatial decay, using the $1\to\infty$ and $1\to1$ estimates at the other edge. Only this open range of $b$ is needed. For $X_c$ one gets the same estimates for some $1<b<2$ by interpolating with $X_2$ from $X_1$ or $X_\infty$ at the absolute kernel edge. For $c=2$ use the Hilbert estimate directly.

For a cube of side $r$ and $Rr\le1$ use the derivative bound, giving oscillation at most $C_u Rr\inf_Q M_b\|h\|$ since $r\le L$. For $Rr>1$ and $S\ge r$, the input needed on the cube is confined to a ball of radius $CS$ about its centre. The first interpolated bound gives the $L^b$ mean estimate with factor
\[
 2^{-lM}r^{-d/b'}S^{d/b-d(2/b-1)}R^{-md/b'}
       =2^{-l(M-d/b')}(Rr)^{-d/b'} .
\]
For $S<r$ use the second bound on the enlarged cube, giving factor $2^{-lM}R^{-md/b'}$. All three sums converge uniformly. This proves the required oscillation estimates.
For bounded $X_c$ inputs, replace the maximal function by the supremum norm and take the mean of order one. The estimates for finite partial sums pass to compactly supported data by $L^2$ convergence in finite dimension, and then by approximation.
\end{proof}

\subsection{Proof at the critical order}
We first prove the upper bound away from $a=p'\ne 2$. At the interpolation parameter $\theta=2D_*$ the multiplier $F_\theta$ has exactly the required smoothing. We work on finite coefficient spaces with dimension-independent bounds.

\pstep{When the spatial exponent dominates}
Suppose $D_a<D_p$. By duality take $p>2$. Put $\theta=1-2/p$ and solve $1/a=(1-\theta)/2+\theta/c$, so $1<c<\infty$. For each $x$ select measurably a dyadic cube $Q$ containing $x$ from a finite list, allowing the zero choice. Take $F_z h-(F_z h)_Q$ on the selected cube and rescale it to the unit cube. Measure this linear map in the spatial norm in $x$ of the mean of the coefficient norm on the unit cube.

At $\Re z=0$ the $L^2_x$ bound follows from Plancherel and the dyadic maximal theorem. At $\Re z=1$ the $L^\infty_x$ bound is Lemma~\ref{top}. Interpolate into $L^p_x(L^1([0,1]^d;X_a))$, absorbing vertical polynomial bounds by $e^{(z-\theta)^2}$. Maximize after interpolation and exhaust the list. The scalar dyadic sharp function of $\|F_\theta h\|_{X_a}$ is at most twice the resulting vector oscillation. The Fefferman--Stein inequality \cite{FSsharp} proves the claim, initially for smooth data in finite dimension.

\pstep{When the coefficient exponent dominates}
The argument includes $p=a$. Work with finite matrices and ordinary trace. Lebesgue coefficients follow by diagonal matrices and simple functions on disjoint supports. By duality take $a>2$ and $a'<p\le a$. Put
\[
 \theta=1-2/a,\qquad 1/p=1/a+\theta/r,\qquad 1<r\le\infty .
\]
The strict inequality $r>1$ excludes the opposite diagonal from this argument. Normalize $\|f\|_{L^p(S^a)}=1$ for a simple compactly supported matrix function. Write $v=\|f\|_{S^a}$ pointwise, $f/v=U|f/v|$ on $\{v>0\}$. Use the analytic input
\[
 f_z=v^{\,p((1-z)/2+z/r)}\,U |f/v|^{a(1-z)/2}
\]
on its support, with zero on zero singular values. Then $f_\theta=f$, $\|f_{iu}\|_{L^2(S^2)}=1$ and $\|f_{1+iu}(x)\|_{\rm op}\le h(x)$ with $h=v^{p/r}$ on the support and zero elsewhere. Thus $\|h\|_r=1$.

Choose $1<b<\min(2,r)$. Put $H=M_b h$, so $\|H\|_r\lesssim1$. On a finite union of disjoint dyadic top cubes take dyadic conditional expectations $E_0,\ldots,E_m$, starting at the tops. Write $d_j=E_j-E_{j-1}$ and
\[
 W_j=\epsilon+\max_{0\le i\le j}E_i H,\qquad
 G_z=\sum_{j=1}^m W_{j-1}^{-z}d_j F_z f_z,\qquad \epsilon>0 .
\]
The weights are scalar and increasing, and each multiplier is predictable. At $\Re z=0$ orthogonality gives $\|G_z\|_{L^2(S^2)}\le1$. At $\Re z=1$ both column and row martingale BMO norms of $G_z$ are $O(C_u)$, as we now verify.

Fix a unit vector $e$ and a cube $Q$ of level $i<m$. For $g=F_{1+iu}f_{1+iu}$ the $L^b$ mean oscillation of $ge$ on $Q$ is at most $C_u\inf_Q H$ by \eqref{osc}. On descendants of $Q$ the martingale transform defining the tail of $G_{1+iu}e$ has predictable coefficients bounded by $(\epsilon+\fint_Q H)^{-1}$. The Hilbert-valued martingale transform inequality \cite{HNVW} gives
\[
       \left(\fint_Q\|(G_{1+iu}-(G_{1+iu})_Q)e\|^b\right)^{1/b}
                    \le C_{u,b}.
\]
The argument applies to adjoints as well, using the conjugate scalar kernel. Dyadic John--Nirenberg upgrades this to exponent two for each fixed $e$, uniformly. Indeed stopping on subcubes where the average distance from the current mean first exceeds twice its uniform bound discards at most half the measure per generation, with jumps bounded by $2^{d+1}$ times that bound. Taking the supremum over $e$ \emph{after} integration gives precisely the column and row estimates. Mean jumps are bounded in operator norm by the same parent-cube argument, so the bounds control the convention using $E_i|G-E_{i-1}G|^2$ too. The top mean vanishes.

Apply Musat's complex interpolation theorem for noncommutative martingale BMO and $L^2$ \cite{Musat} to the terminal algebra of this finite filtration, with Lebesgue measure times matrix trace. Normalizing the trace cancels by $1/a=(1-\theta)/2$. A Gaussian factor absorbs $C_u$ on the strip. Thus $\|G_\theta\|_{L^a(S^a)}\lesssim1$ independently of the filtration, matrix size and $\epsilon$.

Invert the transform by summation by parts with the increasing coefficients $W_{j-1}^\theta$. Pointwise,
\[
 \|(E_m-E_0)F_\theta f\|_{S^a}
       \le 2W_m^\theta\max_{j\le m}\|E_j G_\theta\|_{S^a}.
\]
H\"older, the scalar maximal theorem on $\|G_\theta\|_{S^a}$, and $\|W_m\|_r\le \epsilon|\text{tops}|^{1/r}+C_r\|H\|_r$ give the uniform $L^p$ bound after $\epsilon\downarrow0$. Let the tops exhaust space with side tending to infinity and the terminal mesh tend to zero. The top averages vanish by the finite-dimensional $L^2$ bound. Differentiation and Fatou give the asserted bound. This completes the proof of sufficiency.

\subsection{Failure at conjugate exponents}\label{opposite}
For the quadratic phase a bump near $y$ can be modulated so that at time one its output is large near the origin. Inputs on disjoint shells can therefore contribute on the same ball. For degree $m$ the physical radius of the shell is $L=R^{m-1}$. The size of the bump must also vary with $R$.

It remains to prove failure on the conjugate line. Take $p>2$, $a=p'$, $\theta=1-2/p$. Apply a single smooth conic frequency cutoff, equal to one on a smaller cone and vanishing near zero. It is a bounded multiplier on the data space. For $e^{-iP(D)}$ the localized critical kernel on an interior spatial patch $x/L\in U$ has the form
\[
 K(x)=R^{d-md/2-ms_*}e^{i\Psi(x)}
                      \big(b(x/L)+O(R^{-m})\big),\qquad |b|\ge c>0.
\]
Here $U$ is a small ball separated from zero, $\Psi(x)=x\cdot\xi(x)-P(\xi(x))$ and $\nabla P(\xi(x))=x$. Thus $|\nabla^2\Psi|\lesssim R^{2-m}$ there. To justify one patch for all scales, the direction map of $\nabla P$ is locally invertible by nonsingularity and homogeneity with $m\ne1$. Shrink the cone to make it injective. Stationary phase on frequencies comparable to $R$ gives the formula. On dyadic scales $H$ far from $R$ the rescaled gradient has size at least $cH(L+H^{m-1})$. Repeated integration by parts gives $O_M(H^{d-ms_*}[H(L+H^{m-1})]^{-M})$. These errors sum to arbitrary decay in $R$. The opposite sign is nonstationary on the patch, so the cosine has the same test up to a fixed factor.

Choose a common output radius $r$ and many geometric scales $R$ with
\[
           R^{-1}\ll r\ll L,\qquad w=\epsilon R^{m-2}/r\ll L .
\]
Take $r$ fixed and $R$ growing. Separate scales by a fixed large ratio so the sets $-LU$ are disjoint. Pack $n_R\asymp(L/w)^d$ disjoint input balls of radius $w$ inside a smaller patch of $-LU$. On each take a smooth nonnegative rescaled bump times $e^{-i\Psi(-y)}$ in its own coordinate, where $y$ is the integration variable. For $|x|\le r$ the oscillation of $\Psi(x-y)-\Psi(-y)$ across one bump is at most $C r w R^{2-m}=C\epsilon$. Shrink $U$ to control the argument of $b$. Every coordinate therefore gives modulus at least $c w^d R^{d-md/2-ms_*}$ on the same ball.

Normalize each scale by $L^{-d/p}$, giving bounded input cost per scale. Its output contribution in mixed norm is bounded below by a constant times
\[
   r^{d/p}L^{-d/p}(L/w)^{d/a}w^d R^{d-md/2-ms_*}\asymp1,
\]
by $1/a+1/p=1$ and $s_*=d(1/2-1/p)$. The corresponding pointwise lower bound on the ball is $c r^{-d/p}$. Thus $n$ scales give gain $n^\theta$.  Diagonal matrices give the same lower bound for Schatten coefficients. Taking adjoints gives $p<2$ since the opposite phase is included. This completes the proof of Theorem~\ref{critical}.

\subsection{The exact logarithmic correction}
For $p\ne2$ and $a=p'$ put $\theta=|1-2/p|$ and $T_t=(I+A)^{-s_*}V(t)$. On this line the critical estimate fails by exactly a power of a logarithm.

\begin{corollary}\label{logeq}
At $s=s_*$, for $\beta\ge0$, both operators in Theorem~\ref{critical} satisfy
\[
 \|(\log(2+A))^{-\beta}T_t\|\lesssim(1+|t|)^{\nu_*}
               \quad\Longleftrightarrow\quad \beta>\theta .
\]
\end{corollary}
\begin{proof}
Use a smooth annular partition above unit frequency. On shell $2^j$ use
\[
 (1+|t|)^{-dz/2}(I+A)^{-dz/2}
              (\log(2+A))^{-\beta z/\theta}e^{\pm itA}.
\]
On $\Re z=0$ the finite sum is uniformly bounded on Hilbert $L^2$ by finite overlap. On $\Re z=1$ the absolute kernel norm on each shell is at most
\[
 C_u (1+j)^{-\beta/\theta}
      2^{-jmd/2}(1+|t|2^{mj})^{d/2}(1+|t|)^{-d/2}.
\]
Indeed the rescaled amplitude has bounded derivatives after removal of these factors, and stationary phase gives the annular kernel estimate of the first subsection. The sum converges if $\beta>\theta$. Interpolate to $z=\theta$ using outer exponent $\infty$ and inner exponent $1$ at the right edge for $p>2$, and the reversed pair for $p<2$. Pass to the limit on finite Schwartz tensors. The low cutoff follows from the low frequency argument above.

For necessity take $p>2$ and repeat the bump test of Section~\ref{opposite} at geometrically separated frequencies with an additional scalar weight $c_j$ on each shell. Stationary phase gives the additional factor comparable to $(1+j)^{-\beta}$ uniformly on the common ball. Indeed the logarithmic factor divided by its value at the shell centre has uniformly bounded derivatives in the rescaled annulus and is positive at the stationary point. Thus multiplication by $((1+j)^{-\beta})_j$ must send $\ell^p$ into $\ell^{p'}$. Its norm on each finite interval is the $\ell^{1/\theta}$ norm of those weights by H\"older with equality. This forces $\beta>\theta$, including failure at equality. Duality finishes.
\end{proof}

\subsection{Backward Euler at the critical order}

For $N$ steps of length $1/N$ the regularized evolution $(I+A)^{-s_*}e^{-itA}$ at time one is approximated by
\[
       E_N=(I+iA/N)^{-N}(I+A)^{-s_*}.
\]
Only time is discretized. The same exceptional line determines whether the norms stay bounded as the step size tends to zero.

\begin{theorem}\label{eulergrowth}
At the critical order, for $N\ge2$,
\[
 \boxed{\displaystyle
  \|E_N\|_{L^p(X_a)\to L^p(X_a)}\asymp
     \begin{cases}
       (1+\log N)^{|1-2/p|}, & a=p',\ p\ne2,\\
       1, &\text{otherwise}.
     \end{cases}}
\]
\end{theorem}
\begin{proof}
On the attained range use the gamma representation of Theorem~\ref{EulerT} and uniform polynomial moments at mean one. Testing arbitrarily low frequencies gives the lower bound one by dilation on a single smooth band.

On the exceptional line use the preceding strip with $\beta=0$, omitting the time weight and using the backward Euler multiplier in place of the exponential. At the Hilbert edge its modulus is at most one. At the other edge every shell $R=2^j$, $1\le R^m\le N$, has bounded absolute kernel norm. Indeed
\[
 (1+i\lambda/N)^{-N}=\int_0^\infty e^{-it\lambda}
        \frac{N^N t^{N-1}e^{-Nt}}{(N-1)!}\dd t .
\]
The moments of every fixed order are uniformly bounded. Apply the annular kernel estimate inside the integral. The low cutoff is handled in the same way. For $R^m>N$, on a rescaled annulus the derivatives through fixed order $l$ of the rational factor are bounded by
$C_l(1+N)^l(1+c(R^m/N)^2)^{-N/2}\lesssim_l N/R^m$.
This follows by differentiation, retaining one power of $(1+c(R^m/N)^2)^{-1/2}$ and absorbing the polynomial in the rest. Smooth kernel bounds sum this tail. There are $O(1+\log N)$ middle shells, so interpolation gives the claimed upper bound.

For the reverse estimate take $p>2$. The gamma variable $Y$ in the display has mean one and variance $1/N$. Taylor expansion gives
$|\E e^{-iY\lambda}-e^{-i\lambda}|\le\lambda^2/(2N)$.
Use the same packets with $R\le N^\gamma$, where $\gamma>0$ is sufficiently small and fixed. For each unnormalized bump $f$, its derivatives of order $l$ are bounded by $C_l R^l$ since $w\gtrsim R^{-1}$ and $\Psi$ has derivatives of order $l\ge1$ bounded by $C_l R L^{1-l}$. Integration by parts gives $|\widehat f(\xi)|\le C_l w^d(1+|\xi|/R)^{-l}$. The gamma Taylor bound with $\lambda=P(\xi)$ therefore costs at most $C N^{-1} w^d R^{d+2m}$ pointwise, even after the conic cutoff. Relative to the lower bound this tends uniformly to zero if $\gamma(2m+md/2+ms_*)<1$. There are still $\gtrsim\log N$ scales. Duality and conjugation with reflection of the symbol as necessary cover $p<2$.
\end{proof}

\pstep{One operator with both orders determined}
If $P$ has degree $m>2$ and both $P$ and $\sqrt P$ have nonsingular Hessians off zero, Theorem~\ref{critical} applies to both evolutions. For $e^{it\sqrt A}$ and $\cos(t\sqrt A)$ the critical power of $I+A$ is $dD_*/2$, with the same exception to equality and time exponent $dD_*$. Indeed the ratio of $(1+P)^{-s}$ and $(1+\sqrt P)^{-2s}$ and its reciprocal are Mihlin symbols. For example $A=(-\Delta)^2$ gives a fourth-order Schr\"odinger group together with the plate equation $u''+\Delta^2u=0$.

When $m=1$ the radii $R^{m-1}$ are all equal. The disjoint-shell construction no longer applies. The next section shows that the wave endpoint is attained.

\section{The wave endpoint and smoothing by measures}\label{newwave}
For the wave, equality holds even at conjugate exponents. The reason is a measure estimate that combines Fourier decay with cancellation under translations. We state the wave conclusion first and prove the measure estimate in Sections~\ref{tree}--\ref{measureproof}.
Write $J=(I-\Delta)^{1/2}$. Keep $p,a,X_a$ as in Section~\ref{critsec} and set
\[
 \delta=\max\{|1/p-1/2|,|1/a-1/2|\},\qquad
 \alpha=(d-1)\delta,\qquad s_0=\alpha/2 .
\]
The scalar starting point is the fixed-time theorem of Miyachi and Peral \cite{Miyachi,Peral}. Here both the spatial and coefficient exponents contribute.

\begin{theorem}\label{waveclosed}
Let $d\ge2$, $s,\nu\ge0$. For either $V(t)=e^{it|D|}$ or $V(t)=\cos(t|D|)$,
\[
 \boxed{\quad\|J^{-2s}V(t)\|_{\mathcal L(L^p(X_a))}
       \lesssim (1+|t|)^\nu\quad(t\in\R)
 \quad\Longleftrightarrow\quad s\ge s_0,\quad \nu\ge\alpha .\quad}
\]
\end{theorem}

The critical estimate includes $a=p'$. In dimension three with $p=4$ and $a=4/3$ the loss is exactly half a derivative, or a quarter power of $I-\Delta$. In one dimension the conclusion with $\alpha=0$ follows from translations and the bounded half-line Fourier projections on these UMD spaces \cite{HNVW}.

\pstep{The underlying measure estimate}
Write $\widehat\mu(\xi)=\int e^{-ix\cdot\xi}\dd\mu(x)$ for the convolution symbol of a finite complex measure. Use $\langle\xi\rangle=(1+|\xi|^2)^{1/2}$. We prove a more general sufficient estimate.

\begin{theorem}\label{decaytheorem}
Suppose $\beta>0$ and $B=\sup_\xi\langle\xi\rangle^\beta|\widehat\mu(\xi)|<\infty$. For $\eta=2\delta$,
\[
 \boxed{\ \|J^{\beta(1-\eta)}(\mu*f)\|_{L^p(X_a)}
       \lesssim_{d,p,a,\beta} B^{1-\eta}\|\mu\|_{\rm TV}^{\eta}
                         \|f\|_{L^p(X_a)} .\ }
\]
\end{theorem}

The exponent is sharp for spherical measure as a universal conclusion at $\beta=(d-1)/2$. Particular measures may give more. The two ends of the proof use Plancherel and the action of translations on mean-zero pieces. The issue is summing these pieces with constants independent of the matrix dimension.

\pstep{From measures to the wave}
Put $k=d-1$. On a small frequency cone choose a smooth cutoff on $\mathbb S^{d-1}$ supported near the stationary point giving the desired sign, identically one on the corresponding smaller patch and zero near the antipode. For the resulting measure $\mu_j$, stationary phase \cite{Stein} gives global decay of order $k/2$ and, at high frequency on the smaller cone,
\[
       \widehat\mu_j(\xi)= e^{\pm i|\xi|}|\xi|^{-k/2}b_j(\xi),
       \qquad |\partial^\gamma b_j(\xi)|\lesssim_\gamma |\xi|^{-|\gamma|}.
\]
The principal coefficient is nonzero and the remainder is of order $-1$ with differentiated estimates. Thus $b_j$ is bounded away from zero there. Divide the localized symbol $\langle\xi\rangle^{-\alpha}e^{\pm i|\xi|}$ by $\langle\xi\rangle^{k/2-\alpha}\widehat\mu_j(\xi)$. The quotient with a conic cutoff is a Mihlin symbol. Theorem~\ref{decaytheorem}, the UMD multiplier theorem \cite{HNVW,Weis} and a finite partition give the unit-time endpoint. Low frequencies satisfy the Mihlin bounds directly.

For $b=|t|>0$ dilation inserts the factor
$[(1+|\xi|^2)/(1+|\xi|^2/b^2)]^{s_0}$, whose Mihlin bounds are $O(\max(1,b^{2s_0}))$ by differentiation. Average the signs for the cosine. Additional Bessel smoothing is bounded, so this gives both sufficient assertions.

\pstep{A lower bound used twice}
Let $P_R$ be a nonzero smooth frequency cutoff rescaled from a small conic annulus. Then for $|t|R\gg1$,
\begin{equation}\label{lowerwave}
         \|V(t) P_R\|_{\mathcal L(L^p(X_a))}
                       \gtrsim (|t|R)^\alpha .
\end{equation}
For the half-wave this is Theorem~\ref{thm:dyadic}. As in Corollary~\ref{cor:domains}, the lower tests apply to the cosine on the same angular patch because the opposite sign is nonstationary. Removing $J^{-2s}$ on the band costs $O((1+R^2)^s)$ by a smooth rescaled cutoff. Take successively $|t|=1$, $R\to\infty$ and $R=1$, $|t|\to\infty$ to get both necessary exponents.

For full sphere area the same lower test applies to $R^{k/2}\widehat\sigma(RD)$ on the unit annulus. Its two stationary phase coefficients are nonzero, with uniform remainders of order $R^{-1}$. The packet and its adjoint isolate one sign. Consequently a gain $\gamma$ for spherical convolution would require $R^{\gamma-k/2+\alpha}\lesssim1$, proving the stated sharpness.

\subsection{An integrable weight for martingale differences}\label{tree}
Use a finite union of disjoint dyadic top cubes and a finite tree below each, down to a common terminal mesh. For each nonterminal cube $P$ put
\[
        \Delta_P g=\sum_{C\ {\rm child\ of}\ P}\one_C(g_C-g_P),
       \qquad g_C=|C|^{-1}\int_C g .
\]
All functions here take values in finite square matrices. Use operator norm for $S^\infty$ and ordinary trace for $S^q$. We use the two-sided martingale BMO norm. For a terminal function with zero top means an equivalent norm on these trees is
\[
  \|g\|_{\rm BMO}
   =\sup_Q\sup_{\|e\|_2=1}\max_{h=g,g^*}
             \left(\fint_Q\|(h-h_Q)e\|_2^2\right)^{1/2}.
\]
The supremum in $e$ is taken after integration. The version subtracting the parent mean is equivalent since the mean jump is bounded by $2^{d/2}$ times the parent oscillation. We use Musat's interpolation theorem \cite{Musat} in the form
\begin{equation}\label{mus}
      [L^2,{\rm BMO}]_\eta=L^q,\qquad
             1/q=(1-\eta)/2,\quad 0<\eta<1 .
\end{equation}
Here the finite algebra has trace equal to spatial integration times matrix trace. Trace normalization cancels by the formula for $q$. We need only the inclusion into $L^q$, for analytic families with zero top means. The constants are uniform in the trees and the matrix size.

\pstep{The weight}
Suppose $g=\sum_R g_R$ where $g_R$ is supported on $R$, has mean zero there and has the preceding BMO norm at most $b_R$ on the subtree of $R$. We may take terminal expectations throughout. Define
\[
 w=\sum_R b_R\one_R,\qquad
 W_P=\epsilon+\max_{Q\supseteq P}\left(\fint_Q\sqrt w\right)^2,
 \qquad\epsilon>0,
\]
using only ancestors in the tree, including $P$. Write $W^*$ for the terminal values. The weights increase down the tree, and the $L^2$ maximal theorem gives
\begin{equation}\label{Lone}
          \int W^*\le\epsilon|\text{tops}|+4\sum_R b_R|R| .
\end{equation}
This $L^1$ bound is the reason for averaging $\sqrt w$. The next lemma uses the same weights to control oscillation on every subtree.

\begin{lemma}\label{stop}
For arbitrary scalar coefficients satisfying $|\lambda_P|\le W_P^{-1}$,
\[
                  \left\|\sum_P\lambda_P\Delta_Pg\right\|_{\rm BMO}
                         \le \sqrt{10}.
\]
\end{lemma}
\begin{proof}
Terms with $b_R=0$ vanish. Cancellation implies $\Delta_Pg_R=0$ unless $R\supseteq P$. Also $\sum_{R\supseteq P}b_R\le W_P$ because $w$ is at least this sum throughout $P$. For a fixed unit vector $e$, Cauchy--Schwarz gives
\[
  \int_P\|\lambda_P\Delta_Pg\,e\|_2^2
       \le \frac1{W_P}\sum_{R\supseteq P}\frac1{b_R}
                                 \int_P\|\Delta_Pg_R\,e\|_2^2 .
\]
In a cube $Q$ first sum over $P\subseteq Q$ with $W_P\le4W_Q$. Replace $1/W_P$ by $1/W_Q$. For each $R\supseteq Q$ orthogonality on $Q$ bounds the inner energy by $b_R^2|Q|$. For $R\subsetneq Q$ it is at most $b_R^2|R|$, and only $W_R\le4W_Q$ occurs. At every point of $Q$ the sum of these latter $b_R$ is at most $4W_Q$, by considering the deepest such cube through the point. Thus the sum is at most $(1+4)|Q|$.

The first subcubes $P$ with $W_P>4W_Q$ are disjoint. On each the average of $\sqrt w$ exceeds $2\sqrt{W_Q}$, so their total volume is at most $|Q|/2$. Repeat inside them. The total energy on $Q$ is at most $10|Q|$. Orthogonality gives the required mean oscillation. Apply the same proof to the adjoints with conjugated coefficients.
\end{proof}

\pstep{Interpolation with this weight}
Let $G_z$ be analytic on the strip $0<\Re z<1$, continuous on its closure in the finite tree, with at most polynomial vertical growth. Assume
$\|G_{iu}\|_{L^2(S^2)}\le A(1+|u|)^C$ and that $G_{1+iu}$, after removing its top means, has the preceding decomposition with bounds $(1+|u|)^C b_R$ for a single list $(b_R)$ independent of $u$. Define
\[
 H_z=\sum_P W_P^{-z}\Delta_P G_z,\qquad
            \frac1q=\frac{1-\eta}{2},\qquad \frac1p=\frac1q+\eta .
\]
Orthogonality gives the left edge bound for $H_z$. Lemma~\ref{stop} gives the right edge BMO bound. Apply \eqref{mus}, multiplying the family by $e^{(z-\eta)^2}$ to absorb the polynomial. Thus $\|H_\eta\|_{L^q(S^q)}\lesssim A^{1-\eta}$. By summation by parts on each branch,
\[
 \left\|\sum_P\Delta_PG_\eta(x)\right\|_{S^q}
       \le 2(W^*(x))^\eta\max_j\|E_j H_\eta(x)\|_{S^q},
\]
where $E_j$ denotes conditional expectation at level $j$. Indeed the inverse coefficients $W_P^\eta$ are increasing, so their total variation is at most their maximum. Apply H\"older, the scalar maximal theorem to $\|H_\eta\|_{S^q}$, and \eqref{Lone}. Letting $\epsilon\downarrow0$ yields
\begin{equation}\label{treeineq}
 \boxed{\quad
  \left\|\sum_P\Delta_PG_\eta\right\|_{L^p(S^q)}
   \lesssim A^{1-\eta}\left(\sum_R b_R|R|\right)^\eta ,
                    \qquad q=p'.\quad}
\end{equation}

\subsection{Translations and cancellation}\label{translation}
We show that the right edge of our analytic family supplies the single list required by \eqref{treeineq}. We allow any scalar Fourier multipliers $M_u$ with smooth symbols satisfying
\[
       |\partial^\gamma m_u(\xi)|\le C_\gamma(1+|u|)^{C_\gamma}
                           |\xi|^{-|\gamma|},\qquad \xi\ne0 .
\]
Only finitely many derivatives are needed. The application is $M_u=J^{-i\beta u}$. Denote a common polynomial bound by $C_u$. We choose a translated grid so that the cost of decomposing a mean-zero input is controlled by the volume of its supporting cube.

\begin{lemma}\label{translate}
Let $a_u$ be supported on a fixed cube of dyadic side $r$, have integral zero and satisfy $\|a_u\|_{L^\infty(S^\infty)}\le1$. For $g_u=M_u a_u$, consider an output grid with top side $L$ and bottom side $l$, $l\le r\le L$. Translate the whole grid uniformly modulo $L$. There are bounds $C_u b_R$ for a decomposition as in Subsection~\ref{tree} of $\sum_P\Delta_P g_u$, simultaneous for all $u$, with
\[
                  \E_{\rm grid}\sum_R b_R|R|\lesssim r^d .
\]
The $b_R$ can be chosen using only the cube position, its side and the grid. The assertion is uniform under translations of the input cube.
\end{lemma}
\begin{proof}
Write $c$ for the centre. We use three elementary bounds. First, for every unit vector $e$, both $g_u e$ and $g_u^*e$ have $L^2$ norm at most $C_u r^{d/2}$ and Hilbert-valued BMO norm at most $C_u$. Plancherel proves the first. For the second split the input about an enlarged test cube and use the $L^2$ estimate on the near piece and the kernel difference estimate on the rest. Second, cancellation gives
\[
             \|g_u(x)\|_{\rm op}\lesssim C_u(r/|x-c|)^{d+1}
                      \quad (|x-c|\ge C_d r).
\]
Indeed the off-origin kernel gradient is bounded by $C_u|x|^{-d-1}$, by dyadic integration by parts \cite{Stein}. Third, $\int g_u=0$ entrywise. Integrability follows from the local $L^2$ bound in each entry and the displayed tail. At zero the Fourier transform vanishes by boundedness of $m_u$ and cancellation of $a_u$.

\pstep{Fine scales}
Group all differences at and below each grid cube $R$ of side $r$ into one piece. It has mean zero on $R$. The preceding BMO and tail bounds permit
\[
             b_R=C(1+\operatorname{dist}(c,R)/r)^{-d-1}.
\]
Their cost is $O(r^d)$ for every translate, including if there are no fine differences.

\pstep{Coarse scales}
At side greater than $r$ take one piece $\Delta_Pg_u$ per parent. For each child $C$ of side $h\ge r$ put $v(x)=(1+|x-c|/r)^{-d-1}$ and $v(E)=\int_E v$. Then
\[
               \left\|\int_C g_u\right\|_{\rm op}
                   \lesssim C_u\min\{v(C),v(C^c)\}.
\]
For either set use the tail if it misses $B(c,C_d r)$. Otherwise it contains volume $\gtrsim_d r^d$ within $B(c,(C_d+3\sqrt d)r)$, since the cube has side at least $r$. The near integral has operator norm $O(C_u r^d)$ by applying Cauchy--Schwarz to each unit vector before taking the supremum. The two integrals are negatives of one another by cancellation. Thus a valid choice is
\[
           b_P=C_d' |P|^{-1}\sum_{C\ {\rm child\ of}\ P}\min\{v(C),v(C^c)\}
\]
since this controls the step function in operator norm up to $C_u$.

Let $V=\int v\asymp r^d$. Bound the minimum by $2v(C)v(C^c)/V$ and sum over the whole grid at side $h$. Two points $x,y$ occupy different cells with probability at most $\min(1,\sqrt d|x-y|/h)$ by the union bound over coordinates. Consequently the expected cost at this level is at most
\[
 \frac{C}{V}\iint v(x)v(y)\min(1,\sqrt d|x-y|/h)\dd x\dd y
                         \lesssim r^d(r/h)^{1/2}.
\]
Here $\int |x-c|^{1/2}v(x)\dd x\lesssim r^{d+1/2}$. Sum over dyadic $h\ge r$. The estimates are independent of both truncations.
\end{proof}

\pstep{One grid for the whole family}
For finitely many atoms with sizes $A_i$ on cubes $Q_i$, translate each output by $y$ and integrate against a finite complex measure $\mu$. Group pieces on the same grid cube. The bounds for that cube add by Minkowski after integration against $|\mu|$, because the column and row norms are taken on each fixed unit vector. The preceding choices are measurable in $y$ and independent of $u$. Tonelli's theorem gives one shift, common to all atoms and all vertical parameters, for which
\begin{equation}\label{atomcost}
                    \sum_R b_R |R|\lesssim
                     \|\mu\|_{\rm TV}\sum_i A_i|Q_i| .
\end{equation}
The grid can depend on the input and the truncations. Its shift is fixed throughout each application of complex interpolation. The estimate uses no large-scale regularity of $\mu$.

\subsection{Proof of the measure estimate}\label{measureproof}
It suffices to work on finite matrices with uniform constants. Diagonal matrices give finite coordinate spaces, weighted simple functions give Lebesgue coefficients by approximation, and finite corners are dense in the Schatten classes for finite exponents. We may assume $B>0$.

Consider the family
\[
                    F_z f=J^{\beta(1-z)}(\mu*f).
\]
On $L^2(S^2)$ the left edge is bounded by $B$ by Plancherel. The right edge is convolution by $\mu$ composed with $M_u=J^{-i\beta u}$. The symbols of $M_u$ satisfy the bounds in Subsection~\ref{translation}. For finite simple analytic inputs the conditional averages of $F_z f_z$ are analytic in the open strip and continuous up to the boundary by scalar Fourier pairing and dominated convergence. Indeed the symbols of $F_z$ are uniformly bounded in the strip by $B$.

\pstep{Conjugate coefficients}
Take $1<p<2$, $q=p'$, $\eta=2/p-1$ and normalize $\|f\|_{L^p(S^q)}=1$. Start with a finite dyadic step function with compact support and zero means on sufficiently large top cubes. Such functions are dense. To see this, approximate by dyadic steps and subtract their averages on cubes of increasing side. The averages tend to zero in $L^p$ for compactly supported data since $p>1$.

For each integer $j$ let $\Omega_j$ be the union of maximal dyadic cubes on which the average of $\|f\|_{S^q}$ exceeds $2^j$. These averages are at most $2^d 2^j$ by maximality. Let $f^{(j)}$ equal $f$ off $\Omega_j$ and the respective averages of $f$ on these cubes. Then
\[
  f=\sum_{j,Q}a_{j,Q},\qquad
  a_{j,Q}=\one_Q(f^{(j+1)}-f^{(j)}),\qquad
  \sum_j2^{jp}|\Omega_j|\lesssim_p 1 .
\]
Here $Q$ runs over the maximal cubes of $\Omega_j$. Each piece has integral zero and $S^q$ norm at most $C_d2^j$ pointwise. The sum is finite by the step and cancellation assumptions. The last estimate follows from the dyadic maximal theorem applied to $\|f\|_{S^q}$.

Write $a_{j,Q}/(C_d2^j)=U|b|$ in polar form. On $Q$ take the function
\[
             C_d\,2^{jp((1-z)/2+z)}\,U|b|^{q(1-z)/2}
\]
and subtract its average on $Q$, extending by zero. Use zero on the null space of $|b|$. Let $f_z$ be the sum of these analytic pieces. At $z=\eta$ we recover $f$ because $q(1-\eta)/2=p(1+\eta)/2=1$. At the left edge the $S^2$ norm of each piece is bounded by $C2^{jp/2}$. The geometric sum at each point gives
\[
 \|f_{iu}\|_{L^2(S^2)}^2
  \lesssim \int\left(\sum_j2^{jp/2}\one_{\Omega_j}\right)^2
  \lesssim \sum_j2^{jp}|\Omega_j|\lesssim1 .
\]
At the right edge the pieces are mean zero and bounded in operator norm by $C2^{jp}$. Thus their total cost in \eqref{atomcost} is $O(\|\mu\|_{\rm TV})$.

Apply \eqref{treeineq} to $G_z=F_z f_z$ on the output grid from \eqref{atomcost}. The result is
\[
             \|(E_{\rm bottom}-E_{\rm top})F_\eta f\|_{L^p(S^q)}
                  \lesssim B^{1-\eta}\|\mu\|_{\rm TV}^\eta .
\]
Exhaust the space by finite unions of tops, let their side go to infinity and let the terminal mesh tend to zero. Although grid shifts may change, the top means vanish by the scalar $L^2$ bound in finite dimension and the bottom means converge at Lebesgue points. Fatou gives the result. Duality with the conjugate reflected measure gives the other conjugate corner $(q,p)$.

\pstep{The diagonal and the square of exponents}
For the same $q>2$, normalize a simple input in $L^q(S^q)$ and take $f_z=U|f|^{q(1-z)/2}$ from its pointwise polar decomposition. At the left edge its $L^2(S^2)$ norm is one. At the right edge its operator norm is at most one. The Hilbert-valued BMO bound for $M_u$ applied to each column $f_{1+iu}e$ and each adjoint column gives the two-sided BMO estimate. Translation and integration against $\mu$ cost at most $\|\mu\|_{\rm TV}$. Interpolate the terminal expectation minus the top expectation using \eqref{mus}, then exhaust as before. This gives the $(q,q)$ corner with the stated constant. Duality gives $(p,p)$.

For fixed $0<\eta<1$, the points $(1/p,1/p)$, $(1/p,1/q)$, $(1/q,1/p)$ and $(1/q,1/q)$ are the vertices of the square centred at $(1/2,1/2)$ of side $\eta$. The operator $F_\eta$ is the same at all four. Complex interpolation of the mixed norms \cite{BL} gives every point of the square. At $\eta=0$ use Plancherel directly. This proves Theorem~\ref{decaytheorem} and hence Theorem~\ref{waveclosed}.

\subsection{The numerical threshold}\label{waveeuler}
Keep space continuous and take $N$ backward Euler steps of size $1/N$ to time one. Put
\[
   U_s=J^{-2s}e^{-i|D|},\qquad
   U_{s,N}=J^{-2s}(I+i|D|/N)^{-N},\qquad  s\ge0 .
\]
All norms below are operator norms on $L^p(X_a)$. For the general semigroup approximation problem compare Gomilko and Tomilov \cite{GT}. At the critical order, the steps converge on each fixed datum even though the operator norm of the error stays bounded away from zero.

\begin{theorem}\label{wavenum}
As $N\to\infty$,
\[
 \|U_{s,N}\|\asymp N^{(s_0-s)_+},\qquad
 \|U_{s,N}-U_s\|\asymp N^{-\min(s-s_0,1)}\quad(s\ge s_0).
\]
At $s=s_0$ there is strong convergence on every fixed datum.
\end{theorem}
\begin{proof}
Write $b_N(r)=e^{ir}(1+ir/N)^{-N}$. We have
\[
 |b_N(r)|=(1+r^2/N^2)^{-N/2},\qquad
 \frac{b_N'(r)}{b_N(r)}=-\frac r{N+ir}.
\]
For each fixed number of derivatives, with $L=r\partial_r$, these identities imply
\begin{equation}\label{eulerband}
 \begin{split}
  |L^j(b_N-1)| &\le C_j r^2/N \qquad(0<r\le\sqrt N),\\
  |L^j b_N| &\le C_{j,M}(1+r/\sqrt N)^{-M}
                        \qquad(r\ge\sqrt N)
 \end{split}
\end{equation}
for every fixed $M$ and sufficiently large $N$. Indeed all positive logarithmic derivatives $L^j\log b_N$ are $O_j(r^2/N)$, and integration gives the first estimate for $j=0$. With $x=r/\sqrt N$, the factor $(1+x^2/N)^{-N/2}$ absorbs any fixed polynomial in $x$ for large $N$, since $(1+x^2/N)^N$ increases with $N$.

Factor $U_{s,N}=U_{s_0}J^{-2(s-s_0)}b_N(|D|)$. Theorem~\ref{waveclosed}, \eqref{eulerband} and the UMD Mihlin theorem give the first upper estimate. For the error replace $b_N$ by $b_N-1$. If $v=s-s_0\ge0$, the resulting Mihlin bound is controlled by
\[
                \sup_{r>0}\langle r\rangle^{-2v}\min(r^2/N,1)
                           \lesssim N^{-\min(v,1)} .
\]

On a fixed rescaled annulus $b_N(\sqrt N\,r)\to e^{-r^2/2}$ smoothly by the logarithm expansion. Both this limit and its difference from one are bounded away from zero there. At $R=\sqrt N$, divide out the corresponding factor with a smooth cutoff and apply \eqref{lowerwave}. Both lower bounds obtained this way are $cN^{s_0-s}$. At a fixed annulus $b_N\to1$ and $N(b_N-1)\to-r^2/2$ smoothly. The same cutoff argument gives respectively a constant and $c/N$, proving the two assertions in every range. Finally the convergence on smooth annular tensors and the uniform critical bound imply strong convergence by density.
\end{proof}

For zero initial velocity the implicit Euler displacement of the first-order wave system is the average of the two signs. The same critical stability and strong convergence follow immediately. The bounds here concern time discretization alone. A fixed spatial cutoff can conceal the obstruction at $|\xi|\asymp\sqrt N$.

\pstep{Example}
Take $d=3$, $p=4$, $a=4/3$. Then $s_0=1/4$. Without smoothing the norm grows like $N^{1/4}$. At $s=1/4$ it is uniformly bounded and the norm of the error stays bounded below. At $s=3/4$ the norm of the error is comparable to $N^{-1/2}$. These are worst-case estimates over the data unit ball. They do not preclude first-order convergence for an individual smooth input.

\section{Compact perturbations of the Laplacian}\label{compact}
\sectionmark{Compact perturbations of the Laplacian}
Let $d\ge2$ and take
\[
 A=-\operatorname{div}(g\nabla)\quad\text{on }\R^d,\qquad
 g=g^{\mathsf T},\qquad cI\le g(x)\le CI ,
\]
where $g$ is smooth, real and equal to the identity off a compact set. The nonnegative self-adjoint realization is given by the form on $H^1$. The operators below are defined by scalar spectral calculus on finite tensors. We ask for their bounded extensions to $L^p(\R^d;X_a)$ with $X_a$ as in Section~\ref{critsec}. Throughout this section write
\[
 1<p,a<\infty,\qquad D=\max\{|1/p-1/2|,|1/a-1/2|\}.
\]
All constants may depend on the fixed coefficients. No nontrapping assumption is made. The next theorem shows that the Schr\"odinger thresholds of Theorem~\ref{critical} survive such perturbations.

\begin{theorem}\label{schr}
For $s,\nu\ge0$,
\[
 \|(I+A)^{-s}e^{itA}\|_{\mathcal L(L^p(X_a))}
       \lesssim(1+|t|)^\nu\quad(t\in\R)
 \quad\Longleftrightarrow\quad
 \begin{cases}
 \nu\ge dD,\\
 s>dD &\text{if }a=p'\ne2,\\
 s\ge dD &\text{otherwise}.
 \end{cases}
\]
\end{theorem}

The proof has two parts. If the coefficient exponent determines the loss strictly, we compare columns whose source is far from the perturbation. Only a small set of incoming directions can meet it. If the spatial exponent determines the loss, local scalar estimates give a summable oscillation bound. Translation to infinity gives necessity in both cases.

Set $A_0=-\Delta$, $P=\sqrt A$, $P_0=\sqrt{A_0}$, and $T=|t|$. We work with finite matrices and constants independent of their size. Hilbert space estimates extend by orthogonality. Diagonal matrices give the finite sequence estimates. Simple functions on disjoint sets give the $L^a$ case by rescaling.

\subsection{Kernel estimates uniform in the time parameter}
Let $N$ be dyadic and let $m_N$ be an even smooth function supported in $1/2\le|u|\le2$, with uniform seminorms. Write
\[
 K_N=e^{itA}m_N(P/N),\qquad L=1+TN^2,\qquad R=L/N.
\]
We also use $K_N$ for its kernel. For $j\ge0$ and any $M$,
\begin{align}
 \|K_N(\cdot,y)\|_2+\|K_N(x,\cdot)\|_2 &\lesssim N^{d/2},\label{row}\\
 \|\one_{|x-y|>C2^jR}K_N(\cdot,y)\|_2&\lesssim_M N^{d/2}2^{-Mj} .\label{far}
\end{align}
The latter holds also in the other variable. For $N\ge1$ the bounds for $\nabla_x K_N(x,\cdot)$ as a function of the second variable have an extra factor $N$. Hence the absolute row and column integrals are $O(L^{d/2})$, with tails $O_M(2^{-Mj}L^{d/2})$, and the absolute row integral of $\nabla_x K_N$ is $O(N L^{d/2})$ for $N\ge1$.

Here are details of the estimates. The heat semigroup is contractive on $L^1$. Indeed the resolvent $(I+tA)^{-1}$ preserves the interval $[0,1]$ by testing the equation with the negative part and the positive part above one. Resolvent powers and the spectral limit give the same property for the heat semigroup. Positivity and duality then give the claim.

Nash's inequality and ellipticity give $\|e^{-sA}\|_{1\to2}\lesssim s^{-d/4}$ by integrating the differential inequality for its squared $L^2$ norm. In detail, split the Fourier integral for $\|v\|_2^2$ at radius $r$ to obtain $C r^d\|v\|_1^2+r^{-2}\|\nabla v\|_2^2$. Optimization for $v=e^{-sA}f$ gives $-y'(s)\gtrsim y(s)^{1+2/d}\|f\|_1^{-4/d}$ for $y(s)=\|v\|_2^2$, first on $L^1\cap L^2$. Duality and the Laplace integral yield
$\|(1+A/N^2)^{-k}\|_{2\to\infty}\lesssim N^{d/2}$ for $k>d/4$. For $N\ge1$, the analogous gradient estimate with $k$ sufficiently large follows by the interior elliptic estimate on balls of radius $N^{-1}$ and rescaled Sobolev embedding. More explicitly, for $2k>1+d/2$ the derivative at the center is bounded by $C N^{1+d/2}\sum_{i=0}^k N^{-2i}\|A^i f\|_2$. The rescaled coefficients have bounded derivatives uniformly. This proves \eqref{row} and its derivative version by spectral calculus.

Use finite propagation for $\cos(sP)$, with speed bounded by the square root of the ellipticity upper bound. Indeed for a smooth wave $u$ the energy density $e=(|u_t|^2+g\nabla u\cdot\overline{\nabla u})/2$ satisfies $\partial_t e=\operatorname{div}\Re(\overline{u_t}g\nabla u)$. The absolute normal flux is at most $\sqrt C\,e$. Integration over a ball shrinking at that speed shows that zero data on the ball give zero in the associated cone. Approximation gives the support statement for $L^2$ data. For the relation with Gaussian bounds see \cite{Sikora}.

In the Fourier inversion of $e^{itN^2u^2}m_N(u)$ cut the dual variable smoothly at $C_1 2^j L$. The low part gives a kernel supported at distance $O(2^j R)$. For $|\xi|\ge C_1 2^j L$, repeated integration by parts gives $O_K((1+|\xi|)^{-K})$ for the Fourier transform and all fixed derivatives, uniformly in $t,N$. The phase derivative is bounded below by $|\xi|/2$, and its higher derivatives are $O(|\xi|)$. Thus the omitted multiplier times $(1+u^2)^k$ has supremum $O_K((2^j L)^{-K})$, by integration by parts in $\xi$. This proves \eqref{far}.

Integrating in shells gives the absolute kernel bounds. For instance the integral over a shell of radius $2^jR$ is at most $C_M(2^j R)^{d/2} N^{d/2}2^{-Mj}$ by Cauchy--Schwarz. The same argument covers a smooth even low cutoff with $TN^2\le C$. Constants in these statements require only finitely many seminorms for each requested decay order.

Interpolation between scalar $L^2$ with Hilbert coefficients and the absolute kernel bounds gives
\begin{equation}\label{annular}
       \|K_N\|_{\mathcal L(L^p(X_a))}\lesssim L^{dD}.
\end{equation}
Indeed the point $(1/p,1/a)$ is on the line from $(1/2,1/2)$ to the boundary of the unit square, at fraction $2D$ of the distance. At the boundary use the two absolute integrals and the scalar Schur bound. The complex interpolation identities are the usual ones for mixed norms and Schatten classes. The estimate for $D=0$ is spectral.

\subsection{A column estimate far from the perturbation}

Let $K_N^0$ denote the flat counterpart. The following estimate is the reason that the interior of the coefficient-dominated region can be treated without a global pointwise dispersive estimate.

\begin{lemma}\label{distant}
For $N\ge1$ there are $\epsilon>0$ and $C_0$ depending on the fixed operator such that for $Y=|y|\ge C_0$ and all $t$,
\[
          \|(K_N-K_N^0)(\cdot,y)\|_2
                   \lesssim N^{d/2}Y^{-\epsilon}.
\]
\end{lemma}
\begin{proof}
The columns of $m_N(P/N)$ and $m_N(P_0/N)$ at $y$ differ in $L^2$ by $O_K(N^{d/2}(NY)^{-K})$. Indeed split the cosine representation at wave times $cY$, where $c>0$ is small. The low part applied to a point mass at $y$ is identical for the two operators by finite propagation and uniqueness before reaching the perturbation. The two high parts satisfy the estimates used for \eqref{far}. One may first apply this argument to smooth approximate point masses. Unitarity propagates the error unchanged.

The common flat input has Fourier transform proportional to $e^{-iy\cdot\xi}m_N(|\xi|/N)$. Cut out two angular caps of radius $2Y^{-1/4}$ about $\pm y/Y$, with smooth cutoffs equal to one on the smaller caps of radius $Y^{-1/4}$. Their combined input norm is $O(N^{d/2}Y^{-(d-1)/8})$ by Plancherel. Both evolutions preserve this norm. Denote the remaining input by $f$.

For $x$ on the compact coefficient support the phase of $e^{isA_0}f$, in $\xi=N\zeta$, is $N(x-y)\cdot\zeta+sN^2|\zeta|^2$. Its gradient in $\zeta$ has size at least $cN(Y+N|s|)Y^{-1/4}$ on the remaining support. For comparable $N|s|$ and $Y$ use the angle, and otherwise use the radial sizes. Scaled cutoff derivatives of order $j$ cost $O_j(Y^{j/4})$. Consequently for $|\alpha|\le2$,
\[
 |\partial_x^\alpha e^{isA_0}f(x)|
   \lesssim_K N^{d+|\alpha|}
             \left(\frac{Y^{1/2}}{N(Y+N|s|)}\right)^K .
\]
Indeed each integration by parts costs at most the displayed factor, using either one cutoff derivative divided by the gradient or one phase Hessian divided by the squared gradient. Equivalently, divide the phase by $N(Y+N|s|)$ and differentiate the normalized gradient divided by its square. Its derivatives of order $j$ are $O_j(Y^{(j+1)/4})$.
Integrating this estimate in $s$ gives
\[
    \int_\R\|(A-A_0)e^{isA_0}f\|_2\dd s
       \lesssim_K N^{d+1-K}Y^{1-K/2}.
\]
Duhamel's formula and unitarity now give the assertion, taking $K$ large. No statement about rays after they enter the perturbed region is used.
\end{proof}

\subsection{Summing when the coefficient exponent dominates}
Suppose $D=|1/a-1/2|>|1/p-1/2|$. At the critical order multiply each annular cutoff by $(1+A)^{-dD}$, extracting $(1+N^2)^{-dD}$ and leaving a uniform smooth cutoff on the annulus. Frequencies below one cost $O((1+T)^{dD})$ in sum. For $T>1$ take a single low cutoff at $N\asymp T^{-1/2}$ and sum the larger low annuli geometrically using \eqref{annular}. For $T\le1$ a single bounded low cutoff suffices. The same is true for the flat operator. At $N\ge1$ with $R<N^{1/2}$, the regularized cost is $O(N^{-dD/2})$ by \eqref{annular}.

For all remaining annuli put $B_N=L^{-d/2}(K_N-K_N^0)$. We claim, for $1<r<\infty$,
\begin{equation}\label{positive}
          \big\||B_N(x,y)|\big\|_{L^r\to L^r}\lesssim_r R^{-\eta_r},
             \qquad R\ge N^{1/2},\quad\eta_r>0,
\end{equation}
where the left side denotes the integral operator with the absolute kernel. For bounded $R$ this is immediate. On $|y|\le R^{1/2}$, Cauchy--Schwarz and \eqref{row} give an absolute row integral at most $C R^{-d/4}$, and the column integral is bounded. Outside that input ball Lemma~\ref{distant} gives a column $L^2$ norm at most $C R^{-d/2-\epsilon/2}$. Integrate it up to distance $C R^{1+\zeta}$ by Cauchy--Schwarz with $0<\zeta<\epsilon/d$. The remaining column integral is $O_M(R^{-\zeta M})$ by \eqref{far}. The row integral is bounded. Interpolating each of the two positive kernels between $L^1$ and $L^\infty$ proves \eqref{positive}.

Put $\theta=2D$. Interpolate the unnormalized difference on $L^2(S^2)$ with its bound $C_r L^{d/2}R^{-\eta_r}$ on $L^r(S^e)$, where $e=\infty$ for $a>2$ and $e=1$ for $a<2$. Here $1/p=(1-\theta)/2+\theta/r$ and $1<r<\infty$ precisely by the strict dominance assumption. Restoring the regularization gives a summable bound
\[
 C(1+T)^{dD} N^{-\theta\eta_r/2}.
\]
The flat estimate in Theorem~\ref{critical} and subtraction of the already controlled bands finish this case.

\subsection{When the spatial exponent dominates, including the diagonal}\label{spatialproof}
Suppose $|1/p-1/2|\ge |1/a-1/2|$ and $D>0$. Exclude $a=p'$ for the critical upper estimate. By duality take $p>2$, $D=1/2-1/p$ and $p'<a\le p$. We give the high-frequency argument since the distinction between a Hilbert-valued local estimate and an operator-norm local estimate matters here. It is a variant of the interpolation in Section~\ref{critsec}. Discard low frequencies and $R<N^{1/2}$ as above. For finite sums over the other annuli use
\[
  F_z=(1+T)^{-dz/2}
        \sum_N (1+A)^{-dz/2}e^{itA}\chi(P/N),\qquad 0\le\Re z\le1 ,
\]
where $\chi$ is the smooth dyadic partition function. The $L^2(S^2)$ bound at $\Re z=0$ is uniform by bounded overlap. On $\Re z=1$, each kernel is bounded as in \eqref{row}--\eqref{far} with normalization at most $C L^{-d/2}$ and a polynomial factor in $|\Im z|$ suppressed below. Its scalar $L^2$ norm is at most $C L^{-d/2}$.

Fix a cube $Q$ of side $\ell$ and a bounded input of norm at most one. For $N\ell\le1$ the absolute row gradient bound gives oscillation $O(N\ell)$ on $Q$ for any coefficient norm. For $N\ell>1$, the root mean square of the output over $Q$ for Hilbert inputs is at most
\begin{equation}\label{pertosc}
 C\left(L^{-d/2}+(N\ell)^{-d/4}\right).
\end{equation}
Indeed restrict first to inputs within distance $C R(N\ell)^{1/2}$ of $Q$. The $L^2$ estimate times the square root of the volume ratio gives
$C L^{-d/2}(1+R(N\ell)^{1/2}/\ell)^{d/2}$, as required since $L=NR$. The remaining row integral decays faster than any power of $N\ell$. Both terms of \eqref{pertosc} are summable since $R\ge N^{1/2}$.

For $p'<a<p$ write $\theta=1-2/p$ and $1/a=(1-\theta)/2+\theta/e$ with $1<e<\infty$. At the high boundary interpolate \eqref{pertosc} on $S^2$ with the absolute integral bound on $S^1$ or $S^\infty$, as a map from bounded functions to $L^2(Q,\dd x/|Q|)$ in the indicated coefficient norm. This gives a fixed positive power of the right side of \eqref{pertosc} for $S^e$, still summable. Hence $F_{1+iu}$ maps $L^\infty(S^e)$ to dyadic mean oscillation in coefficient norm with polynomial growth in $u$.

For completeness, linearize this last assertion by selecting for each $x$ one dyadic $Q\ni x$ from any finite list, allowing zero output. Subtract the mean on $Q$ and rescale to the unit cube. At $\Re z=0$ the $L^2_x(L^1_{\rm cube}(S^2))$ bound follows from the scalar dyadic maximal inequality. At the other boundary use the oscillation bound. Complex interpolation at $\theta$, with a Gaussian factor to absorb polynomial growth, gives the $L^p_x(L^1_{\rm cube}(S^a))$ estimate.

Maximize the choice after interpolation and exhaust the list. The scalar dyadic sharp function of the coefficient norm is bounded by twice this vector oscillation. The Fefferman--Stein inequality \cite{FSsharp} concludes the estimate. For finite sums the functions are already in $L^p$ by the absolute integral bound.

For $p=a$ use \eqref{pertosc} directly on each column $f e$ for a fixed unit vector $e$, then on adjoints with the conjugate kernel. Taking the supremum over $e$ after integration gives the dyadic row and column BMO bounds at $\Re z=1$ for inputs bounded in operator norm.

On finitely many disjoint top cubes apply conditional expectations onto a finite dyadic filtration and subtract the top mean. These bounds control the usual martingale BMO norm, including mean jumps by the parent-cube estimate. The $L^2$ bound is preserved. Musat's interpolation theorem \cite{Musat} gives the terminal $L^p(S^p)$ bound uniformly in the filtration and matrix size, at $1/p=(1-\theta)/2$. Normalization of Lebesgue measure on the union and of matrix trace cancels by this same equality.

Let the terminal mesh tend to zero and then the top side tend to infinity. Differentiation and the $L^2$ bound for compact simple inputs remove the projections and top means. Fatou and density give the result. This proves the upper estimate at every permitted critical point. Passage from finite frequency sums follows on $L^2$ by the spectral theorem, then by Fatou and density.

\subsection{Strict smoothing and all necessary conditions}
For $s>dD$ sum \eqref{annular} with the extra power on high bands. The low bands were treated above for $D>0$ and the entirely Hilbertian case is immediate.

For necessity let $\tau_y f(x)=f(x-y)$ and translate to infinity. For $\varphi\in C_c^\infty$ the identity $A\tau_y\varphi=\tau_y A_0\varphi$ holds for large $|y|$. Applying $(I+A)^{-1}$ and using density of $(I+A_0)C_c^\infty$ gives strong convergence of $\tau_y^{-1}(I+A)^{-1}\tau_y$ to $(I+A_0)^{-1}$. Density follows since any orthogonal vector solves $(I-\Delta)u=0$ and hence vanishes by Plancherel. Polynomial approximation on the resolvent interval $[0,1]$ gives the same conclusion for any continuous compactly supported function of $P$.

For every bounded continuous spectral function of $P$ the conjugated operators converge strongly on scalar $L^2$ to the flat operator. Indeed $\|\one_{(K,\infty)}(P)\tau_y\varphi\|_2\le K^{-1}\|P\tau_y\varphi\|_2\lesssim K^{-1}\|\nabla\varphi\|_2$ uniformly in $y$. A compact cutoff followed by density proves the assertion.

Pair finite tensors with finite dual tensors to pass the proposed $L^p(X_a)$ bound to the flat operator. Theorem~\ref{critical} gives every stated necessity, including failure on the conjugate line. This proves Theorem~\ref{schr}.

\subsection{Logarithmic correction and time discretization}
Both conclusions at the exceptional Schr\"odinger endpoint survive the perturbation. In the next statement the norms are on $L^p(\R^d;X_a)$.
\begin{corollary}\label{compactlog}
At $s=dD$, if $a=p'\ne2$ and $\beta\ge0$, then
\[
 \|(\log(2+A))^{-\beta}(I+A)^{-s}e^{itA}\|
      \lesssim(1+|t|)^{dD}\quad(t\in\R)
      \quad\Longleftrightarrow\quad \beta>|1-2/p|.
\]
For every $1<p,a<\infty$ and integer $K\ge2$,
\[
 \|(I+iA/K)^{-K}(I+A)^{-dD}\|\asymp
 \begin{cases}
  (1+\log K)^{|1-2/p|},&a=p'\ne2,\\
  1,&\text{otherwise}.
 \end{cases}
\]
\end{corollary}
\begin{proof}
Translation to infinity as above gives all lower bounds by Corollary~\ref{logeq} and Theorem~\ref{eulergrowth}. For the logarithmic upper bound let $\theta=2D$ and sum finitely many dyadic annuli $N=2^j\ge1$ of the family
\[
 (1+T)^{-dz/2}(I+A)^{-dz/2}
                    (\log(2+A))^{-\beta z/\theta}e^{itA}.
\]
The Hilbert bound at $\Re z=0$ is uniform. At $z=1+iu$ the absolute row and column integrals on annulus $j$ are at most
\[
 C(1+|u|)^C(1+j)^{-\beta/\theta}
        \left(\frac{1+TN^2}{(1+T)(1+N^2)}\right)^{d/2}.
\]
Indeed after extracting the displayed powers the cutoffs have polynomial seminorm bounds, so \eqref{row}--\eqref{far} apply. Sum and interpolate at $\theta$ as in Corollary~\ref{logeq}. The low part follows from the same split at $T^{-1/2}$ as for Theorem~\ref{schr}, since the logarithmic factor is smooth and bounded there. Exhaustion uses scalar spectral convergence and Fatou.

The Euler multiplier is the average of $e^{-itA}$ against the gamma density of shape and rate $K$. Its fixed positive moments are bounded uniformly in $K$ by the integer moment formula and H\"older. The attained cases therefore follow by Theorem~\ref{schr}. On the exceptional line use the preceding analytic family without the logarithm or time weight, with the Euler multiplier replacing the exponential. On $1\le N^2\le K$, integrate the absolute estimates against the density. Each band costs at most $C(1+|u|)^C$ on the right boundary. On $N^2>K$, each fixed derivative of $(1+iN^2v^2/K)^{-K}$ for $1/2\le|v|\le2$ costs at most
\[
 C_l(1+K)^l(1+c(N^2/K)^2)^{-K/2}\lesssim_l K/N^2.
\]
For the second inequality keep one inverse square root and use the remaining exponential decay in $K$. Apply the kernel estimate with time zero, so these tails are summable. The low cutoff has bounded cost by gamma averaging. The right boundary thus costs $O(1+\log K)$ apart from the vertical polynomial. Interpolation with the contractive Hilbert estimate gives exponent $\theta$.
\end{proof}

\subsection{The variable-coefficient wave cosine}\label{wavebounds}
For $D>0$ consider the estimate
\begin{equation}\label{coscompact}
  \|(I+A)^{-s}\cos(tP)\|_{\mathcal L(L^p(X_a))}
                   \lesssim(1+|t|)^\nu .
\end{equation}
Translation to infinity and Theorem~\ref{waveclosed} require $2s\ge(d-1)D$ and $\nu\ge(d-1)D$. The kernel argument of \eqref{annular}, now with $L=1+TN$, gives sufficiency for $2s>dD$ and $\nu\ge dD$. The Fourier transform of an even cutoff times the cosine is the average of two translates of the cutoff transform. Split low frequencies at $N\asymp T^{-1}$ if $T>1$. When $D=0$ the spectral theorem gives the estimate at $s=\nu=0$.

The next estimate includes the boundary of this sufficient region in part of the exponent range. A logarithmic weight gives a bound on the rest of that boundary.

\begin{proposition}\label{waveedge}
For $2s=\nu=dD>0$, \eqref{coscompact} holds if
\[
          (p\ge2,\ a>p')\qquad\text{or}\qquad(p\le2,\ a<p').
\]
For every $1<p,a<\infty$ with $D>0$ it holds at the same $s,\nu$ after inserting $(\log(2+A))^{-\beta}$ on the left for any $\beta>D$. With $X_{a,n}=\ell_n^a$ or $\Sh_n^a$ the unweighted estimate at this boundary holds for all $p,a$ with an additional factor at most $(1+\log n)^D$ on the right.
\end{proposition}
\begin{proof}
\pstep{Reduction to a Sobolev bound}
By duality we may take $p\ge2$ and, if $p=2$, $a\ge2$. Put $b=\max(p,a,a')$. Then $2\le p\le b$, $D=1/2-1/b>0$ and $b'\le a\le b$. If $a>p'$ then $b'<a$. We shall prove
\begin{equation}\label{sobwave}
 \|(I+A)^{-dD/2}(\log(2+A))^{-\beta}\cos(tP) f\|_{L^b(X_a)}
                           \lesssim\|f\|_{L^2(X_a)}
\end{equation}
uniformly in $t$, with $\beta=0$ for $b'<a\le b$ and $\beta>D$ for $a=b'$. At $a=b'$ omission of the logarithm costs at most $(1+\log n)^D$ for $n$ coordinates or $n\times n$ matrices. These are the upper bounds of \cite[Theorems~1.1--1.2 and Corollary~8.1]{SobComp}. We give the argument for the present operator. Sharpness for arbitrary scalar contractions would not by itself give sharpness for the cosine.

\pstep{Estimates on spectral bands}
We work first with finite matrices. Set $\theta=2D$ and let $m(P)$ be any scalar spectral multiplier with $|m|\le1$. Thus the argument includes $\cos(tP)$ and allows additional bounded factors after a fixed normalization. Take disjoint spectral projections $E_0=\one_{[0,2)}(P)$ and $E_j=\one_{[2^j,2^{j+1})}(P)$ for $j\ge1$. For a finite set of indices $I$ put
\[
    T_z=(1+A)^{-dz/4}m(P)\sum_{j\in I}E_j,\qquad 0\le\Re z\le1 .
\]
On the left edge $T_z$ is contractive on $L^2(S^2)$. On the right edge each piece $T_z E_j$ has scalar $L^2$ norm $\lesssim 2^{-jd/2}$, row $L^2$ norm $\lesssim1$ and row gradient norm $\lesssim 2^j$. Indeed, insert a smooth cutoff equal to one on the band, apply \eqref{row} and its gradient bound at time zero, and use the spectral theorem for the remaining factor. The low band uses a single cutoff at scale one. The rows of different pieces are orthogonal as functions of the input variable. Hence a block of $m_0$ indices has row norm $\lesssim\sqrt{m_0}$.

\pstep{The interval $b'<a<b$}
Write
\[
 \frac1a=\frac{1-\theta}{2}+\frac{\theta}{e},\qquad
 \lambda=2\min(1/e,1-1/e)>0,\qquad m_0=\lceil1/\lambda\rceil .
\]
We estimate mean oscillation on a dyadic cube $Q$ of side $\ell$ on the right edge. The terms with $2^j\ell\le1$ contribute at most $C\|f\|_{L^2(S^e)}$ by summing the gradient bounds times $\ell$. Starting at the first index $j_0\ge0$ with $2^{j_0}\ell>1$, group the other terms into consecutive blocks of length $m_0$, counting missing terms as zero. For the block starting at $j_0+km_0$, consider the norm from $L^2(S^r)$ to $L^2(Q,\dd x/|Q|;S^r)$. For $r=2$ it is bounded by
\[
    C|Q|^{-1/2}\sum_{j\ge j_0+km_0}2^{-jd/2}\lesssim 2^{-km_0d/2}.
\]
For $r=1,\infty$ the row bound and Cauchy--Schwarz give $C\sqrt{m_0}$. Interpolating with weight $\lambda$ on the Hilbert estimate gives $C m_0^{(1-\lambda)/2}2^{-km_0\lambda d/2}$ for $r=e$. Since $m_0\lambda\ge1$, summation over $k$ and subtraction of the mean give
\[
 \sup_Q\frac1{|Q|}\int_Q\|T_{1+iu}f-(T_{1+iu}f)_Q\|_{S^e}\dd x
        \lesssim\lambda^{-1/2}\|f\|_{L^2(S^e)} .
\]
Linearize the choice of $Q$ as in Section~\ref{spatialproof}. The input exponent here stays at $2$ on both edges. The output exponent interpolates between $2$ and $\infty$ to give $b$. Applying the scalar sharp function inequality to the output norm yields
\[
 \|T_\theta f\|_{L^b(S^a)}\lesssim_b \lambda^{-D}\|f\|_{L^2(S^a)} .
\]
For each finite sum and finite matrix the output already lies in $L^b$ by the row and $L^2$ bounds. At $a=b'$ choose $a_0$ with $1/b'-1/a_0=D/(1+\log n)$. Then $a_0\le2$ and $\lambda=1/(1+\log n)$. The input norm decreases on passing to $a_0$, and the return to $b'$ on the output costs at most $n^{1/b'-1/a_0}\le e^D$. This proves the finite-size assertion.

\pstep{The upper endpoint}
At $a=b$ fix a unit vector $v$ and apply the right-edge estimates to $f v$. The low bands have the same gradient bound. For the high bands the Hilbert estimate above with block length one is summable, since $\|fv\|_2\le\|f\|_{L^2(S^\infty)}$. Subtract the mean and take the supremum over $v$ after integrating the square on $Q$. This gives the column BMO bound. Taking adjoints and the conjugate multiplier gives the row bound. The finite-filtration interpolation of Section~\ref{spatialproof} now gives $L^2(S^b)\to L^b(S^b)$ at $\theta$. Indeed the input couple is $L^2(S^2), L^2(S^\infty)$ and the output couple is $L^2$, BMO. One may use unnormalized trace and Lebesgue measure throughout, since the scaling exponent on both sides of the output interpolation is $(1-\theta)/2=1/b$.

\pstep{The logarithmic weight}
At $a=b'$ insert $(\log(2+A))^{-\beta z/\theta}$ in $T_z$. On the right edge orthogonality bounds the squared row norm by $C\sum_{j\ge0}(1+j)^{-2\beta/\theta}<\infty$ for $\beta>D$. Thus we have $L^2(S^1)\to L^\infty(S^1)$ there. Interpolation with the left edge gives \eqref{sobwave} since $(1-\theta)/2+\theta=1/b'$. For $a>b'$ a positive logarithmic weight is a bounded additional spectral factor. In all cases exhaust the bands, use entrywise $L^2$ convergence and Fatou, and pass by density to the full spaces. Diagonal matrices and disjoint simple functions give the Lebesgue version.

\pstep{From \eqref{sobwave} to \eqref{coscompact}} Tile space by cubes of side $R_*=1+T$. For each output cube restrict the input first to a fixed large concentric enlargement. H\"older on the two cubes costs
\[
           R_*^{d(1/p-1/b)} R_*^{d(1/2-1/p)}
                          = R_*^{dD}.
\]
Sum the $p$th powers using bounded overlap of the enlargements.

The discarded pairs have $|x-y|>C R_*$. On a high band $N\ge1$ the Fourier transform in the rescaled frequency variable is a sum of translates centered at $\pm TN$. Cut it at a fixed multiple of $N R_*$ large enough to contain both centers, choosing $C$ still larger to account for the propagation speed. On the region at distances comparable to $2^j C R_*$ use the corresponding cut at scale $2^j N R_*$. The omitted transform and its derivatives give row and column $L^2$ tails at most $C_M N^{d/2}(2^j N R_*)^{-M}$ as in \eqref{far}. The same argument on a single low cutoff takes $N=1$. Cauchy--Schwarz on each shell costs only $(2^j R_*)^{d/2}$, so the absolute integrals sum in both $j$ and $N$. The scalar Schur bound controls the discarded operator for all coefficients. Thus any finite-size cost enters only through the near part. This proves the proposition.
\end{proof}

For a smooth volume-preserving diffeomorphism $\Phi$ equal to the identity off a compact set, $Uf=f\circ\Phi$ is an isometry on every space under consideration. Then $A=UA_0U^{-1}$ has $g=(D\Phi)^{-1}(D\Phi)^{-\mathsf T}$ by the form identity. Here both wave thresholds are exactly the flat ones by conjugation. For general compact perturbations neither the strict smoothing gap nor the time exponent gap is settled by the preceding estimates.

\section{Dispersive and nonlinear applications}\label{sec:applications}
\subsection{A sharp mixed-norm Strichartz example}

We return to the example on page~\pageref{opening}. The first step is to determine the Gaussian data range for a general admissible pair. We then treat the source estimate and the restriction of the time integral to $s<t$.

 A scalar admissible pair $(Q,R)$ means $Q,R\ge2$, $2/Q+d/R=d/2$, with the forbidden two-dimensional endpoint $(2,\infty)$ omitted, and with any other restrictions inherited from the usual scalar theorem. We use scalar Strichartz \cite{KeelTao} for such a pair. The next proposition gives the exact range for Lebesgue coefficients.

\begin{proposition}\label{prop:strichartz}
For rich Lebesgue coefficients $X=L^a(\Omega)$, $1\le a<\infty$, and a scalar admissible pair $(Q,R)$, the free estimate
\begin{equation}\label{eq:strichartz}
 \norm{e^{it\Delta}f}_{L_t^QL_x^R(X)}\lesssim\norm f_{\ga(L^2(\R^d),X)}
\end{equation}
holds if and only if $a\le\min(Q,R)$. More generally, for any coefficient Banach space $X$, the same estimate implies attained Gaussian cotype $Q$ and attained Gaussian cotype $R$ when the respective exponents are finite.
\end{proposition}
\begin{proof}
\pstep{Sufficiency on $L^a$} The conditions $Q,R\ge a$ permit two applications of Minkowski to move the coefficient norm outside both spacetime norms. Apply scalar Strichartz for each coefficient point and then Lemma \ref{lem:square}. This includes an infinite spacetime exponent with the usual supremum inequality.

\pstep{Necessity for general $X$} Fix a scalar Schwartz function $h$ whose free evolution $w(t,x)$ has modulus bounded below on a compact time interval times a ball. Such a function exists by taking $h$ nonzero near a point and using continuity. For arbitrary vectors $x_1,\ldots,x_N\in X$, take
\[
 f_L=\sum_{j=1}^N e^{-ijL\Delta}h\otimes x_j.
\]
The scalar Hilbert Gram matrix of the functions in this sum converges to $\norm h_2^2I$ as $L\to\infty$. Indeed each off-diagonal entry is an integral of $|\widehat h(\xi)|^2e^{i(j-k)L|\xi|^2}$, tending to zero by the scalar dispersive estimate or by a polar-coordinate Riemann--Lebesgue argument.

For fixed $N$ the Gaussian input norm consequently converges to $\norm h_2(\E\norm{\sum_jg_jx_j}^2)^{1/2}$. To see this, factor the Gram matrix by its positive square root, which converges to $\norm h_2 I$, and use continuity of finite Gaussian sums in the coefficients. On disjoint time translates of the chosen compact product, the $j$-th component equals $w x_j$ after translation and all other components tend uniformly to zero by scalar dispersion. Hence for finite $Q$ the estimate implies
\[
 \left(\sum_j\norm{x_j}^Q\right)^{1/Q}\lesssim
 (\E\norm{\sum_jg_jx_j}^2)^{1/2}.
\]
This is Gaussian cotype $Q$. The same proof with spatially translated inputs $\sum_jh(x-jLe_1)x_j$ uses asymptotically orthogonal scalar translates and disjoint spatial balls on the common compact time interval. Rapid spatial decay on a compact time interval makes the unwanted components vanish. This gives Gaussian cotype $R$ for finite $R$. For disjoint normalized vectors in $L^a$ the Gaussian sum has norm comparable to $N^{1/a}$ by Lemma \ref{lem:square} or directly by Gaussian moment equivalence. The two cotype tests therefore force $Q,R\ge a$. This proves the iff on the stated class, without asserting general cotype sufficiency for arbitrary Banach spaces.
\end{proof}

The time and space translations test the two cotype exponents separately. For estimates on orthonormal systems, see Frank and Sabin \cite{FrankSabin}.

The adjoint, or source, estimate holds for large coefficient exponents. Write $E^*F=\int_\R e^{-is\Delta}F(s)\dd s$ for a spacetime source $F$.

\begin{proposition}\label{prop:strichartz-source}
For rich Lebesgue coefficients $X=L^a(\Omega)$, $1\le a<\infty$, and a scalar admissible pair $(Q,R)$, the source estimate
\begin{equation}\label{eq:strichartz-source}
 \norm{E^*F}_{\ga(L^2(\R^d),X)}\lesssim\norm F_{L_t^{Q'}L_x^{R'}(X)}
\end{equation}
holds if and only if $a\ge\max(Q',R')$.
\end{proposition}
\begin{proof}
\pstep{Sufficiency} For a finite tensor $F$ with coefficients in $L^a(\Omega)$, Lemma~\ref{lem:square} gives
\[
 \norm{E^*F}_{\ga(L^2,X)}\asymp_a\norm{\,\norm{E^*F(\cdot,\omega)}_{L^2_x}}_{L^a_\omega}.
\]
Apply the scalar dual Strichartz estimate \cite{KeelTao} for each $\omega$. Since $a\ge Q'$ and $a\ge R'$, Minkowski's inequality moves the $L^a_\omega$ norm inside both spacetime norms.

\pstep{Necessity} Fix a scalar $F_0\in C_c^\infty(\R^{1+d})$ with $E^*F_0\ne0$, and disjoint normalized functions $e_1,\dots,e_N$ in $L^a(\Omega)$. First let $F_j=F_0(\cdot-t_j,\cdot)$ with time shifts so large that the supports are disjoint. Then $E^*F_j=e^{-it_j\Delta}E^*F_0$ has the same $L^2$ norm as $E^*F_0$, and Lemma~\ref{lem:square} gives $\norm{\sum_jE^*F_j\otimes e_j}_{\ga(L^2,X)}\asymp_aN^{1/a}\norm{E^*F_0}_2$. At each point of spacetime at most one $F_j$ is nonzero, so $\norm{\sum_jF_j\otimes e_j}_{L^{Q'}_tL^{R'}_x(X)}=N^{1/Q'}\norm{F_0}_{L^{Q'}_tL^{R'}_x}$. Hence $a\ge Q'$. Spatial shifts with disjoint supports instead give $E^*F_j$ as translates of $E^*F_0$ and a source norm $N^{1/R'}\norm{F_0}_{L^{Q'}_tL^{R'}_x}$. Hence $a\ge R'$.
\end{proof}
The source estimate uses the dual spacetime exponents while keeping the same coefficient space. In dimension two with $Q=R=4$, for example, both hold exactly for $4/3\le a\le4$.

\subsection{Retarded forcing}

The two estimates give a short proof for retarded forcing in the free case. Suppose $2<Q<\infty$ and both bounds hold on $X$. Write $(Ef)(t)=e^{it\Delta}f$. Composition gives the bound from $L_t^{Q'}L_x^{R'}(X)$ to $L_t^QL_x^R(X)$ for $EE^*$. The same bound up to a constant depending on $Q$ holds when the integral is restricted to $s<t$.

Indeed, take a smooth finite tensor $F$ of source norm one. Use the distribution function of the probability density
\[
 \tfrac12\big(\|F(s)\|_{L_x^{R'}(X)}^{Q'}+\pi^{-1}(1+s^2)^{-1}\big)
\]
to identify the time axis with $(0,1)$. Pairs $s<t$ split according to the first dyadic interval in which their images lie in opposite halves. At depth $n$ the $2^n$ left halves each support a source of norm at most $2^{-n/Q'}$. The corresponding right halves are disjoint. Thus the contribution at depth $n$ has target norm at most $C2^{n/Q-n/Q'}$. Summing and taking limits gives the assertion. This is the argument of Christ and Kiselev \cite{CK}. The next theorem treats a larger class of propagators directly.

Consider the retarded map
\[
 (\mathcal D F)(t)=\int_{s<t}U(t)U(s)^* F(s)\dd s.
\]
For $U(t)=e^{it\Delta}$ this is the inhomogeneous Schr\"odinger operator up to a constant phase. In the next result $U$ runs through the whole family in Theorem~\ref{KTsharp}. Its members need not have the group law.

\begin{theorem}\label{duhsharp}
With the notation of Theorem~\ref{KTsharp}, the universal estimate
\[
 \|\mathcal D F\|_{L^Q(\R\times Z;X)}
   \lesssim_\kappa M^{4/Q}D^{1-2/Q}
                  \|F\|_{L^{Q'}(\R\times Z;X)}
\]
holds for $X=L^a$ or $S^a$ whenever $Q'\le a\le Q$. Even for the free Schr\"odinger group in $\kappa$ spatial dimensions a necessary condition is
\[
                 \frac{1}{Q}-\frac{1}{\kappa Q}\le \frac1a\le
                 \frac{1}{Q'}+\frac{1}{\kappa Q} .
\] Take $L^a$ as in Theorem~\ref{threeest} and infinite Schatten classes, or require uniformity in finite dimension.
\end{theorem}
\begin{proof}
For $V=U(t)U(s)^*$ its $L^1\to L^\infty$ estimate extends to all coefficients by scalarization. Its $L^2$ estimate with constant $M^2$ extends to Hilbert coefficients. Interpolate with fraction $2/Q$ on the second estimate. This gives
\[
 \|Vg\|_{L^Q(X)}\le M^{4/Q}D^{1-2/Q}|t-s|^{-2/Q}\|g\|_{L^{Q'}(X)}
\]
for $X=[X_0,H]_{2/Q}$, using $H$ Hilbert. Choosing $X_0$ along the Lebesgue or Schatten scale gives the claimed interval by finite-dimensional interpolation and approximation. Integrate on $s<t$ and apply the one-dimensional Hardy--Littlewood--Sobolev inequality as in the nonendpoint argument of \cite{KeelTao}.

For the obstruction, repeat the disjoint bump test of Theorem~\ref{threeest}(ii). In component $j$ take source $\eta(s)g(x-x_j)$ with $\eta$ smooth, supported in $(0,1)$ and of integral one. For $t>1$ the output is the free evolution of the corresponding translate of $\int\eta(s)e^{-is\Delta}g\dd s$, still Schwartz with nonzero integral. The same Fresnel lower bound follows by dominated convergence, uniformly in the small frequency argument. Thus for $N\asymp L^\kappa$,
\[
 L^{(\kappa+1)/Q-\kappa/2}N^{1/a}\lesssim N^{1/Q'} .
\]
Since $(\kappa+1)/Q-\kappa/2=-1/Q$, this is the right inequality. For the left use duality on finite coordinates. The adjoint integrates over future times, so time reversal and conjugation give the same test with $a'$ instead of $a$. Diagonal matrices give both obstructions for Schatten classes.
\end{proof}

For $\kappa=2$ the sufficient interval for retarded forcing is $[4/3,4]$ and the necessary interval is $[8/7,8]$. These arguments leave the exact range undetermined.

\pstep{The example on page~\pageref{opening} revisited}
For $X=\ell^{4/3}$ the two Gaussian estimates give a bound for the retarded integral by the preceding argument. Neither estimate with $L^2_x(X)$ data holds. The Bochner spacetime interval $[8/5,4]$ also holds for $\Sh^a$ by Theorem~\ref{mat}. At $a=4$ this gives a second example in which spacetime control survives the failure of the fixed-time bound.

\subsection{Why a quadratic Banach energy is restrictive}

The following elementary observation clarifies the scope of quadratic energy methods.

\begin{proposition}\label{prop:energy}
A complex Banach space $E$ admits a positive Hermitian sesquilinear form $b$ with
\[
 c\norm{x}_E^2\le b(x,x)\le C\norm{x}_E^2,
 \qquad x\in E,
\]
for some $0<c\le C<\infty$, if and only if $E$ is isomorphic to a Hilbert space.
\end{proposition}
\begin{proof}
The lower bound makes $b$ positive definite. Its Cauchy--Schwarz inequality follows by expanding $b(x+zy,x+zy)\ge0$ and choosing the complex scalar $z$ to minimize the quadratic expression. Thus $b$ is an inner product. Its induced norm is equivalent to the original one and is complete because the latter is complete. Conversely, pull back the inner product from any Hilbert space isomorphic to $E$.
\end{proof}

The proposition concerns a coercive quadratic form on the entire state space. It does not preclude nonlinear Banach energies, Hilbert pivot spaces, covariance energies, or positive identities restricted to an energy domain. In particular, Morawetz inequalities need not imply that the whole solution space is Hilbertian. We give explicit arbitrary-data examples below.

\subsection{Critical Schr\"odinger systems with large data}

Let $1<a<\infty$ and define
\[
 E_a=\ell^a(\N;L^2(\R^2)),\qquad A=\operatorname{diag}(-\Delta,-\Delta,\ldots)
\]
with maximal componentwise graph domain. This $A$ is sectorial of angle zero because the Hilbert spectral theorem bounds the scalar physical resolvent outside every positive sector uniformly, and the coordinatewise operator on the $\ell^a$-sum has the same bound. Its Schr\"odinger group is isometric, since each scalar group is unitary on $L^2$ and the outer norm is $\ell^a$. Strong continuity follows by finite-coordinate approximation.

Consider the defocusing cubic system
\begin{equation}\label{eq:decoupledS}
 i\partial_tu_j+\Delta u_j=|u_j|^2u_j,\qquad u_j(0)=f_j,\qquad j\ge1.
\end{equation}
The equations are independent. The cubic term need not belong to $E_a$ for data in $E_a$, so we measure it in the dual critical Strichartz space.

\begin{theorem}\label{thm:decoupledS}
Every $f\in E_a$ generates a unique global coordinatewise critical mild solution of \eqref{eq:decoupledS} with
\[
 u\in C(\R;E_a)\cap\ell^a(\N;L^4(\R^{1+2})).
\]
There exist $f^\pm\in E_a$ such that $\norm{u(t)-e^{it\Delta}f^\pm}_{E_a}\to0$ as $t\to\pm\infty$. For $a>2$ the result includes data with infinite sum of scalar masses.
\end{theorem}
\begin{proof}
\pstep{Step 1. The scalar inputs} By Dodson's scalar defocusing mass-critical scattering theorem in dimension two \cite{Dodson}, every scalar $L^2$ datum has a global solution with finite $L^4_{t,x}$ norm and $L^2$ scattering states. Scalar small-data theory additionally supplies constants $\varepsilon_0,C>0$ such that when $\norm{f_j}_2\le\varepsilon_0$ the solution obeys $\norm{u_j}_{L^4}\le C\norm{f_j}_2$. This follows from scalar Strichartz and contraction of Duhamel in $L^4$ using $\norm{|u|^2u}_{4/3}=\norm u_4^3$. The scalar $L^2$ mass is conserved for each coordinate. These scalar results are the external inputs. The argument here is their exact Banach-sum consequence.

\pstep{Step 2. Large coordinates and a small tail} Since $\sum_j\norm{f_j}_2^a<\infty$, only finitely many coordinates exceed $\varepsilon_0$. For those coordinates apply the scalar large-data theorem individually. For every other coordinate use the small-data bound. Then
\[
 \sum_j\norm{u_j}_{L^4}^a
 \le \sum_{\norm{f_j}_2>\varepsilon_0}\norm{u_j}_{L^4}^a
 +C^a\sum_{\norm{f_j}_2\le\varepsilon_0}\norm{f_j}_2^a<\infty.
\]
Mass conservation also gives $\sup_t\sum_{j>K}\norm{u_j(t)}_2^a=\sum_{j>K}\norm{f_j}_2^a\to0$. The finite coordinate truncations are continuous $E_a$-valued functions, so their uniform convergence proves $u\in C(\R;E_a)$. The scalar mild equations hold in each coordinate, and their forcing belongs to $\ell^a(L^{4/3}_{t,x})$ because $\sum_j\norm{u_j}_{L^4}^{3a}<\infty$. This also justifies the $E_a$-valued Duhamel formula via the scalar dual estimates and summation.

Uniqueness is in the stated coordinatewise mild class and follows from scalar critical uniqueness. Continuous dependence on initial data in the natural local solution topology follows by scalar stability on finitely many large coordinates and uniform small-data Lipschitz estimates on the remaining tail (initial perturbations small in $E_a$ are uniformly small coordinatewise). Thus the statement is a Banach-valued well-posedness result in the indicated class.

\pstep{Step 3. Scattering and infinite total mass} The scalar scattering states satisfy $\norm{f_j^\pm}_2=\norm{f_j}_2$ by mass conservation and unitarity, hence $f^\pm=(f_j^\pm)\in E_a$. For each coordinate the scattering error tends to zero, and its $L^2$ norm is at most $2\norm{f_j}_2$ for every $t$. Dominated convergence for the sum of the $a$-th powers proves scattering in $E_a$. Finally, if $a>2$, choose $f_j=j^{-\alpha}h$ for a fixed nonzero scalar $h\in L^2$ and $1/a<\alpha\le1/2$. The $E_a$ norm is finite while $\sum_j\norm{f_j}_2^2=\infty$. This proves the infinite-total-mass assertion.
\end{proof}
The deep input is Dodson's scalar mass-critical theorem \cite{Dodson}. The Banach-sum conclusion follows by splitting a summable family into finitely many large coordinates and a uniformly small tail, and the infinite-mass example is an elementary consequence of the sequence norm. No coupled nonlinear theorem is claimed.

\subsection{Energy-critical wave systems and Banach-summable Morawetz control}

In dimension three use the homogeneous phase space
\[
 \mathcal E_a=\ell^a\big(\N;\dot H^1(\R^3)\times L^2(\R^3)\big).
\]
Here the norm of each phase vector can be taken as the square root of the sum of its two squared Hilbert norms. Here we use the homogeneous energy space. Theorem~\ref{thm:mild} uses the inhomogeneous graph space $D(A^{1/2})\times E_a$. The free wave acts isometrically on $\mathcal E_a$ by scalar energy conservation. Consider real-valued coordinates, with equation
\begin{equation}\label{eq:decoupledW}
 (u_j)_{tt}-\Delta u_j+u_j^5=0.
\end{equation}
The conserved scalar energy is
\[
 E_j=\frac12\int (|(u_j)_t|^2+|\nabla u_j|^2)\dd x+\frac16\int |u_j|^6\dd x.
\]
The same splitting into large and small coordinates gives global solutions, scattering and a summed Morawetz estimate.

\begin{theorem}\label{thm:decoupledW}
For every initial phase vector in $\mathcal E_a$, the coordinatewise defocusing critical wave system \eqref{eq:decoupledW} has a global critical solution, continuous in $\mathcal E_a$, with $u\in\ell^a(L_t^5L_x^{10})$ and scattering in the phase space. In addition,
\begin{equation}\label{eq:morawetzsum}
 \sum_{j:E_j>0} E_j^{a/2-1}
 \int_{\R}\int_{\R^3}\frac{|u_j(t,x)|^6}{|x|}\dd x\dd t
 \le C\sum_jE_j^{a/2}<\infty.
\end{equation}
Zero-energy components vanish and contribute zero. If $a>2$, finite $\mathcal E_a$ norm does not require finite $\sum_jE_j$.
\end{theorem}
\begin{proof}
\pstep{Step 1. Global solutions and scattering} The classical defocusing three-dimensional energy-critical wave theory gives global scattering for each scalar phase datum and a finite $L^5_tL^{10}_x$ norm (see \cite{BahouriGerard} and its scalar antecedents). For sufficiently small initial energy norm the critical spacetime norm is at most a constant times that norm, by the wave Strichartz contraction using $\norm{u^5}_{L^1L^2}=\norm u_{L^5L^{10}}^5$.

The initial scalar energy satisfies $E_j\lesssim m_j^2+m_j^6$ where $m_j=\norm{(u_j(0),(u_j)_t(0))}_{\dot H^1\times L^2}$, by the scalar Sobolev inequality, and $E_j\ge m_j^2/2$. Thus $\sum_j E_j^{a/2}<\infty$ whenever $(m_j)\in\ell^a$ since there are only finitely many large coordinates, and small coordinates cost $O(m_j^a)$. Energy conservation controls the homogeneous phase norm by $(2E_j)^{1/2}$ at every time.

As in the proof of Theorem \ref{thm:decoupledS}, finitely many large coordinates scatter by the scalar large-data theorem, and the rest satisfy the uniform small-data estimate. Summing gives the asserted spacetime norm. Uniform tail energy control proves continuity in the phase space.

The scalar scattering states have phase norm bounded by $(2E_j)^{1/2}$, since free wave energy is conserved and the phase convergence holds. Dominated convergence proves scattering in the $\ell^a$ sum. Scalar critical uniqueness and small-data stability give the corresponding uniqueness and continuous dependence in this class. In particular, the forcing sequences belong to $\ell^a(L_t^1L_x^2)$ by the fifth-power estimate, which justifies the phase-valued sine Duhamel formulation.

\pstep{Step 2. The scalar Morawetz estimate} We give the scalar Morawetz computation that underlies \eqref{eq:morawetzsum}. Work first with a smooth finite-energy real wave $u$ and use the smooth radial weight $b_\epsilon(x)=(|x|^2+\epsilon^2)^{1/2}$. Define
\[
 M_\epsilon(t)=\int u_t\big(\nabla b_\epsilon\cdot\nabla u+\tfrac12\Delta b_\epsilon\,u\big)\dd x.
\]
Since $|\nabla b_\epsilon|\le1$ and $|\Delta b_\epsilon|\le C/|x|$, the Hardy inequality in dimension three bounds $|M_\epsilon(t)|\lesssim\norm{u_t}_2\norm{\nabla u}_2\lesssim E$ uniformly in $\epsilon$. The Hardy inequality itself follows for smooth compactly supported $v$ by integrating $\operatorname{div}(x/|x|^2)=1/|x|^2$ against $|v|^2$ and applying Cauchy--Schwarz, giving $\norm{v/|x|}_2\le2\norm{\nabla v}_2$. Density extends it.

Differentiate $M_\epsilon$. The terms involving $u_t\nabla u_t$ and $(\Delta b_\epsilon)u_t^2/2$ cancel by integration by parts. Substituting $u_{tt}=\Delta u-u^5$ into the remaining terms and integrating by parts gives
\begin{equation}\label{eq:Morawetzidentity}
 -M_\epsilon'(t)=
 \int b_{\epsilon,jk}\partial_j u\partial_k u\dd x
 -\tfrac14\int\Delta^2b_\epsilon\,u^2\dd x
 +\tfrac13\int\Delta b_\epsilon\,u^6\dd x.
\end{equation}
Here summation is over spatial coordinate indices. To see the last coefficient explicitly, $-u^5\nabla b_\epsilon\cdot\nabla u=-(1/6)\nabla b_\epsilon\cdot\nabla(u^6)$ contributes $(1/6)\Delta b_\epsilon u^6$ to $M_\epsilon'$, and $-(1/2)\Delta b_\epsilon u^6$ gives the net $-1/3$. The Laplacian terms give the Hessian term and the $\Delta^2b_\epsilon/4$ term after the two first-derivative terms in $\Delta b_\epsilon$ cancel. For this weight the Hessian is positive, and in dimension three a direct differentiation gives
\[
 \Delta b_\epsilon=\frac{2|x|^2+3\epsilon^2}{(|x|^2+\epsilon^2)^{3/2}},\qquad
 \Delta^2 b_\epsilon=-\frac{15\epsilon^4}{(|x|^2+\epsilon^2)^{7/2}}.
\]
Thus every term on the right of \eqref{eq:Morawetzidentity} is nonnegative. Integrate on a finite time interval. The endpoint action bounds give $\int\!\int(\Delta b_\epsilon)|u|^6\lesssim E$. Let $\epsilon\downarrow0$ and apply Fatou, since $\Delta b_\epsilon\to2/|x|$ away from zero. Smooth approximation of the energy solution on compact intervals, with energy convergence and local spacetime convergence, passes the inequality to the critical solution. For smooth data the integrations may first be done with large-radius cutoffs. The finite energy and Hardy bounds control the cutoff errors as the radius tends to infinity, or one may start with compactly supported smooth data and use finite propagation. Exhausting the time axis gives
\[
 \int_{\R^{1+3}}\frac{|u(t,x)|^6}{|x|}\dd x\dd t\lesssim E.
\]
\pstep{Step 3. Summation} For each coordinate with $E_j>0$ multiply by $E_j^{a/2-1}$ and sum the nonnegative quantities. The resulting right-hand side is $C\sum_j E_j^{a/2}$, already proved finite. This gives \eqref{eq:morawetzsum}. If $a>2$, choose scalar phase vectors of size $j^{-\alpha}$ with $1/a<\alpha\le1/2$ along a fixed nonzero phase direction. Their energy is comparable to $j^{-2\alpha}$ for small data, so the ordinary total energy diverges while the $\mathcal E_a$ norm is finite.
\end{proof}
The scalar scattering theorem \cite{BahouriGerard} and the Morawetz identity \cite{TaoNDE} apply coordinate by coordinate. The weighted summation above allows the total energy to be infinite.

\begin{remark}\label{rem:decoupled}
The decoupled examples show that a non-Hilbert energy space can support global existence and scattering for large data, as well as a positive Morawetz estimate. Each coordinate has its own conservation law. A corresponding result for a coupled system would require an argument controlling the transfer between coordinates.
\end{remark}

\Needspace{18\baselineskip}
\section{Further questions and index of results}\label{sec:open}
\subsection{Two questions}

Theorem~\ref{schr} settles the compact-perturbation question for Schr\"odinger propagation. Corollary~\ref{compactlog} also transfers the correction at conjugate exponents and the critical backward Euler growth. For the wave cosine the power allowed by finite propagation differs from the flat necessary power.

\begin{problem}\label{prob:A}
Let $A=-\operatorname{div}(g\nabla)$ be as in Section~\ref{compact}, with nontrapping bicharacteristics, and let $D=\max\{|1/p-1/2|,|1/a-1/2|\}>0$. Does
\[
  \|(I+A)^{-(d-1)D/2}\cos(t\sqrt A)\|_{\mathcal L(L^p(X_a))}
                        \lesssim (1+|t|)^{(d-1)D}
\]
hold? If it fails, determine the optimal smoothing and time growth.
\end{problem}
The bound holds for the volume-preserving pullbacks in Section~\ref{wavebounds}. In general the necessary conditions are $2s,\nu\ge(d-1)D$. We have sufficiency for $2s>dD$, $\nu\ge dD$, with the additional boundary cases in Proposition~\ref{waveedge}. Failure for the whole class of spectral multipliers at a coefficient endpoint does not give failure for the cosine.

\begin{problem}\label{prob:B}
For the phases of Section~\ref{sec:curved}, characterize the Banach spaces $X$ preserving the scalar decay in the Bochner or Gaussian estimate of Theorem~\ref{thm:D}. In particular, for full curvature in dimensions $d\ge4$, does the Bochner estimate hold at $X=\Sh^{q}$, $q=2(d+1)/(d-1)$?
\end{problem}
Lemma~\ref{weighted} gives $b\le a\le b'$ for Schatten coefficients and diagonal subspaces force $b\le a\le q$. Interpolation would fill $b'<a\le q$ from the upper endpoint alone. Theorem~\ref{mat} proves that endpoint for $d=2,3$ by using $q=6,4$, respectively. Corollary~\ref{sphere} handles the round sphere in these dimensions. The corresponding sharp projector bound for arbitrary closed manifolds remains a separate question.

\Needspace{34\baselineskip}
\subsection{Index of results}
The references in the last column lead to the detailed statements and proofs. The ranges for matrix coefficients refer to estimates uniform in the matrix size.

\begin{table}[!htb]\centering\small
\caption{Principal estimates, endpoints and applications.}\label{tab:overview}
\renewcommand{\arraystretch}{1.19}
\begin{tabularx}{\textwidth}{@{}P{.26\linewidth}Y P{.236\linewidth}@{}}\toprule
Topic & Conclusion & Reference\\\midrule
Fixed time on $L^2(X)$ & Schr\"odinger propagation and waves in $d\ge2$ require Hilbertian $X$. The half-wave on the line detects UMD. & Theorem~\ref{thm:A}\\
Cross-space estimates & Fourier type for Schr\"odinger, equal spatial exponents for waves & Theorems~\ref{thm:fouriertype}, \ref{thm:wave-cross}\\
Annular growth & Sharp powers and Besov endpoint & Thm.~\ref{thm:dyadic}, Cor.~\ref{cor:domains}\\
Square phases & Decay exponent $d\min\{1/p',1/q,1/b,1/b'\}$ & Theorem~\ref{thm:nondeg-cross}\\
Curved phases, $L^a$ & Gaussian $1\le a\le q_\kappa$ and Bochner $b_\kappa\le a\le q_\kappa$ & Corollaries~\ref{cor:curved-gamma-iff}, \ref{rankcf}\\
Clusters and Strichartz & $b\le a\le q$ for $L^a$ at full curvature & Thms.~\ref{threeest}, \ref{KTsharp}\\
Schatten, $d=2,3$ & Full curvature, physical data and round sphere, $b\le a\le q$ & Thm.~\ref{mat}, Cor.~\ref{sphere}\\
Helmholtz waves & Bochner criterion and Gaussian representation & Theorems~\ref{thm:boch}, \ref{thm:herg}\\
Spherical restriction & $(\mathrm H_{d,p})$ and Gaussian growth of $u_f$ & Remark~\ref{rem:restriction-link}\\
Mean-square comparison & $A(\mathcal Eg)\lesssim \mathcal G_\sigma(g)$ tests cotype $2$. The reverse tests type $2$. & Proposition~\ref{prop:typecotype}\\
Generation and forcing & Limits of holomorphic calculus and same-space maximal regularity & Prop.~\ref{prop:jordan}, Thm.~\ref{thm:F}\\
Mild solutions & Local existence and continuation for \eqref{eq:schr} and \eqref{eq:wave} & Theorem~\ref{thm:mild}\\
Resolvent powers & Optimal state and spacetime constants & Thms.~\ref{thm:G}, \ref{EulerT}, \ref{observe}\\
Model Euler error & $\min(t^2/N,1)G_n(a)$ under \eqref{modelosc} & Prop.~\ref{modelerror}\\
Critical smoothing & Conjugate exception for $m>1$, attainment for the wave & Theorems~\ref{critical}, \ref{waveclosed}\\
Time discretization & Critical growth and wave error & Theorems~\ref{eulergrowth}, \ref{wavenum}\\
Compact perturbations & Exact Schr\"odinger orders, bounds for the cosine & Thm.~\ref{schr}, Cor.~\ref{compactlog}, Prop.~\ref{waveedge}\\
Gaussian data & $a\le\min(Q,R)$ for the free estimate, $a\ge\max(Q',R')$ for the source estimate & Props.~\ref{prop:strichartz}, \ref{prop:strichartz-source}\\
Retarded forcing & Sufficient range and necessary bounds & Theorem~\ref{duhsharp}\\
Decoupled systems & Global existence and scattering for the cubic Schr\"odinger and quintic wave systems & Theorems~\ref{thm:decoupledS}, \ref{thm:decoupledW}\\\bottomrule
\end{tabularx}
\end{table}
\FloatBarrier

\Needspace{6\baselineskip}
\section*{Use of artificial intelligence}
We used Gemini Carbon to assist with the development and checking of mathematical arguments, numerical tests and comparisons with cited sources. Many facts here are vector valued versions of well known facts and some of them may be obvious to experts. There many novel ideas especially in charcaterization statements (one way may be well established but converse require some challanges.) It may be seen as dispersive version of famous Lutz Weis paper that characterizes regularity of evolution equations (of abstract parabolic type).

\clearpage
\phantomsection

\Needspace{8\baselineskip}
\bigskip
\begingroup\small\setlength{\parskip}{6pt}\raggedright
\noindent\textsc{Veli Shakhmurov}, Department of Industrial Engineering, Antalya Bilim University, Antalya~07190,~Turkey.\\
\textit{Email address:} \href{mailto:veli.sahmurov@antalya.edu.tr}{\texttt{veli.sahmurov@antalya.edu.tr}}

\noindent\textsc{Rishad Shahmurov} (corresponding author), Cellular Products Research and Development, 595 East Crossville Road, Roswell, GA 30075, USA.\\
\textit{Email address:} \href{mailto:rshahmurov@crimson.ua.edu}{\texttt{rshahmurov@crimson.ua.edu}}
\endgroup
\end{document}